\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\mscclassification}[2]{%
  \par\smallskip
  \noindent{\small\textit{MSC2020.} Primary #1. Secondary #2.\par}%
}
\hypersetup{pdftitle={Centres and symmetry in twelve-atom Lennard–Jones clusters},
 pdfauthor={Kerem Kat}}
\newcommand{\R}{\mathbb R}
\newcommand{\Ih}{E_{\mathrm{ico}}}
\newcommand{\Ksev}{K_7}
\newcommand{\Bound}{\mathcal K_{n,m}}
\newcommand{\E}{\mathcal E}
\newcommand{\Ico}{\Ih}
\newcommand{\rr}{R_*}

\title{Centres and symmetry in twelve-atom Lennard--Jones clusters}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove two energy comparisons for twelve Lennard--Jones atoms in
three dimensions. The cluster formed by two staggered pentagons and two axial atoms uniquely minimizes the
energy among stationary configurations with an atom within $1.05$
pair-minimum distances of every other atom. It also uniquely minimizes
the energy among configurations with at least three proper symmetries,
including the identity. Both assertions are up to isometry and relabelling.
For the first comparison we enumerate shell graphs and use a rank-three
spectral inequality to control their possible distances. For the second
we bound the relative positions of rotation orbits. Both proofs use
exact computer-assisted inequalities. The unrestricted twelve-atom
problem remains open. In any other global minimizer
the unique atom within $0.275$ of the centroid would have a partner
farther than $1.05$, and each of the other eleven atoms would have
a partner farther than $1.157$. We also derive a general bound from
smaller clusters and show, using thirteen atoms, what information is lost
when distances are constrained only through subset energies.
\end{abstract}
\mscclassification{90C26}{52C35, 05C50, 82B21}

\section*{Two ways to recognize a minimum}
The twelve-atom cluster poses a geometric question. Its candidate
minimum has two staggered pentagons and two axial atoms. One of the
axial atoms is close to every other atom. Can a competitor attain
the same energy without this feature? We give two sufficient conditions
for uniqueness and describe the remaining obstruction.

\Cref{centred12,rotationresult} in
\Cref{sec:twelve} are the main results. Their proofs use
\Crefrange{app:tools}{app:graphs}. The remaining sections
ask which parts of the geometry can be recovered from smaller clusters,
from the dimension, and from selected force equations. We use the
centred thirteen-atom icosahedron as a test configuration. All comparisons
here are proved without assuming its unrestricted optimality.

The unrestricted thirteen-atom comparison is the subject of a
separate manuscript~\cite[Theorem~1.1]{lj13}. Its uniqueness conclusion
would rule out every rival global LJ13 minimizer. The conditional
exclusions here show how far individual arguments go without that
conclusion. Comparisons for stationary points need no global hypothesis.
\Cref{app:tools} supplies the shared estimates independently.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents

\subsection*{Reading the comparisons}
For the centred problem the short graph and the wider graph serve
different purposes. The short graph recognizes the trial when it has
enough edges. Otherwise the wider graph supplies a finite list on which
the rank constraint can be tested. The last step in either case is
a bound on labelled distances, followed by local uniqueness.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Proof steps and locations\\
\midrule
\Cref{centred12} & Local uniqueness (\Cref{basins,realize})\\
At least 24 short shell pairs & Shell completion (\Cref{shelllinks,shelldefects,shellcompletion})\\
At most 23 short shell pairs & Rank-three test (\Cref{orderedgraph,spectrum})\\
\Cref{rotationresult} & Rotation orbits (\Cref{fivefold,rotation})\\
Rivals without a centre & Centroid bounds (\Cref{missingcentre,globalcentre,centroidreturn})\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\section{Scale, attainment and the icosahedral reference}\label{sec:scale}
For distinct $x_1,\ldots,x_n\in\R^3$ let
\[
 \mathcal E(X)=\sum_{i<j}4\bigl(\lVert x_i-x_j\rVert^{-12}
                                  -\lVert x_i-x_j\rVert^{-6}\bigr),
 \qquad E_n=\inf_X\mathcal E(X).
\]
In pair-minimum units the distance $r$ is the original distance divided
by $2^{1/6}$. The pair energy becomes $W(r^2)$ with $W(q)=q^{-6}-2q^{-3}$.
We use pair-minimum units from now on, except where we explicitly
divide lengths by $\rr$.
Write $e=\{i,j\}$ for an unordered pair and $q_e=r_{ij}^2$ for
its squared distance in these units. For any fixed shape, let
$b_e=q_e^{-3}$, $A=\sum_e b_e^2$ and $B=\sum_e b_e$.
A common positive dilation $\lambda$ has energy
\begin{equation}\label{eq:scale}
 t^2 A-2t B=A(t-B/A)^2-B^2/A,\qquad t=\lambda^{-6}.
\end{equation}
Both $A$ and $B$ are positive. The unique optimizing scale has $t=B/A$.
At a stationary configuration, differentiating in this dilation gives $A=B$.

For the trial shape, set the shell radius to one. The twelve vertices can be
obtained by normalizing the cyclic coordinate permutations of
$(0,\pm1,\pm\varphi)$, with $\varphi=(1+\sqrt5)/2$. Dot products give five
vertices of each distinct nonantipodal inner product $\pm1/\sqrt5$ per
vertex. Including the centre, the squared lengths and multiplicities are
\[
\begin{array}{c|rrrr}
 q &1&2(1-1/\sqrt5)&2(1+1/\sqrt5)&4\\
 \text{multiplicity}&12&30&30&6 .
\end{array}
\]
Thus $B=1137/32$ and $A=58329/2048$. Formula~\eqref{eq:scale} gives
$R^6=A/B=19443/24256$ for the unique optimal shell radius $\rr$ in these
units, and energy $\Ih=-B^2/A=-287282/6481$. Write $X_*$ for this
centred icosahedron. Central inversion permutes its vertices, so allowing
an orthogonal change of coordinates introduces no extra equality class for
this trial configuration.

\textbf{Attainment.}
A minimum exists. Indeed proceed by induction from one point.
For each proper partition into clusters, translate minimizing
clusters far enough apart for all interactions between them to be
strictly negative. The infimum is strictly below the sum of the
cluster minima. In a minimizing sequence no distance can approach
zero since the other terms are bounded below. Pass to a subsequence
on which every distance converges in $[0,\infty]$. Finite limiting
distance defines an equivalence relation by the triangle inequality.
More than one class would contradict strict binding since interactions
between classes vanish. After translation the sequence is bounded,
so a subsequence attains the infimum in the limit.

Every minimizer is stationary, meaning that its gradient vanishes
at each atom. In particular, for arbitrary velocities fixed at the
configuration, the sum of the pair derivatives is zero.

\section{Twelve atoms and the role of a centre}\label{sec:twelve}

Hoare and Pal~\cite[Section~7, Fig.~5(b)]{hp} obtained a twelve-atom
cluster by adding five atoms around the axis of a pentagonal
bipyramid. Wales and Doye~\cite[Table~1]{wd} list its symmetry as
$C_{5v}$ and its energy as $-37.967600$ to six decimal places.
We can also approach this shape from the other direction.

What happens if one removes a vertex of the shell? The remaining
eleven vertices can lower their energy by moving. The two pentagons
then have different radii, and the pole moves along their common axis.
The atom on this axis between the rings provides a useful origin,
although it need not coincide with the centroid.

Write $Z_{12}$ for the local minimum constructed in
\Cref{basins}. That section specifies a rational reference
shape and proves uniqueness in an aligned ball about it. In particular,
\[
 -37.967599562364<\E(Z_{12})<-37.967599562363.
\]
For an atom $C$ in a configuration $Y$ put
$e_C=\max_{X\in Y\setminus\{C\}}|X-C|$ and $e(Y)=\min_{C\in Y}e_C$.
Call an atom a
\emph{centre} if all its partners lie at distance at most $1.05$.
Equivalently, a configuration $Y$ has a centre if $e(Y)\le1.05$,
where distances are in pair-minimum units. The first comparison concerns
stationary configurations at the trial energy. The deletion question
(L12) uses a different threshold and allows arbitrary configurations.

\begin{theorem}\label{centred12}
Let twelve distinct points in $\R^3$ be stationary for $\E$.
If one of them lies within $1.05$ of all eleven others, then
$\E\ge\E(Z_{12})$, with equality only on the trial orbit.
\end{theorem}

\textit{Idea of the proof.}
Fix the centre and join two of its eleven neighbours when their
distance is at most $1.05$. If there are at least 24 such pairs,
\Cref{shelldefects,shellcompletion} suffice.
With fewer pairs this graph leaves too many distances undetermined.
We therefore keep the same centre and increase only the cutoff
between its neighbours to $1.2975$.

Suppose, for a contradiction, that a stationary configuration
outside the trial orbit has energy at most $\E(Z_{12})$.
The wider graph then belongs to one of $13\,333$ planar classes.
Its vertices carry eleven unit directions in $\R^3$. Write $G$
for their Gram matrix. Its three largest eigenvalues $g_1,g_2,g_3$
account for its entire trace. Hence
\[
 \operatorname{tr}(G^2)-\frac{121}{3}
   =\sum_{a=1}^3(g_a-11/3)^2\ge0.
\]
The left side is a sum of pair contributions and a constant.
The right side measures the departure of the three eigenvalues
from their mean. By keeping this term in the pair comparison we
can bound the cost of pairing $G$ with a matrix chosen from the
graph. The resulting inequality eliminates $13\,325$ classes.
Labelled inequalities exclude seven of the remaining eight.
Even the last graph leaves the lengths undetermined. Nine further
comparisons put them in the range of the local uniqueness argument.
\Cref{spectrum} gives the proof.

\subsection*{A comparison by symmetry}
There is a second way to restrict the problem. A symmetry about
the centroid need not fix an atom. Its orbits nevertheless reduce
the number of free coordinates. Put $Z_{13}=X_*$, the centred
icosahedron of \Cref{sec:scale}.

\begin{theorem}\label{rotationresult}
Let $n=12$ or $13$. Among configurations of $n$ distinct points in
$\R^3$ whose proper symmetry group has order at least three,
$Z_n$ is the unique energy minimizer up to
rigid motions and relabelling.
\end{theorem}

Why are the stationary tests applicable to a symmetry class?
Fix a group of rotations and the permutations it induces on the
labels. At a symmetric configuration the force vectors transform
by those same rotations and permutations. Thus a nonzero negative
gradient would give a descent direction within the class.
The difficulty is to attain the infimum there, since a whole orbit
might escape to infinity.

\Cref{rotation} controls the escaping orbits and then treats
two possibilities. Either the group contains a rotation of order
at least three, or it contains half-turns about three perpendicular
axes. In the first case the off-axis atoms occur in regular polygons.
The angles between polygons matter. For instance, three triangles
have only two independent relative phases. Treating the three pairwise
phases independently would admit configurations that do not exist.
For triangles we impose necessary constraints on triples of phases.
For four triangular rings we also check simultaneous assignments
of phase intervals at selected subdivision depths. For squares and
hexagons independent angular bounds already suffice.

\subsection*{What remains for twelve atoms}
Suppose a global minimizer $Y$ lies outside the orbit of $Z_{12}$.
It is stationary, so \Cref{centred12} gives $e(Y)>1.05$.
\Cref{rotationresult} leaves at most two proper symmetries.
Writing $c$ for the centroid, \Cref{globalcentre} gives
\[
 1.02<\max_i|y_i-c|<1.55,
 \qquad \#\{i:|y_i-c|<0.275\}=1 .
\]
Call this unique atom $P$. The spherical cap estimate in
\Cref{cap-centre} gives $e_C>1.157$ for every $C\ne P$.
Thus for every $L\le1.157$ we have $e(Y)\le L$ if and only if
$e_P\le L$. To establish unrestricted optimality it would suffice
to prove $e_P\le1.05$ for every global minimum.

This leaves two ranges for the same atom. If $1.05<e_P\le1.08$,
choose any $F$ with $|F-P|\ge1.05$. Among the ten remaining atoms,
exactly three, four or five lie within $1.27$ of $F$. The closest
lies strictly within $0.987$, $0.990$ or $0.992$, respectively,
by the force at $F$ (\Cref{endpoint-force}). If a half-turn
fixes $F$, the middle case is forced and the nearest distance is
attained at least twice (\Cref{rival12}).
The other range is $e_P>1.08$. Neither range has been excluded.
\Cref{centroidreturn} explains why keeping the neighbour count
at an individual label matters even when all angular degrees are tested.

\subsection*{How to read and verify the proofs}
\Cref{app:forces} develops the separation and local estimates.
\Cref{app:orbits} treats symmetry and projection.
\Cref{app:geometry} recovers positions from partial distance
data. \Cref{app:graphs} returns from the shell graphs to
the twelve-atom trial. The auxiliary thirteen-atom comparisons there
illustrate which conclusions use only force balance and which require
global minimality. \Cref{app:tools} gives the geometric and
polynomial estimates shared by these arguments.

The following routes use pair-minimum distances. The energy cutoff
$-37.967599$ corresponds to a positive binding energy of $37.967599$,
denoted by $\Theta$ when subtracted from a binding estimate.

\begin{description}
\item[Common inputs.] The trial and local comparison come from
\Cref{basins}. \Cref{fourier,shortest,clearance} raise the separation floor first to $0.872$ and
then to $0.89$, using \Cref{pr:onefreq} at the last step.
\Cref{sec:sharp} gives the stationary summation identity (S).
\item[\Cref{centred12}, short graph.] Use the simplex embedding (\Cref{simplexlemma}) and the spherical embedding of \Cref{stars}.
The ordinary-axis estimate (\Cref{axislemma}) controls the links in
\Cref{shelllinks}. \Cref{shelllinks,shelldefects}
treat at least $25$ sides. For $24$, use \Cref{sparseshell,shellcompletion}, including the lower-ring comparison of
\Cref{shellreturn}. The return from prescribed sides uses
\Cref{stars}.
\item[\Cref{centred12}, wider graph.] For at most $23$ sides,
\Cref{orderedgraph} supplies the graphs at $1.2975$,
using the three-role test of \Cref{missingcentre} for degrees.
\Cref{spectrum} imposes rank three. The last labelled bounds
return through \Cref{realize} and then \Cref{basins}.
\item[\Cref{rotationresult}.] \Cref{fivefold} handles
order five. \Cref{rotation} reduces the rest to cyclic or
perpendicular half-turn orbits and uses the LJ13 shell comparison
of \Cref{sec:sharp}, including equality in \Cref{th:shell}.
\end{description}
For the centroid conclusion follow \Cref{annulus,surgery,centrebound,centroid12} into
\Cref{globalcentre}.
\Cref{sec:inputs} indexes the exact replays.

\section{The general subset bound}
Two results explain the scope of this method.
\Cref{pr:dnn} identifies the exact optimum of the
matrix relaxation. The witnesses of \Cref{th:obstruction}
show what is lost even with several subset sizes. For a direct
thirteen-atom energy bound, \Cref{pr:onefreq} is stronger.
Summing a lower bound $-K$ over all $m$-point subsets gives
$E_n\ge -K\binom n2/\binom m2$, since each pair occurs equally
often. This is the comparison of Kuznetsov and
Sahinidis~\cite[eqs.~(15)--(17)]{ks}. We first optimize the scale
of each subset separately. The resulting inequalities contain
products of two pair weights, so their sum distinguishes pairs
that share a vertex from disjoint pairs.
\begin{theorem}[Uniform transfer]\label{th:subset}
Suppose $n\ge m\ge4$ and $E_m\ge-K$ for the same pair potential in
three dimensions. Put
\[
 U=\binom n2,\quad V=\binom m2,\quad
 w=\frac{(n-m)(n-m-1)}{(n-2)(n-3)} .
\]
Then every collision-free $n$-point configuration obeys
\begin{equation}\label{eq:main}
 \mathcal E(X)\ge E_n\ge-\Bound,\qquad
 \Bound=\frac{U(K-w)}{V-w}.
\end{equation}
\end{theorem}

\begin{proof}
For each $m$-element subset $S$ use the same numbers $b_e$ as for the parent
shape, and set $A_S=\sum_{e\subset S}b_e^2$, $B_S=\sum_{e\subset S}b_e$.
Every dilation of these $m$ physical points is admissible in the definition
of $E_m$. Equation~\eqref{eq:scale} therefore gives $B_S^2\le KA_S$.

The numbers of subsets containing an edge, two incident edges, and two
disjoint edges, respectively, are
\[
 s=\binom{n-2}{m-2},\qquad h=\binom{n-3}{m-3},\qquad
 j=\binom{n-4}{m-4}.
\]
Write $d_i=\sum_{e\ni i}b_e$ and $g=s-2h+j$. On expanding the subset squares
we obtain
\begin{align}
 \sum_{|S|=m} B_S^2
   &=gA+(h-j)\sum_{i=1}^n d_i^2+j B^2,\label{eq:count}\\
 \sum_{|S|=m} A_S &=sA. \notag
\end{align}
Indeed $B^2$ contains every ordered pair of distinct edges. The sum of the
$d_i^2$ contains each ordered incident pair once and each squared edge
twice. These facts give the three required coefficients, including the
diagonal coefficient $g+2(h-j)+j=s$.

Cauchy--Schwarz and $\sum_i d_i=2B$ imply $\sum_i d_i^2\ge 4B^2/n$.
Since $h\ge j$, summation of the subset bounds gives
\[
 \left(j+\frac{4(h-j)}n\right)B^2\le(sK-g)A.
\]
The ratio $g/s=w$ is the probability that, given two fixed vertices in $S$,
neither of two further fixed vertices is in $S$. This also gives zero when
$n-m$ is zero or one. To evaluate the other coefficient, apply the purely
combinatorial identity~\eqref{eq:count} to the constant edge array $b_e=1$.
Then $A=B=U$, $d_i=2U/n$, $B_S=V$, and $\binom nm V=Us$. Hence
\[
 d:=j+\frac{4(h-j)}{n}=s\frac{V-w}{U}>0.
\]
Division gives $B^2/A\le\Bound$;~\eqref{eq:scale} concludes the proof at
every scale. This also covers $n=m$ and $n=m+1$.
\end{proof}

The proof uses the configuration only through the inequalities
$B_S^2\le KA_S$. The exact loss from its two inequalities is
\begin{equation}\label{eq:defect}
 d\bigl(\Bound A-B^2\bigr)=
   (h-j)\sum_i(d_i-2B/n)^2+
   \sum_{|S|=m}(KA_S-B_S^2).
\end{equation}
Thus equality in the shape bound requires every subset bound to saturate;
when $h>j$ it also requires equal incident sums.

\begin{proposition}[The transfer constant is a convex optimum]\label{pr:dnn}
Let $n\ge m\ge4$ and $-E_m\le K\le V$. Index $U\times U$ symmetric matrices
by edges. Among matrices $Y\succeq0$ with nonnegative entries,
$\operatorname{tr}Y=1$ and
\[
 \sum_{e,f\subset S}Y_{ef}\le K\sum_{e\subset S}Y_{ee}
 \quad\text{for every $m$-subset $S$,}
\]
the maximum of $\sum_{e,f}Y_{ef}$ equals $\Bound$.
\end{proposition}

\begin{proof}
For real weights $b$, the matrix $Y=bb^{\mathsf T}/A$ turns $B_S^2$, $A_S$,
$B^2$, $A$ and $\sum_id_i^2$ into linear functions of $Y$. Let $N$ be the
$n\times U$ vertex--edge incidence matrix. Identity~\eqref{eq:count} is an
identity between these linear functions, and the Cauchy--Schwarz step reads
$\langle N^{\mathsf T}(I-J/n)N,Y\rangle\ge0$, which holds for $Y\succeq0$.
So the proof of \Cref{th:subset} bounds the maximum by $\Bound$.

For the reverse inequality, $NN^{\mathsf T}=(n-2)I+J$. The orthogonal
projector onto the row space of $N$ therefore has entries
$P_{ef}=(|e\cap f|-2/(n-1))/(n-2)$. The all-ones vector lies in that row
space. Put $\kappa=\Bound/U$ and
\[
 Y=\frac{\kappa}{U}J+\frac{1-\kappa}{U-n}(I-P).
\]
Since $K\le V$ gives $\kappa\le1$, $Y$ is positive semidefinite with trace one
and $\sum_{e,f}Y_{ef}=\Bound$. Its off-diagonal entries are
$\kappa/U-(1-\kappa)/(U(n-2))$ on incident pairs and
$\kappa/U+2(1-\kappa)/((n-1)(n-2)(U-n))$ on disjoint pairs. The first is
nonnegative exactly when $\Bound\ge n/2$. This holds, because $\Bound\ge-E_n$
and $n$ collinear atoms at unit spacing have energy below $-(n-1)$.
Finally $Y$ is invariant under the symmetric group, so every subset
constraint has the value of their average. Since $N(I-P)=0$, that average
is a positive multiple of
$g+(h-j)\cdot4\Bound/n+j\Bound-sK=d\Bound-(sK-g)=0$.
\end{proof}

Thus every improvement of \Cref{th:subset} that still uses only the
$m$-subset inequalities must exploit their nonconvexity. \Cref{sec:obstruction}
measures how much room that leaves.

\section{Exact comparison using the seven-atom input}
Li~\cite[Theorems~1.2 and 1.3]{li} gives the certified rational lower bound
$E_7\ge-\Ksev$, with $\Ksev=165053841681/10^{10}$, for collision-free
points in $\R^3$ in the above units. The exact algebraic seven-atom minimum
of Theorem~1.2 may also be used in \Cref{th:subset}. We use the
rational constant in Li's Theorem~1.3(i), equation~(7), so that the two
bounds use identical input. Its stated comparison is
$L_n=\max\{-U\Ksev/21,-14.316n\}$.
For $9\le n\le37$ the first entry controls, since
$(n-1)\Ksev/42\le36\Ksev/42<14.316$.

Set $\alpha_n=U/21$ and $\gamma_n=Uw/[21(21-w)]$ at $m=7$.
The two lower bounds and their absolute improvement are exactly
\begin{equation}\label{eq:comparison}
 L_n=-\alpha_n\Ksev,\qquad
 L_n^{\rm new}=L_n+\gamma_n(21-\Ksev),\qquad
 L_n^{\rm new}-L_n=\gamma_n(21-\Ksev)>0.
\end{equation}
The inequality holds at every size in the table because $n-m\ge2$ and
$\Ksev<21$. At $n=8$ the propagation from seven alone gives $w=0$.

\begin{table}[htbp]\centering
\caption{Exact coefficients for both lower bounds in~\eqref{eq:comparison}.
Each row entry encodes rational energies using the one stated value of $\Ksev$.}
\label{tab:comparison}
\small
\begin{tabular}{r@{\qquad}r@{\qquad}r@{\hspace{3em}}r@{\qquad}r@{\qquad}r}
\toprule
$n$ & $\alpha_n$ & $\gamma_n$ & $n$ & $\alpha_n$ & $\gamma_n$ \\
\midrule
9 & 12/7 & 3/770 & 24 & 92/7 & 544/1435 \\
10 & 15/7 & 1/91 & 25 & 100/7 & 255/602 \\
11 & 55/21 & 11/525 & 26 & 325/21 & 247/525 \\
12 & 22/7 & 4/119 & 27 & 117/7 & 171/329 \\
13 & 26/7 & 13/266 & 28 & 18 & 4/7 \\
14 & 13/3 & 1/15 & 29 & 58/3 & 319/510 \\
15 & 5 & 2/23 & 30 & 145/7 & 253/371 \\
16 & 40/7 & 96/875 & 31 & 155/7 & 1426/1925 \\
17 & 136/21 & 17/126 & 32 & 496/21 & 320/399 \\
18 & 51/7 & 33/203 & 33 & 176/7 & 715/826 \\
19 & 57/7 & 209/1085 & 34 & 187/7 & 1989/2135 \\
20 & 190/21 & 52/231 & 35 & 85/3 & 1 \\
21 & 10 & 13/50 & 36 & 30 & 348/325 \\
22 & 11 & 11/37 & 37 & 222/7 & 1073/938 \\
23 & 253/21 & 92/273 &  & &  \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[LJ13]\label{cor:13}
In the normalization of \Cref{sec:scale},
\[
 E_{13}\ge -\frac{143\Ksev-39}{38}
 =-\frac{23212699360383}{380000000000}
 =-61.086050948376315\ldots .
\]
\end{corollary}
\begin{proof}
The change of length unit in \Cref{sec:scale} leaves energies unchanged.
Here $U=78$, $V=21$ and $w=3/11$.
The increase over $-26\Ksev/7$ is $13(21-\Ksev)/266$.
\end{proof}

A single spherical average with a constant offset gives a stronger
bound without a small-cluster input.

\begin{proposition}[One-frequency bound]\label{pr:onefreq}
Let $g(r)=c+w\operatorname{sinc}(\omega r)$ with $\omega=\frac{22}5$, $w=\frac{27}{10}$,
$c=-\frac{43}{100}$. Then $g(r)\le W(r^2)$ for every $r\ge0.684$. Consequently
every configuration of thirteen points with pair distances at least $0.684$,
and in particular every global minimizer~\cite{yuhjtman}, satisfies
\[
 \mathcal E\ \ge\ \tfrac12\bigl(156c-13w\bigr)=-\tfrac{5109}{100}=-51.09 .
\]
\end{proposition}

\begin{proof}
With $\operatorname{sinc}(t)=\sin(t)/t$ and value one at zero,
$\operatorname{sinc}(\omega|x|)$ is the Fourier transform of the
uniform probability measure on the sphere of radius $\omega$ in $\R^3$, so
$\sum_{i,j}\operatorname{sinc}(\omega r_{ij})\ge0$. Hence
$\sum_{i\ne j}W(r_{ij}^2)\ge\sum_{i\ne j}g(r_{ij})\ge13^2c-13(c+w)$, which is
the bound. For the inequality $g\le W$: if $r\ge\frac{19}{10}$, then
$g\le c+\frac w{\omega r}$ and $W\ge-2r^{-6}$, and $-2r^{-6}-c-\frac w{\omega r}$ increases in
$r$ and exceeds $0.064$ at $r=\frac{19}{10}$. On $[0.684,\frac{19}{10}]$ use the
eighteen cut points
\[
\begin{gathered}
0.842,\ 0.921,\ 0.9605,\ 0.9803,\ 1,\ 1.02,\ 1.067,\ 1.153,\ 1.303,\\
1.416,\ 1.501,\ 1.565,\ 1.612,\ 1.648,\ 1.675,\ 1.695,\ 1.725,\ 1.7557.
\end{gathered}
\]
On each piece $W(r^2)$ is monotone, since it decreases for $r<1$ and increases
for $r>1$. Also $\frac{\sin x}x$ has no interior maximum on any piece except
$[1.7557,\frac{19}{10}]$, where it is at most $1/(1.7557\omega)$. Comparing the
smaller endpoint value of $W$ with the larger endpoint value of $g$, or with
that bound, leaves a margin of at least $0.004$ on every piece. The smallest
margins are near $r=1$ and $r\approx1.72$, where $g$ nearly touches the first
and second wells. The twenty values of $\sin$ needed can be checked with a calculator.
\texttt{landscape/euclid\_one.py} prints the table, using exact rational
enclosures of $\sin$.
\end{proof}

The thirteen-point minorant of \Cref{fourier} gives a stronger
direct bound, approximately $-49.813$, still about $5.49$ below
$\Ih$. It bounds the slack of
individual pairs.

\section{What subset energies cannot prove}\label{sec:obstruction}
Fix $n=13$ and positive numbers $\kappa=(\kappa_2,\ldots,\kappa_{12})$.
Let $\Sigma(\kappa)$ be the set of nonzero $b\in[0,\infty)^{78}$, indexed by
the pairs of $\{1,\ldots,13\}$, with
\[
 B_S^2\le\kappa_{|S|}A_S\qquad\text{for every $S$ with $2\le|S|\le12$,}
\]
in the notation of \Cref{th:subset}, and put
$P(\kappa)=\sup\{B^2/A:b\in\Sigma(\kappa)\}$. Write $\Sigma_{\le7}$ and
$P_{\le7}$ when only the sizes $|S|\le7$ are imposed.

If $\kappa_m\ge-E_m$ for every $m$, then the weights $b_e=q_e^{-3}$ of every
thirteen-point configuration lie in $\Sigma(\kappa)$, and
by~\eqref{eq:scale} its energy is at least $-B^2/A\ge-P(\kappa)$. Conversely,
an argument whose only information about $X$ is that every dilated
subcluster obeys its energy bound proves nothing better than
$E_{13}\ge-P(\kappa)$, since every point of $\Sigma(\kappa)$ satisfies all of
that information. \Cref{th:subset} is such an argument.
$P$ increases with each $\kappa_m$.

For $m\le4$ we have $E_m=-\binom m2$: every pair energy is at least $-1$,
with equality for the regular simplex. Then the constraints of size
$m\le4$ hold for every $b$, by Cauchy--Schwarz. For $5\le m\le12$ let $c_m$
be the number in \Cref{tab:obstruction}. It is minus the energy of an
explicit $m$-point configuration $Y_m$ with rational coordinates, evaluated
exactly and rounded towards zero. Hence $c_m\le-E_m$. The configurations are
relaxed subsets of the centred icosahedron. Their energies agree
to six decimal places with the values in Wales and Doye~\cite[Table~1]{wd}
and the Cambridge Cluster Database~\cite{ccd}. Only the rational
witnesses enter the inequalities.

\begin{table}[htbp]\centering
\caption{Certified constants $c_m\le-E_m$, rounded down, and the value
$x_m$, rounded down, of $\mathcal K_{13,m}$ at input $c_m$. Since
$\mathcal K_{13,m}$ increases with its input, no use of
\Cref{th:subset} from size $m$ gives more than $E_{13}\ge-x_m$. Every
$x_m$ exceeds $-\Ih=44.3268014195\ldots$.}
\label{tab:obstruction}
\small
\begin{tabular}{rrr}
\toprule
$m$ & $c_m$ & $x_m$\\
\midrule
5 & 9.103852415 & 70.635108933 \\
6 & 12.712062256 & 65.791973982 \\
7 & 16.505384168 & 61.086050948 \\
8 & 19.821489192 & 55.068097146 \\
9 & 24.113360433 & 52.167333465 \\
10 & 28.422531893 & 49.230850251 \\
11 & 32.765970089 & 46.457675822 \\
12 & 37.967599562 & 44.870799482 \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Subset obstruction]\label{th:obstruction}
Let $c_m=\binom m2$ for $m\le4$ and let $c_5,\ldots,c_{12}$ be the exact
rationals recorded with Table~\ref{tab:obstruction}. Then
\[
 P(c)=\tfrac{13}{11}c_{12}=44.87079948279\ldots,
 \qquad 60.3475744\le P_{\le7}(c).
\]
For the true constants $\kappa^*_m=-E_m$ it follows that
$\tfrac{13}{11}c_{12}\le P(\kappa^*)\le-\tfrac{13}{11}E_{12}$ and
$60.3475744\le P_{\le7}(\kappa^*)\le\mathcal K_{13,7}=61.0860509\ldots$, with $K=\Ksev$ in Theorem~\ref{th:subset}.
In particular no argument of the kind described above proves
$E_{13}\ge-44.8707994$, and none restricted to sizes at most seven proves
$E_{13}\ge-60.3475744$. Moreover, there are thirteen points in $\R^4$ whose
weights $b_e=q_e^{-3}$ lie in $\Sigma(c)$ and have $B^2/A\ge44.860418884$.
So the subset bounds together with a Euclidean realization in four
dimensions still do not give $E_{13}\ge\Ih$.
\end{theorem}

\begin{proof}
\emph{Upper bounds.} The proof of \Cref{th:subset} uses only the
inequalities $B_S^2\le KA_S$ for the $m$-subsets. For $m=12$ it gives
$B^2/A\le13\kappa_{12}/11$ on $\Sigma(\kappa)$, and for $m=7$ with
$K=\Ksev\ge\kappa^*_7$ it gives the stated bound on $P_{\le7}(\kappa^*)$.

\emph{Circulant points.} Call $b$ circulant when $b_{ij}$ depends only on the
distance between $i$ and $j$ in the cyclic group $\mathbb Z_{13}$. Then every
vertex has incident sum $d_i=2B/13$ and incident square sum $2A/13$. Deleting
vertex $i$ leaves $B-d_i=11B/13$ and $11A/13$, so the size-$12$ constraint
reads $(11B/13)^2\le c_{12}\cdot11A/13$, that is, $B^2/A\le13c_{12}/11$.

\emph{Certificates.} The file \texttt{relaxation/certificate.json} lists
three circulant points by their six weights at cyclic distances $1,\ldots,6$.
The first is
\[
 (1,\ x,\ x,\ y,\ 1,\ y),\qquad x=\tfrac{92347629}{250000000},\quad
 y=\tfrac{323410789}{1000000000}.
\]
Exact rational arithmetic shows that it satisfies all
$5{,}798$ constraints with $2\le|S|\le7$ and has $B^2/A\ge60.0341238$.
A non-circulant point, also listed there by its $78$ rational weights,
satisfies the same constraints with $B^2/A\ge60.3475744$. It was found by a
floating-point search from a random start; only the exact check matters.
The other two, $b_0$ and $b_1$, satisfy
$B^2/A<13c_{12}/11\le B^2/A$ respectively. For each of the $8{,}164$
subsets with $2\le|S|\le11$, the quantity $c_{|S|}A_S-B_S^2$ along
$b(s)=(1-s)b_0+sb_1$ is a quadratic polynomial in $s$. It is checked
to be nonnegative on $[0,1]$ at the endpoints and, when relevant, at its
interior vertex. By continuity some $s$ has $B^2/A=13c_{12}/11$ exactly.
That point is circulant, so it satisfies the size-$12$ constraints, and it
lies in $\Sigma(c)$. With the upper bound this gives $P(c)=13c_{12}/11$.
Monotonicity in $\kappa$ gives the bounds for $\kappa^*$. The same file lists
thirteen points of $\R^4$ with rational coordinates; exact arithmetic checks
all $8{,}177$ constraints with $2\le|S|\le12$ and the stated ratio.
\end{proof}

\begin{remark}[The missing resource]\label{rm:resource}
The constraint $B^2/A\le13\kappa_{12}/11$ is the vertex-deletion identity
$11\mathcal E(X)=\sum_i\mathcal E(X\setminus x_i)$ in disguise. So, at the
certified constants, Theorem~\ref{th:obstruction} says that subclusters of
every smaller size add nothing to the deletion of a single atom. Reaching $\Ih$ needs information that
couples different subsets through a common embedding in $\R^3$. Examples are
positive semidefiniteness and rank at most three of the centred Gram matrix,
as in the spectral relaxations of~\cite{li}. Theorem~\ref{th:obstruction} shows that positive
semidefiniteness alone is not enough: a rank-four Gram matrix is compatible
with every subset bound and with $B^2/A>-\Ih$. Exact rank constraints
on all five-point sets would suffice to enforce the ambient dimension,
as explained in Section~\ref{sec:rank}.

In fact the first circulant witness is Euclidean of dimension exactly
twelve. Its six squared lengths are $(1,a,a,b,1,b)$ with
$a=x^{-1/3}$ and $b=y^{-1/3}$. Cubing gives $1.39<a<b<1.46$.
For $1\le k\le12$ put $c_j=\cos(2\pi kj/13)$ and
$(C_0,C_1,C_2)=(c_1+c_5,c_2+c_3,c_4+c_6)$.
The geometric sum gives $\sum C_i=-1/2$. The product formula for
cosines gives $C_i^2=1+C_{i+1}/2+C_{i+2}$ with indices modulo three.
Hence $\sum C_i^2=9/4$. On the $k$th nonconstant Fourier mode
the centred Gram matrix, obtained by double centring the matrix of
squared lengths and multiplying by $-1/2$, has eigenvalue
\[
 -C_0-aC_1-bC_2
 =a/2+(a-1)C_0-(b-a)C_2
 \ge a/2-\tfrac32(b-1)>0.005.
\]
It kills the constant mode. Factoring this positive semidefinite
matrix gives the required realization, since the quadratic form on
each coordinate difference $e_i-e_j$ recovers the prescribed squared
length. Its rank rules out any lower dimension.
\end{remark}

\section{A finite conditional comparison at thirteen atoms}
\begin{theorem}[Closed matching-length profiles]\label{th:profiles}
Let $X$ be a stationary thirteen-atom configuration in $\R^3$, in the
pair-minimum units of Section~1, with all pair distances at least $21/32$.
Every global minimizer of $\mathcal E$ on thirteen atoms is such a
configuration. Choose six disjoint pairs among the atoms, leaving one
singleton. Suppose each of the six matched lengths belongs to a closed bin
between successive entries of
\[
 (36,40,48,56,64,72,80,96,112,128,142)/32.
\]
Number the bins from 0 to 9. Sort the six bin indices to form a profile $P$.
The finite test below defines $1{,}834$ profiles for which
\[
 \mathcal E(X)\ge -\frac{17729947}{400000}
     =-44.3248675>\Ih .
\]
The total number of sorted profiles is $5{,}005$; $3{,}171$ remain unresolved
by this test. A single certified matching suffices to exclude $X$.
A length at a common endpoint may use either containing bin.
No bound on the other $72$ lengths or on the diameter is assumed.
\end{theorem}

\begin{proof}[Proof with an exact interval calculation]
\emph{Minimizers.} Global minimizers exist and every one has all pair
distances greater than $0.684>21/32$, by Yuhjtman~\cite[Proposition~3.2 and
Corollary~3.3]{yuhjtman}, whose potential is $-W$ in our units. A minimizer
is stationary.

\emph{An identity on one matching.}
Put $W_t(q)=W(q)+tq^{-3}$ with $t\in\{-1/5,0,1/5\}$.
At stationarity $A=B$ gives $\sum W_t=(1-t)\mathcal E(X)$.
Write the endpoints of dimer $i$ as $m_i\pm p_i/2$, and the singleton as $o$.
Give these endpoints respective velocities $\pm p_i/2$, and $o$ velocity
zero. Write $\dot q$ for the derivative under these velocities.
For each fixed $t$ and $\alpha\in\{-1/500,0,1/500\}$, stationarity gives
\begin{equation}\label{eq:tilt}
 (1-t)\mathcal E(X)=\sum_e\bigl[W_t(q_e)+\alpha W'(q_e)\dot q_e\bigr].
\end{equation}
Group the 78 terms as six internal dimer edges, six singleton blocks of two
edges, and fifteen two-dimer blocks of four edges. Minimizing separately on
these blocks gives a lower bound on the sum for that same $t,\alpha$.

\emph{Geometry and forces in a two-dimer block.}
Take squared dimer lengths $D=|p_i|^2$, $F=|p_j|^2$. In sign order
$(++,+-,-+,--)$ let the four cross squared lengths be $(x,y,z,u)$.
Expanding their squares yields
\begin{align*}
 M&=x+y+z+u-D-F=4|m_i-m_j|^2,\\
 a&=x+y-z-u=4(m_i-m_j)\cdot p_i,\\
 b&=y+u-x-z=4(m_i-m_j)\cdot p_j,\\
 c&=y+z-x-u=2p_i\cdot p_j .
\end{align*}
The Gram matrix of $2(m_i-m_j),p_i,p_j$ has diagonal $(M,D,F)$ and
upper off-diagonal $(a/2,b/2,c/2)$. In particular $M\ge0$,
$a^2\le4MD$, $b^2\le4MF$, $c^2\le4DF$ and
\begin{equation}\label{eq:det}
 4MDF+abc-Mc^2-Db^2-Fa^2\ge0 .
\end{equation}
For signs $\sigma,\tau\in\{-1,1\}$ on the two dimers, direct differentiation
of $q_{\sigma\tau}=|m_i-m_j+(\sigma p_i-\tau p_j)/2|^2$ gives
\[
 \dot q_{\sigma\tau}
  =\tfrac12(q_{\sigma\tau}-q_{-\sigma,-\tau}+D+F-\sigma\tau c).
\]
The same calculation gives $\dot q=2D$ on an internal dimer edge
and $\dot q=(q-q_{\rm other}+D)/2$ on one singleton arm,
where $q_{\rm other}$ is the opposite arm's squared length.

\emph{Long edges.} Let $\ell_i=\sqrt D$, $\ell_j=\sqrt F$. The cross edges
$\sigma\tau$ and $-\sigma,-\tau$ are joined by a path through the two dimers,
so their lengths differ by at most $L=\ell_i+\ell_j$; for the two arms of a
singleton block take $L=\ell_i$. Writing $r$ for the length of the edge and
$r'$ for the opposite one, $|q-q'|=|r-r'|(r+r')\le L(2r+L)$. Also
$0\le D+F-\sigma\tau c=|\sigma p_i-\tau p_j|^2\le L^2$, and likewise
$0\le D\le L^2$. Since $|W'(q)|\le6q^{-4}=6r^{-8}$ for $q\ge1$,
\begin{equation}\label{eq:tail}
 |W'(q)\dot q|\le3\rho^{-8}\bigl(L(2\rho+L)+L^2\bigr)
 \qquad\text{whenever } r\ge\rho\ge1,
\end{equation}
because the right side decreases in $\rho$.

\emph{Finite enclosures.} Use the following endpoints divided by $32$:
\[
\begin{gathered}
 21,23,25,26,28,30,32,34,36,38,40,42,44,46,48,50,54,56,58,62,64,\\
 68,72,76,80,84,88,92,96,104,112,120,128,136,142 .
\end{gathered}
\]
Together with the unbounded cell $[142/32,\infty)$ they enclose every
length of $X$ in a closed cell. Internal edges use elementary intervals
contained in their profile bin. Singleton and cross edges range over all
cells. For each triangle involving a dimer, require that its two other
lengths can satisfy the triangle inequalities for that bin. For two dimers
independently reverse endpoint labels to put a shortest cross edge first,
so only ordered cell indices with the first no larger than the other three
need be enumerated. For lengths on cell boundaries an assignment in this
order always exists. When all four cross cells are bounded, reject a cell
when $M\ge0$, one of the three squared inequalities above, or
\eqref{eq:det} fails throughout its enclosure. In the determinant, bound
$4MDF+abc$ upwards and the three subtracted nonnegative terms downwards,
using $\max(0,\inf M)$ wherever needed. When a cross cell is unbounded no
such rejection is made, and $c$ is enclosed by $|c|\le2\ell_i\ell_j$.
These tests never discard a realizable tetrahedron.

For $q\in[l,h]$, minimize $v^2-2(1-t/2)v$ over
$v\in[h^{-3},l^{-3}]$ by clamping $1-t/2$ to that interval; on the
unbounded cell use $v\in[0,l^{-3}]$.
Enclose $W'(q)=6q^{-4}(1-q^{-3})$ by multiplying the two factor
intervals. Round the initial energy bounds down and the derivative intervals
outwards to multiples of $10^{-6}$. Multiply by the interval for
$\alpha\dot q$, using both endpoint signs, and round its lower end down again.
For an edge in the unbounded cell, bound $|\alpha W'(q)\dot q|$
by~\eqref{eq:tail} with $\rho=142/32$ and $L$ at the upper ends of the
dimer bins. For a bounded edge whose opposite edge is unbounded,
enclose $q-q'$ in $[-L(2h+L),\min(h^2-(142/32)^2,L(2h+L))]$, where $h$ is
the upper end of its cell. These bounds are rounded outwards in exact integer
arithmetic.
These operations give lower bounds for an internal edge, a singleton block
and a cross block as a function of their dimer bins. Take the minimum over
all their surviving cells, sum the appropriate entries of these
tables, and divide by $1-t>0$. Maximization over $t,\alpha$ preserves a valid
lower bound. This block test alone gives strict comparison on $1{,}620$
profiles.

\emph{Two seven-site subsets.}
For $\alpha=0$, split the six dimers into two triples in all
$\binom63$ ordered choices of the first triple. Include the singleton in
both subsets. They share one vertex and have disjoint internal edge sets.
The nine cross blocks between the triples account for the remaining 36
edges. For any ordinary $k$-site lower bound $L$, the corresponding tilted
sum is at least $(1-t/2)^2 L$, because replacing $q^{-3}$ by
$q^{-3}/(1-t/2)$ is a common change of scale for that subset.
Use $L_6=-12.712063$ and $L_7=-16.505385$, both rounded down from
Li~\cite[Theorems~1.1--1.2]{li}. For the first subset use the greater of
its block sum and its tilted seven-site bound. For the second, replace the
six-site internal sum by the greater of its block sum and its tilted
six-site bound, add the singleton arms, then take the greater of that result
and the tilted seven-site bound. Add the nine cross blocks. Round each
small-cluster lower bound down to millionths. Take the maximum of the
resulting bounds after dividing by $1-t$ and the block test already obtained.

\emph{Verdict.} There are $\binom{15}{6}=5{,}005$ nondecreasing profiles.
For each, let $N_P$ be the resulting integer lower-bound numerator with
denominator $12{,}000{,}000$. This denominator works since
$12/(1-t)$ is an integer at all three tilts. The rule for inclusion is
\[
 6481\,N_P>-287282\cdot12{,}000{,}000 .
\]
Exact enumeration gives $1{,}834$ inclusions; the least included lower
bound occurs at profile \texttt{233689} and is
$-17729947/400000$. Its margin is $5013493/2592400000$.
The complete integer numerators and classifications are in
\texttt{profiles/profiles.csv}; the supplied checker reconstructs
every entry from the stated grid, potentials and small-cluster bounds.
\end{proof}

The classification concerns entire continuous sets of configurations with
the stated distances. It is independent of connectivity and uses no Hessian
assumption. A surviving profile asserts neither realizability nor the
existence of a stationary point. The icosahedron itself has the profile
\texttt{333333} (antipodal shell pairs, centre as singleton), which is
unresolved by the matching test. This test alone gives no covering
argument for the equality case.

\section{Local uniqueness near the icosahedron}\label{sec:local}
Label the atoms of the optimally scaled centred icosahedron as
$X^*=(x^*_0,\ldots,x^*_{12})$, with $x^*_0=0$. For a labelled configuration $X$
put
\[
 d(X)=\min_{g\in\mathrm{SE}(3)}\lVert gX-X^*\rVert_2 ,
\]
the Euclidean norm on $\R^{39}$ after the best proper rigid motion, in the
pair-minimum units of \Cref{sec:scale}.

The curvature and derivative constants below are conservative
one-sided bounds.
\begin{theorem}[Local uniqueness]\label{th:local}
Let $\lambda=53.47203$, $M_3=99243.8$ and
$r_0=8001/5000000=1.6002\times10^{-3}$. If $d(X)\le r_0$, then
\[
 \mathcal E(X)-\Ih\ \ge\ \Bigl(\frac\lambda2-\frac{M_3}{6}\,d(X)\Bigr)d(X)^2
 \ \ge\ 0 ,
\]
and the bracket is positive since $r_0M_3<3\lambda$. Hence
$\mathcal E(X)\ge\Ih$ on this neighbourhood, with equality only when $X$ is a
proper rigid motion of $X^*$.
\end{theorem}

\begin{proof}
\emph{Gauge.} The minimum defining $d$ is attained, since the rotation group
is compact and the optimal translation matches centroids. Let $g$ attain it,
$Y=gX$ and $\Delta=Y-X^*$. For every skew matrix $S$ the derivative of
$\lVert e^{\varepsilon S}Y-X^*\rVert^2$ at $\varepsilon=0$ vanishes, which
gives $\langle SY,X^*\rangle=0$, that is $\langle SX^*,\Delta\rangle=0$.
Translations give $\sum_i\Delta_i=0$. So $\Delta$ is orthogonal to the
six-dimensional space $Z$ spanned by infinitesimal rigid motions at $X^*$,
and $\mathcal E(X)=\mathcal E(X^*+\Delta)$ with $\lVert\Delta\rVert=d(X)$.

\emph{Exact Hessian.} Write $x^*_i=\rho v_i$, where $v_0=0$ and
$v_1,\ldots,v_{12}$ are the cyclic permutations of $(0,\pm1,\pm\varphi)$, and
put $t=\rho^{-6}=|v_1|^6\cdot24256/19443\in\mathbb Q(\sqrt5)$. For a pair
with $w=v_i-v_j$ and $s=|w|^2\in\mathbb Q(\sqrt5)$, differentiating
$W(\lvert x_i-x_j\rvert^2)$ twice gives the $3\times3$ block
\[
 \rho^{-8}\bigl[(12s^{-4}-12ts^{-7})I+(168ts^{-8}-96s^{-5})ww^{\mathsf T}\bigr]
\]
with the usual signs in the $(i,i),(j,j),(i,j),(j,i)$ positions. So the
Hessian is $\rho^{-8}\bar H$ with $\bar H$ a $39\times39$ matrix over
$\mathbb Q(\sqrt5)$. In exact arithmetic over $\mathbb Q(\sqrt5)$ we check
three things. The gradient
$\rho^{-7}\sum_j(12s^{-4}-12ts^{-7})(v_i-v_j)$ vanishes at every atom.
$\bar H$ annihilates the three translations and the three rotations
$e_k\times v_i$. And
$\bar H+ZZ^{\mathsf T}-\bar\lambda I$ has a symmetric elimination with
$39$ positive pivots, where $\bar\lambda=116180067/500000000$ and $Z$ has
the six modes as columns. For $\delta\perp Z$ the middle term vanishes, so
$\delta^{\mathsf T}\bar H\delta\ge\bar\lambda\lVert\delta\rVert^2$. With a
rational lower bound for $\rho^{-8}=t^{4/3}$ this gives
$\Delta^{\mathsf T}\nabla^2\mathcal E(X^*)\Delta\ge\lambda\lVert\Delta\rVert^2$.

\emph{Third derivatives.} For $f(u)=\phi(|u|)$ with
$\phi(r)=r^{-12}-2r^{-6}$, a unit vector $\delta$ and $a=\delta\cdot u/|u|$,
\[
 D^3f(u)[\delta,\delta,\delta]=\phi'''(r)a^3
 +3a(1-a^2)\bigl(\phi''(r)/r-\phi'(r)/r^2\bigr),\qquad r=|u| .
\]
Since $|a(1-a^2)|\le2/(3\sqrt3)$, its modulus is at most
$c_3(r)=2184r^{-15}+672r^{-9}+\tfrac2{\sqrt3}(168r^{-15}+96r^{-9})$, a
decreasing function. On the segment from $X^*$ to $X^*+\Delta$ every pair
distance is at least its value at $X^*$ minus $\sqrt2\,r_0$. For a direction
$h\in\R^{39}$ put $\delta_{ij}=h_i-h_j$. Then
$|\delta_{ij}|\le\sqrt2\lVert h\rVert$ and
\[
 \bigl|D^3\mathcal E[h,h,h]\bigr|\le\sum_{i<j}c_{ij}|\delta_{ij}|^3
 \le\sqrt2\lVert h\rVert\sum_{i<j}c_{ij}|\delta_{ij}|^2
 \le\sqrt2\,\nu\lVert h\rVert^3 ,
\]
where the $c_{ij}$ are rational upper bounds for $c_3$ at the lowered
distances. The constant $\nu=7017161/100$ is checked to dominate the weighted
Laplacian $(c_{ij})$, by exact elimination of $\nu I$ minus that Laplacian.
Hence $\sqrt2\,\nu<1.4143\,\nu<M_3$ bounds the third derivative on the segment.

\emph{Taylor.} With zero gradient, the Lagrange form of the remainder for
$\sigma\mapsto\mathcal E(X^*+\sigma\Delta)$ gives the displayed inequality.
\end{proof}

The verifier \texttt{local/verify\_local.py} reads
\texttt{local/certificate.json}.

\begin{corollary}[Profiles touched by the neighbourhood]\label{cor:local}
In the notation of Theorem~\ref{th:profiles}, the centre is the singleton
of every admissible matching of the icosahedron. The shell pairs with a
length in a bin are the $30$ second-neighbour pairs, of length about
$1.640$ (bin 2), and the $6$ antipodal pairs, of length about $1.928$ (bin 3).
Perfect matchings of the shell by such pairs exist with exactly $k$
antipodal pairs for $k\in\{0,1,2,3,4,6\}$, and for no other $k$. Every
configuration with $d(X)\le r_0$ keeps all these lengths strictly inside
their bins. So the neighbourhood of Theorem~\ref{th:local} lies inside the
six profiles $2^{6-k}3^k$, $k\in\{0,1,2,3,4,6\}$, which are all unresolved
by the test of Theorem~\ref{th:profiles}. The local estimate applies
only in the stated ball. This test leaves the rest of these cells
and profile \texttt{233333} undecided.
\end{corollary}

\section{Rank three: which cuts matter}\label{sec:rank}
\Cref{th:obstruction} shows that the subset bounds remain compatible
with configurations below $\Ih$ even in $\R^4$. This section asks which
inequalities that hold for rank-three Gram matrices close that gap, at
least near $X^*$. For points $x_i\in\R^d$ and $S\subseteq\{0,\ldots,12\}$
let $M_S=\sum_{i\in S}(x_i-\bar x_S)(x_i-\bar x_S)^{\mathsf T}$ be the centred
scatter matrix, with eigenvalues $\lambda_1\ge\lambda_2\ge\cdots$. It has the
nonzero spectrum of the centred Gram matrix of $S$. In $\R^3$ every $M_S$ has
rank at most three, so for every $S$
\begin{align*}
 \text{(F)}&\quad \lVert M_S\rVert_F^2\ge(\operatorname{tr}M_S)^2/3
   \qquad\text{(as in~\cite[after (43)]{li})},\\
 \text{(K)}&\quad \lambda_1\ge\operatorname{tr}M_S/3,\quad
   \lambda_1+\lambda_2\ge2\operatorname{tr}M_S/3
   \qquad\text{(Ky Fan)},\\
 \text{(L$_\varepsilon$)}&\quad \lambda_4\le\varepsilon\operatorname{tr}M_S
   \qquad(\varepsilon\ge0).
\end{align*}
Only (L$_0$) on every five-point subset is equivalent to lying in a
three-dimensional affine subspace. The mechanism below is the compressed
centre. At $X^*$ the twelve centre bonds have $q=R^2<1$, where $W'<0$. So
lifting the centre into a fourth coordinate by $h$ changes exactly those
twelve lengths, to $q=R^2+h^2$, and
\begin{equation}\label{eq:lift}
 \mathcal E(X_h)=\Ih+12\bigl[W(R^2+h^2)-W(R^2)\bigr]<\Ih
 \qquad(0<h^2<1-R^2).
\end{equation}
In $\R^4$ the icosahedron is therefore a saddle point.

\begin{lemma}\label{lm:strict}
Every one of the $7{,}098$ constraints of $\Sigma(c)$ with $5\le|S|\le12$
holds strictly at $X^*$; the smallest relative slack is approximately $2.3\times10^{-3}$.
The only subsets with $|S|\ge5$ whose scatter matrix at $X^*$ is a multiple
of the identity are the shell and the whole cluster.
\end{lemma}
\begin{proof}
Exact computation in $\mathbb Q(\sqrt5)$ with $b_e=s_e^{-3}$, which is
legitimate because each constraint is invariant under dilation
(\texttt{rank/strict\_ico.py}).
\end{proof}

\begin{theorem}[Approximate rank cuts do not suffice]\label{th:approx}
For every $\varepsilon>0$ there are thirteen points in $\R^4$ that satisfy
every constraint of $\Sigma(c)$ and (L$_\varepsilon$) for every $S$, and whose
energy at the optimal scale is below $\Ih$. The same holds with (K) in place
of (L$_\varepsilon$). Explicit certificates give $B^2/A\ge44.336355451$ for
$\varepsilon=1/1000$ and $B^2/A\ge44.420484753$ for (K).
\end{theorem}

\begin{proof}
Take $X_h$. Only the centre bonds change, and they change continuously, so by
\Cref{lm:strict} all subset constraints hold for small $h$. The fourth
unit vector gives $\lambda_4(M_S)\le\sum_{i\in S}(w_i-\bar w_S)^2\le h^2$,
while $\operatorname{tr}M_S$ is bounded below by its least value at $X^*$.
With~\eqref{eq:lift} this proves the first claim. For (K), first stretch
$X^*$ along one axis by $1+\delta$ and then lift the centre. The whole-set
scatter matrix becomes $\operatorname{diag}(a,a,a(1+\delta)^2,12h^2/13)$,
with $a=\frac13\sum|x^*_i|^2$. Both Ky Fan inequalities then hold when
$h^2\le\frac{13}{24}a(2\delta+\delta^2)$, which is linear in $\delta$. The
energy gained from the lift is linear in $h^2$, while the stretch costs only
$O(\delta^2)$. Every other subset with $|S|\ge5$ is either anisotropic at
$X^*$, where (K) holds strictly, or is the shell, which stays
three-dimensional. The certificates (\texttt{rank/rank\_certificate.json},
replayed exactly by \texttt{rank/verify\_rank.py}) use $h=1/50$, and
$\delta=1/500$ with half the admissible $h^2$, with coordinates rounded to
$10^{-12}$.
\end{proof}

The margins in the preceding approximate rank tests are conservative.
The Frobenius cut behaves differently. At the icosahedron its first
variation along any displacement of the points vanishes. The first
constraint on a lift therefore appears at second order.

\begin{theorem}[The Frobenius cut is sharp at second order]\label{th:frob}
Let $d\ge4$ and let $X(\sigma)$, $\sigma\in[0,\sigma_0)$, be a $C^2$ curve of
thirteen-point configurations in $\R^d$ with $X(0)=X^*\subset\R^3$, along
which (F) holds for the whole cluster. Write $X'(0)=(\delta,h)$ with
$\delta\in(\R^3)^{13}$ and $h\in(\R^{d-3})^{13}$, and let $\delta_\perp$ be
the part of $\delta$ orthogonal to the rigid motions of $\R^3$ at $X^*$. Then
either $(\delta,h)$ is tangent to the orbit of $X^*$ under rigid motions of
$\R^d$, or $\delta_\perp\ne0$ and
\[
 \mathcal E(X(\sigma))\ \ge\ \Ih+\tfrac12\rho^{-8}\cdot\tfrac1{100}\,
   \lVert\delta_\perp\rVert^2\sigma^2+o(\sigma^2).
\]
Without (F), the curve $\sigma\mapsto X_\sigma$ of~\eqref{eq:lift} lowers the
energy at second order.
\end{theorem}

\begin{proof}
Since $\nabla\mathcal E(X^*)=0$, the energy is
$\Ih+\frac{\sigma^2}2[\delta^{\mathsf T}H\delta+\sum_k h_k^{\mathsf T}L_wh_k]
+o(\sigma^2)$, where $h_k$ is the $k$th extra coordinate and $L_w$ is the
Hessian for displacements along one extra axis. This is the Laplacian with
pair weights $2W'(q_{ij})$. Cross terms vanish because $\mathcal E$ is even
in every extra coordinate. Write the whole-cluster scatter matrix as
$M=M_0+\sigma M_1+\sigma^2M_2+o(\sigma^2)$, with $M_0=aI_3\oplus0$. Put
$F=\lVert M\rVert_F^2-(\operatorname{tr}M)^2/3$. Then $F(M_0)=0$, and the
first-order term is $-2a\operatorname{tr}(M_1)_{ww}=0$, so
\[
 F=\sigma^2\Bigl[\lVert\operatorname{dev}D(\delta)\rVert_F^2
   +2\lVert C\rVert_F^2-2a\eta\Bigr]+o(\sigma^2),
\]
where $D(\delta)=\sum_i(x^*_i\delta_i^{\mathsf T}+\delta_ix_i^{*\mathsf T})$,
$C=\sum_ix^*_ih_i^{\mathsf T}$, and $\eta=\sum_i|h_i-\bar h|^2$. Terms
in $X''(0)$ cancel between $\lVert M\rVert^2$ and the trace. Hence (F)
forces $\eta-\lVert C\rVert^2/a\le\lVert\operatorname{dev}D\rVert^2/(2a)$.
Here $\eta-\lVert C\rVert^2/a$ is the variance of $h$ left after removing
its part that is linear in $x^*$, that is, after removing rotations into
the extra axes.

Exact computation in $\mathbb Q(\sqrt5)$ (\texttt{rank/second\_order.py})
proves three facts about the rescaled matrices $\bar H=\rho^8H$ and
$\bar L_w=\rho^8L_w$. First, $\bar L_w$ annihilates the three coordinate
functions. Second, $\bar L_w-\bar\mu_cP\succeq0$ with kernel spanned by
$\mathbf 1$ and the centre-lift mode, where $P=I-J/13$ and
$\bar\mu_c=13(12s_c^{-4}-12ts_c^{-7})<0$ with $s_c=|v_1|^2$. So the
centre lift is the most efficient way to use the variance $\eta$. Third,
$\bar H-\frac{|\bar\mu_c|}{8|v_1|^2}K+ZZ^{\mathsf T}-\frac1{100}I\succ0$,
where $K(\delta)=\lVert\operatorname{dev}D_v(\delta)\rVert^2$ is $D$ computed
with $v$ in place of $x^*$. Rigid motions annihilate $K$, as
$\sum_iv_iv_i^{\mathsf T}$ is a multiple of $I$. Combining these with
$a=4\rho^2|v_1|^2$ and $D=\rho D_v$ bounds the second-order energy below by
$\rho^{-8}\frac1{100}\lVert\delta_\perp\rVert^2$. If $\delta_\perp=0$ then
$K=0$, so the residual variance vanishes, each $h_k$ is affine in $x^*$, and
$(\delta,h)$ is tangent to the rigid orbit.
\end{proof}

A floating-point eigenvalue computation shows the margin is thin. With the
Frobenius allowance multiplied by $1.10$, the form in the third check has a
negative direction, and the exact test rejects the factor $6/5$
(\texttt{rank/second\_order.py}). Replacing $3$ by any $\tau>3$ in (F) leaves positive slack
$3a^2(1-3/\tau)$ at $X^*$ itself, so the lift wins again.

\emph{Exploratory computation away from $X^*$.}
\Cref{th:frob} is local. For a numerical test in $\R^4$ we
examined $79$ saved endpoints at $\tau=3$, from $40$ random starts,
$20$ perturbed icosahedra and $19$ completed continuations. Seven
unfinished continuations are excluded. The search used SLSQP with
$\sum_i |x_i|^2=13$ and tightened each subset constant to
$\widehat c_m=(1-10^{-4})c_m$. We counted an endpoint as numerically
feasible if both the minimum of $1-B_S^2/(\widehat c_m A_S)$ over
$5\le m\le12$ and the minimum Frobenius slack over $5\le m\le13$
were at least $-10^{-8}$. Of the $79$ endpoints, $53$ passed.
None of those $53$ had scale-optimized energy below $\Ih-10^{-6}$.
The lowest energy agrees with $\Ih$ to six decimal places.

The file \texttt{rank/frobenius.json} preserves the endpoints and
starting witness. The \texttt{frobenius} stage recomputes the statistics
from the coordinates. Repeating the optimization can give different trajectories.
This experiment gives no global bound. Whether the subset inequalities
with their original constants together with (F) force the icosahedral
bound in every dimension remains unresolved.

\section{Energy accounting cannot force near-contacts}\label{sec:accounting}
Can a sum of pair energies and upper bounds on neighbour counts
alone force a short contact? The following obstruction concerns
a relaxation in which distances need not be simultaneously realizable.

\begin{proposition}[Accounting obstruction]\label{pr:accounting}
Assign the same length $r=119/100$ to all $78$ pairs. This assignment
satisfies the distance floor $r\ge0.684$. It also satisfies every per-vertex
bound of the form ``at most $K(t)$ other atoms within distance $t$'' with
$K(t)\ge12$ for $t\ge1$, assuming nonnegative count bounds at smaller radii.
Its pair-energy sum is $78\,W(r^2)=-45.2618\ldots<\Ih$, and no pair lies in
$[1-\varepsilon,1+\varepsilon]$ for any $\varepsilon<19/100$. Hence no argument
that combines only pair-energy accounting, the distance floor and per-vertex
packing bounds can force even one near-contact with $\varepsilon<0.19$.
More precisely, it cannot force one for $\varepsilon<\rho^*-1=0.19525\ldots$,
where $\rho^*=(1-\sqrt{1+\Ih/78})^{-1/6}$ is the largest common length with
$78\,W\le\Ih$.
\end{proposition}

\begin{proof}
The value $78\,W(1.19^2)$ is an exact rational computation. The bound
$K(t)\ge12$ holds for every valid packing bound with $t\ge1$, since twelve
unit vectors with pairwise distances at least $1$ exist (the kissing
configuration). Every vertex of the assignment has exactly twelve neighbours.
\end{proof}

The assignment has no realization in $\R^3$, since thirteen
equidistant points require dimension at least twelve. The projection
and angular arguments in \Cref{app:tools} retain information
about a common configuration.

\section{Centred shells under weaker force assumptions}\label{sec:shell}
We next seek comparisons using only the force on one distinguished
atom, leaving the other twelve forces unrestricted. Spherical
linear-programming bounds apply to this setting. We apply them to the model in which one atom, the
\emph{centre}, is at the same distance $R$ from all twelve others. Put the
centre at the origin and write the other atoms as $Ru_1,\ldots,Ru_{12}$ with
unit vectors $u_i$, and set $y=R^{-6}$. Then
\[
 \mathcal E=12\,W(R^2)+\sum_{i<j}f_y(u_i\cdot u_j),\qquad
 f_y(t)=W\bigl(2R^2(1-t)\bigr)=\frac{y^2}{64(1-t)^6}-\frac{y}{4(1-t)^3}.
\]
The centred icosahedron of radius $R$ has energy
$E_{\mathrm{ico}}(R)=Ay^2-2By$ with $A=58329/2048$ and $B=1137/32$. Its minimum over $R$ is
$-B^2/A=\Ih$, attained at $y^*=B/A=24256/19443$, so the optimal radius is $R^*\approx0.96381$
(the radius denoted by $\rr$ in \Cref{sec:scale}).

\begin{theorem}[Centred shells]\label{th:shell}
Let $0<R\le3/2$ with $R\ne1$, let $u_1,\ldots,u_{12}$ be distinct unit
vectors, and suppose the force on the centre vanishes. Then
$\mathcal E\ge\Ih$, with equality only when $R=R^*$ and the $u_i$ are the
vertices of a regular icosahedron. If moreover
$R\le(25/29)^{1/6}$, then $\mathcal E\ge E_{\mathrm{ico}}(R)$.
At each such radius the icosahedron is the best centred shell.
\end{theorem}

\begin{proof}
\emph{Force balance.} The force on the centre is
$2RW'(R^2)\sum_iu_i$, and $W'(q)=6q^{-7}(q^3-1)$ vanishes only at $q=1$.
So $\sum_iu_i=0$ when $R\ne1$.

\emph{The bound.} Let $P_k$ be the Legendre polynomials and
$S_k=\sum_{i,j}P_k(u_i\cdot u_j)$. By the addition theorem~\cite[Theorem~3.3]{dgs}, $S_k\ge0$ for
every $k$; also $S_0=144$ and $S_1=\lvert\sum_iu_i\rvert^2=0$. Let
$h=\sum_{k\le5}a_kP_k$ be a polynomial with $h\le f_y$ on $[-1,1)$ and
$a_2,\ldots,a_5\ge0$; the sign of $a_1$ is free. Then
$\sum_{i\ne j}f_y\ge\sum_{i\ne j}h=\sum_ka_kS_k-12h(1)\ge144a_0-12h(1)$, so
\[
 \mathcal E\ \ge\ \mathcal B(y)=12(y^2-2y)+72a_0-6h(1).
\]
This adapts the method of Yudin~\cite[Theorem~1]{yudin} in the
polynomial form of Cohn and Kumar~\cite[Proposition~4.1]{ck}.
Two sign conditions can be dropped here. We keep the constant
contribution $144a_0$ exactly, whatever its sign. The entire
degree-one contribution to the sum including the diagonal vanishes
by force balance.

\emph{The certificates.} Each certificate is a polynomial
$h_y=\frac{y^2}{64}H_6-\frac y4H_3+\lambda b$ with $b=(t+1)(5t^2-1)^2$,
where $H_6$ and $H_3$ are the quartic Hermite interpolants of $(1-t)^{-6}$
and $(1-t)^{-3}$ at $-1$ and, with first derivatives, at $\pm\sigma$. It
comes with an interval $[y_{\rm lo},y_{\rm hi}]$. Check $a_k$ and its
first derivative at $y_{\rm lo}$ for $2\le k\le4$. Both are nonnegative
and the quadratic coefficient is positive. The constant $a_5$ is
nonnegative. To check $h_y\le f_y$, divide $64(1-t)^6(f_y-h_y)$ by
$(t+1)(t^2-\sigma^2)^2$. The quotient has degree at most five in $t$
when $\lambda=0$ and degree six in case (b). It is quadratic in $y$.
On $[-1,1]$ its leading coefficient is positive, as are its value and
first $y$-derivative at $y_{\rm lo}$. This suffices throughout the interval.
\begin{enumerate}
\item[(a)] $\sigma=1/\sqrt5$, $\lambda=0$, $y\ge139712/115629$. Then
$H_6=\frac{1}{256}(61725t^4+96875t^3+29685t^2-9375t-3906)$ and
$H_3=\frac1{64}(950t^4+1625t^3+745t^2+75t+13)$. The polynomial $h_y$ equals $f_y$ at
the icosahedral inner products $-1,\pm1/\sqrt5$, and the icosahedron is a
spherical $5$-design, so $\mathcal B(y)=E_{\mathrm{ico}}(R)$.
The left end is the root of $a_2$.
\item[(b)] $\sigma=1/\sqrt5$, $\lambda=2471/100000$,
$29/25\le y\le139712/115629$. The bump $b$ vanishes at the icosahedral inner
products, raises $a_2,a_3,a_4$, and has $a_5>0$. It leaves $\mathcal B$
unchanged, so again $\mathcal B(y)=E_{\mathrm{ico}}(R)$.
\item[(c)] $39$ certificates with $\lambda=0$ and $\sigma$ between $23/50$ and
$39/50$. They cover $871/10000\le y\le29/25$, which contains
$64/729\le y\le 29/25$, that is $(25/29)^{1/6}\le R\le3/2$. On each interval the quadratic
$\mathcal B(y)$ is checked to exceed $\Ih$ exactly.
\end{enumerate}
In (a) and (b), $\mathcal E\ge E_{\mathrm{ico}}(R)\ge\Ih$, with the second
equality only at $y^*$. In (c), $\mathcal E>\Ih$.

\emph{Equality.} Equality forces $y=y^*$, which lies inside the range of (a). There
$a_2,a_3,a_4>0$ ($a_2=6914855/42003361$). So $S_1=\cdots=S_4=0$ and the $u_i$ form a
spherical $4$-design by the addition formula and the harmonic
criterion~\cite[Theorems~3.3 and~5.2]{dgs}. Equality also forces every inner product
into $\{-1,\pm1/\sqrt5\}$, the zero set of $f_{y^*}-h_{y^*}$. The design
identities $\sum_jt_{ij}=0$, $\sum_jt_{ij}^2=4$ and $\sum_jt_{ij}^4=12/5$, with
$t_{ij}=u_i\cdot u_j$, give each $u_i$ one antipode and five neighbours at each of
$\pm1/\sqrt5$. Choose one vector from each antipodal pair. Their Gram matrix
is $I+S/\sqrt5$, where $S$ is a symmetric $\pm1$ matrix of order $6$ with
zero diagonal. The Gram matrix has rank $3$. So $-\sqrt5$ is an eigenvalue of
$S$ of multiplicity $3$. Since $\operatorname{tr}S=0$ and
$\operatorname{tr}S^2=30$, the Cauchy--Schwarz inequality forces the other three
eigenvalues to equal $\sqrt5$. Hence $S^2=5I$. The $384$ such matrices form a single
class under permutation and sign changes, by exhaustive check. So the Gram
matrix, and with it the configuration, is that of the icosahedron.
\end{proof}

The certificates were generated in exact arithmetic and checked
with Sturm sequences. The independent verifier
\texttt{shell/verify\_shell.py} uses
divided differences over $\mathbb Q$ and $\mathbb Q(\sqrt5)$, Bonnet's
recursion, and Bernstein coefficients with subdivision.
The verifier also confirms the coverage and the equality-case enumeration.
\Cref{th:shell} uses neither the distance floor nor any
small-cluster input. It applies to the model in which one
atom is equidistant from all the others.

\begin{proposition}[Force balance is needed]\label{pr:shellnogo}
Drop the force condition. Then no polynomial of degree at most $5$ certifies
the icosahedral shell at $R^*$. That is, no such polynomial satisfies
$h\le f_{y^*}$ on $[-1,1)$, $a_1,\ldots,a_5\ge0$ and
$\mathcal B(y^*)=\Ih$.
\end{proposition}

\begin{proof}
Sharpness forces $h=f_{y^*}$ at $-1,\pm1/\sqrt5$ and, since $\pm1/\sqrt5$
are interior minima of $f_{y^*}-h$, $h'=f'_{y^*}$ there. These five conditions
leave $h=h_{y^*}+\lambda b$. Then $a_1\ge0$ needs
$\lambda\ge85731695/1008080664\approx0.0850$. But $h\le f_{y^*}$ at $t=-19/20$ needs
$\lambda\le0.0431$.
\end{proof}

So the force balance on the centre is a genuine input. Without it the
classical degree-five method of Cohn and Kumar~\cite{ck} fails for this
potential, because the attractive tail makes $a_1$ negative.

\subsection*{Five evaluations give a strict gap}
At $y=24256/19443$ the degree-five obstruction has a quantitative
form. Write $h=\sum_{k=0}^5 a_kP_k$. Suppose $a_1\ge0$ and
$h(t_i)\le f_y(t_i)$ at the five points
\[
 (t_1,t_2,t_3,t_4,t_5)=\tfrac1{100}(-97,-96,-42,-41,46).
\]
Then
\[
 \mathcal B(y)=12(y^2-2y)+72a_0-6h(1)<\Ico-\tfrac{39}{1000}.
\]
This holds even if $a_2,\ldots,a_5$ have arbitrary signs.
For $\mathcal B$ to give the usual energy bound one would impose
nonnegativity and $h\le f_y$ on the whole angular interval.
The five evaluations alone suffice to bound the certificate value.

To check the arithmetic, form the rational matrix $M_{ki}=P_k(t_i)$
with rows $k=0,2,3,4,5$. Solve
\[
 M\lambda=(66,-6,-6,-6,-6)^{\mathsf T}.
\]
Rational elimination gives the componentwise checks
\[
 (5,1,24,4,29)<\lambda<(6,2,25,5,30),\qquad
 6+\sum_i\lambda_i t_i=\frac{845369686}{1373651925}>0 .
\]
Thus $72a_0-6h(1)\le\sum_i\lambda_i h(t_i)$. Substituting
$f_y(t_i)$ in this last sum gives
\[
 \tfrac{39}{1000}<
 \Ico-12(y^2-2y)-\sum_i\lambda_i f_y(t_i)<\tfrac{40}{1000}.
\]
Thus the five rational inequalities suffice. No interpolation
or derivative condition is needed.

\subsection*{Why the certificate looks as it does}
\emph{Which coefficients must vanish.} For any configuration,
\[
S_k=\sum_{i,j}P_k(u_i\cdot u_j)=\frac{4\pi}{2k+1}\sum_m\Bigl|\sum_iY_{km}(u_i)\Bigr|^2.
\]
At the icosahedron the vector $\bigl(\sum_iY_{km}(u_i)\bigr)_m$ is the
degree-$k$ part of an $I_h$-invariant measure. It is therefore an
$I_h$-invariant harmonic of degree $k$. Odd degrees drop out, because the vertex
set is antipodal. For the full icosahedral group $I_h$, the generating
function for the dimensions of the invariant harmonic spaces is
$1/((1-x^6)(1-x^{10}))$ by Meyer~\cite[Table~I, p.~143]{meyer}.
Through degree $14$ only $0,6,10,12$ can occur.

A direct evaluation,
$S_k/12=P_k(1)+P_k(-1)+10\,\mathrm{Even}(P_k)(1/\sqrt5)$, shows that $S_6$,
$S_{10}$ and $S_{12}$ are nonzero; for $1\le k\le14$, $S_k$ vanishes at every other
degree. A sharp certificate needs $\sum_{k\ge1}a_kS_k=0$
at the icosahedron, with every $a_kS_k\ge0$. So $a_6=a_{10}=a_{12}=0$, and every
other coefficient is free in sign as far as sharpness goes. Positivity of
the blocks then forces the radial entries $b_k$ and $e_k$ to vanish in those
degrees too, as in \Cref{th:radial}. The icosahedron is a spherical
$5$-design~\cite[Example~5.8]{dgs}, which is why degree $5$ is the natural first degree.

\emph{Why the force balance enters through degree one.} The degree-one term of
the bound is
$a_1S_1=a_1\lvert\sum_iu_i\rvert^2$, the squared dipole moment of the
shell. The Delsarte--Yudin method needs $a_1\ge0$ because it must cover shells with
any dipole. For this potential the sharp interpolant has $a_1<0$ for every
$y<448/325$ ($R>(325/448)^{1/6}$), and in particular at $R^*$. It rewards dipolar
shells, and the force on the centre, $2R\,W'(R^2)\sum_iu_i$, is exactly the
quantity that rules them out. So $a_1$ plays the role of a Lagrange
multiplier for the centre's equilibrium. For unequal radii the force is
$\sum_ic(r_i)u_i$ with $c(r)\propto rW'(r^2)$, a radially weighted dipole.
Putting $c$ into the radial basis is what makes the degree-one block a
multiplier for exactly this constraint, and that is the role of $\zeta$ in
\Cref{th:radial}.

\emph{What a loss of sharpness means.} At degree four the active
constraint is $a_2\ge0$. At degree five the bump in (b) extends the
certified range of fixed-radius optimality to $R=(25/29)^{1/6}$.
For larger radii in (c), the comparison with $\Ih$ can tolerate a
loss of up to $E_{\mathrm{ico}}(R)-\Ih=A(y-y^*)^2$. The certificates
use strictly less than this allowance. They leave the minimizing
shell at those fixed radii undetermined. The finite angular grids and
multistart searches provide
numerical diagnostics only.

\emph{A proof by hand of the degree-four range.} For $R\le(115629/139712)^{1/6}$
the proof of \Cref{th:shell}(a) needs no computer. The Legendre
coefficients of $h_y=\frac{y^2}{64}H_6-\frac y4H_3$ are
$a_k(y)=y\bigl(yA^{(6)}_k/64-A^{(3)}_k/4\bigr)$, with
\[
A^{(6)}=\bigl(\tfrac{9167}{128},\tfrac{24375}{128},\tfrac{192715}{896},
\tfrac{19375}{128},\tfrac{12345}{224}\bigr),\quad
A^{(3)}=\bigl(\tfrac{677}{96},\tfrac{525}{32},\tfrac{10915}{672},
\tfrac{325}{32},\tfrac{95}{28}\bigr),
\]
so $a_2,a_3,a_4\ge0$ exactly when $y\ge\max(139712/115629,832/775,2432/2469)$.
Next, $f_y-h_y=y\,b(t)\bigl(yQ_1(t)-16Q_2(t)\bigr)/\bigl(64(1-t)^6\bigr)$ with $b=(t+1)(5t^2-1)^2$
and explicit quintics $Q_1,Q_2$. In the Bernstein basis of $[-1,1]$ the
coefficients of $Q_1$ are
$\bigl(\tfrac{3129}{8},\tfrac{651}{32},\tfrac{73}{32},\tfrac{13}{32},\tfrac1{10},\tfrac1{32}\bigr)$.
Those of $\frac{139712}{115629}Q_1-16Q_2$ are
$\bigl(\tfrac{4647816}{38543},\tfrac{2732874}{192715},\tfrac{1362332}{578145},
\tfrac{56758}{115629},\tfrac{69856}{578145},\tfrac{4366}{115629}\bigr)$. All are
positive, so $yQ_1-16Q_2>0$ on $[-1,1]$ for $y\ge139712/115629$.

\emph{What fixes the remaining coefficients.} Equality at the icosahedron
forces $h=f_y$ at its inner products $-1,\pm1/\sqrt5$. Since $\pm1/\sqrt5$ are
interior points where $f_y-h\ge0$ vanishes, it also forces $h'=f_y'$ there.
These five conditions determine a quartic uniquely: the Hermite interpolant
$h_y$. Any sharp $h$ of higher degree is $h_y+b(t)p(t)$, and $p$ is
subject to the sign constraints, the vanishing degrees above and $h\le f_y$. This is
the freedom used in certificate (b) and in \Cref{th:radial}. Because
interpolation is linear, $h_y=\frac{y^2}{64}H[g_6]-\frac y4H[g_3]$ with
$g_k=(1-t)^{-k}$, and the Hermite remainder formula gives
\[
 f_y-h_y=(t+1)\bigl(t^2-\tfrac15\bigr)^2\Bigl(\tfrac{y^2}{64}D_6(t)-\tfrac y4D_3(t)\Bigr),
 \qquad D_k(t)=g_k\bigl[-1,s,s,-s,-s,t\bigr],
\]
a divided difference with $s=1/\sqrt5$. Each $g_k$ is absolutely monotone on
$[-1,1)$, so $D_k(t)=g_k^{(5)}(\xi)/5!>0$ for some $\xi$ (Cohn and
Kumar~\cite[Lemma~2.1]{ck}, with repeated nodes handled by continuity).
Thus $h_y\le f_y$ reduces to the single
comparison $yD_6\ge16D_3$, repulsion against attraction. The Bernstein
coefficients above settle it for $y\ge139712/115629$.

\emph{Positivity by harmonic tensors.} The inequality $S_k\ge0$ for
$k=2,3,4$ needs no harmonic analysis. For unit vectors put
$T_2(u)=u\otimes u-\tfrac13I$, $T_3(u)=u^{\otimes3}-\tfrac15\operatorname{sym}(I\otimes u)$
(three terms) and
$T_4(u)=u^{\otimes4}-\tfrac17\operatorname{sym}(I\otimes u\otimes u)+\tfrac1{35}\operatorname{sym}(I\otimes I)$
(six and three terms). With $t=u\cdot v$, the inner products are
\[
 \langle T_2(u),T_2(v)\rangle=\tfrac23P_2(t),\quad
 \langle T_3(u),T_3(v)\rangle=\tfrac25P_3(t),\quad
 \langle T_4(u),T_4(v)\rangle=\tfrac8{35}P_4(t),
\]
so $S_k=c_k\bigl\lVert\sum_iT_k(u_i)\bigr\rVert^2\ge0$ with $c_k>0$, and
$S_1=\lvert\sum_iu_i\rvert^2$. The rest of the proof is the force balance,
$\mathcal E\ge12W(R^2)+72a_0-6h(1)=E_{\mathrm{ico}}(R)$, and
$E_{\mathrm{ico}}(R)\ge\Ih$.

At $R=1$ the central force vanishes for every choice of directions.
The dipole constraint is then unavailable.

\begin{proposition}[The unit shell]\label{pr:unitshell}
For any twelve distinct unit vectors $u_i$ the centred configuration
$\{0,u_1,\ldots,u_{12}\}$ satisfies $\E>-43.937>\Ih$.
\end{proposition}
\begin{proof}
Write $h=\sum_{k=0}^{10}a_kP_k$ for the rational coefficients in
\texttt{shell/r1\_certificate.json}. Take $H=h+1/10000$.
Every nonconstant Legendre coefficient is nonnegative. The polynomial
\[
 1-16(1-t)^3-64(1-t)^6 H(t)
\]
has no roots on $[-1,1]$ by exact Sturm counting and has value one
at $1$. Thus $H(t)<f_1(t)$ for $-1\le t<1$. Summing gives
\[
 \E>-12+72(a_0+10^{-4})-6H(1)
 =-878621157/20000000>-43.937.
\]
The unshifted value $-878753157/20000000$ would be insufficient
for the displayed decimal bound. The proposal grid plays no role
in the proof. The two checks in \texttt{local/independent.py}
and \texttt{shell/r1\_verify.py} use Sturm counting and rational
Bernstein subdivision respectively.
\end{proof}

\begin{proposition}[Large shells]\label{pr:largeshell}
Let $R\ge3/2$, let $u_1,\ldots,u_{12}$ be distinct unit vectors, and suppose the
force on the centre vanishes. Then
$\mathcal E\ge-24(2/3)^6-153/4>-40.357>\Ih$.
\end{proposition}

\begin{proof}
For $R\ge3/2$, put $q=2R^2(1-t)$, with $-1\le t<1$. Then
\[
 -\tfrac58-\tfrac t2\le\min\{-\tfrac98+q/9,-\tfrac18\}.
\]
The right side is at most $-1$ up to $q=9/8$, and $W(q)\ge-1$.
Above that point $W$ increases. On the next three intervals,
$[9/8,3/2]$, $[3/2,4]$ and $[4,\infty)$, respectively, use
\[
 W(9/8)>-\tfrac{23}{24},\qquad
 W(3/2)>-\tfrac98+\tfrac49,\qquad W(4)>-\tfrac18.
\]
These left-endpoint bounds dominate the line on each interval.
The balance condition gives zero total inner product over ordered
pairs including the diagonal. Subtracting the diagonal and halving
therefore gives $-153/4$ for the shell pair lower bound. Adding the
centre bonds gives the claimed $-153/4-24(2/3)^6$.
\end{proof}

Together these results cover every common radius, assuming only
central force balance. The following comparison allows unequal radii
while retaining that weaker force hypothesis.

\subsection*{Unequal shell radii}
Write $r_i=R^*(1+w_i)$. In these units the pair term is
$\Phi(w_i,w_j,t)=y^{*2}Q^{-6}-2y^*Q^{-3}$ with
$Q=(1+w_i)^2+(1+w_j)^2-2(1+w_i)(1+w_j)t$, and the centre bond is
$y^{*2}(1+w)^{-12}-2y^*(1+w)^{-6}$. The obstacle is the degree-two
coefficient: at $y^*$ it is only $a_2=0.165$, against $5.23$ and $5.07$
for the repulsive and attractive parts, so an ellipsoidal deformation of the
shell nearly cancels it. Radial and angular terms must therefore stay
coupled. We use kernels
\[
 K(w_i,w_j,t)=\sum_{k=0}^{14}P_k(t)\,v(w_i)^{\mathsf T}M_k\,v(w_j),\qquad
 v(w)=\bigl(1,\zeta(w),\zeta(w)^2\bigr),
\]
where $\zeta$ is the force-balance function of the centre,
$\zeta(w)=(c(1+w)-c(1))/c'(1)$ with $c(x)=y^*x^{-7}-y^{*2}x^{-13}$
proportional to $rW'(r^2)$. With this basis the force balance
$\sum_ic(1+w_i)u_i=0$ is exactly a linear condition on
$\sum_iv(w_i)u_i$, so the degree-one block needs to be positive only on a
plane. The constant block is $\sum_ka_{k}P_k=h_{y^*}+b\,p$, with $p$ of degree
$9$ and $a_6=a_{10}=a_{12}=0$, the degrees at which the icosahedron has an
invariant harmonic. That makes the kernel sharp at the icosahedron.

\begin{proposition}[Two-term radial kernels fail]\label{pr:twoterm}
No kernel $\sum_kP_k(t)\,v(w_i)^{\mathsf T}M_kv(w_j)$ with $v(w)=(1,w)$,
sharp at the icosahedron, satisfies $\Phi\ge K$ on any window $|w|\le\eta$,
$\eta>0$.
\end{proposition}

\begin{proof}
Fix $t=-1$ and $w_j=0$. Sharpness makes $\Phi-K$ vanish at $w_i=0$.
A nonnegative difference on a two-sided radial interval must have
zero first derivative and nonnegative second derivative there.
But $K$ is affine in $w_i$, whereas
\[
 \Phi(w_i,0,-1)=y^{*2}(2+w_i)^{-12}-2y^*(2+w_i)^{-6}
\]
has quadratic coefficient $-24857473/126010083<0$.
This contradicts the radial second derivative test.
\end{proof}

The basis $(1,\zeta,\zeta^2)$ supplies the missing diagonal terms, and the
$3\times3$ blocks keep them coupled to the angular part.

\begin{theorem}[Centred shells with unequal radii]\label{th:radial}
Let $x_0=0$ and $x_i=r_iu_i$ ($i=1,\ldots,12$) be thirteen distinct points with
unit vectors $u_i$ and $|r_i/R^*-1|\le1/250$, equivalently
$249\rr/250\le r_i\le251\rr/250$. Suppose the force on $x_0$ vanishes. Then
$\mathcal E\ge\Ih$, with equality only for the centred icosahedron.
\end{theorem}

\begin{proof}
For the kernel stored in \texttt{shell/radial\_kernel.json} the following
are verified.
(i) $M_k$ is positive definite for $2\le k\le14$, $k\notin\{6,10,12\}$. At
$k=6,10,12$ the entries $a_k$, $b_k$, $e_k$ vanish and the radial $2\times2$
block is positive definite. $M_1$ is positive definite on the plane orthogonal
to the balance vector, and so is the radial part of $M_0$.
(ii) $\Phi\ge K$ for $|w_i|,|w_j|\le1/250$ and $t\in[-1,1)$.
(iii) The per-atom remainder
$G(w)=y^{*2}(1+w)^{-12}-2y^*(1+w)^{-6}+12b_0\zeta+12e_0\zeta^2-\tfrac12\sum_k v^{\mathsf T}M_kv$
satisfies $G(w)-G(0)=w^2R(w)$ with $R>0$ on the window, and
$72a_0+12G(0)=\Ih$.
Then, as in \Cref{th:shell},
$\sum_{i\ne j}\Phi\ge\sum_{i,j}K-\sum_iK(w_i,w_i,1)$. By the addition
theorem and (i), with the balance for $k=1$,
$\sum_{i,j}K\ge144a_0+24b_0\sum_i\zeta_i+24e_0\sum_i\zeta_i^2$. Hence
$\mathcal E\ge72a_0+\sum_iG(w_i)\ge72a_0+12G(0)=\Ih$. Equality forces every
$w_i=0$, and \Cref{th:shell} finishes the proof.
\end{proof}

\emph{Verification.} For (ii) the pair term is expanded to fifth order in
$u=(w_i+w_j)/2$ and $v=(w_i-w_j)/2$. $\Phi-K$ is even in $v$. The
coefficients are exact rational functions of $t$, and the sixth-order
remainder is bounded over the window. The touching points $t=-1,\pm1/\sqrt5$
are handled by dividing the constant and linear coefficients exactly by
$(t+1)(5t^2-1)^2$ and $(t+1)(5t^2-1)$. On each of $788$ adaptive
$t$-cells, the minimum over the window of the resulting quadratic in $u$ and
$v$ is shown to be nonnegative. For $t\ge9/10$, the repulsive core dominates
the kernel. All of this is exact rational interval arithmetic, in
\texttt{shell/radial\_verify.py}. An independent second checker,
\texttt{shell/radial\_verify2.py}, uses no computer algebra. It computes the
coefficients by truncated power-series arithmetic to seventh order, encloses
the eighth-order remainder by series arithmetic at an interval base point,
and needs $1{,}928$ cells. Both pass; altered kernels fail. The kernel was
\emph{proposed} by a floating-point semidefinite program
(Clarabel~0.11.1 through cvxpy~1.9.4,
tolerances $10^{-7}$, deterministic, no seed). It was then rounded to
rationals, restoring the sharpness equalities exactly.
Only the rounded kernel is checked, and no floating-point
number enters a decision. The evidence level is an exact computer-assisted
proof.

\emph{How far the window goes.} The proposer finds certifiable kernels up
to $\eta=1/250$. At $\eta=0.0045$ the rounded kernel fails the check, and
for $\eta\ge0.005$ the program finds no kernel of this form; this is
numerical, not a proof. Raising the degree of the kernel to $16$ or $18$ does
not help. The binding constraint is the per-atom remainder: if the proposer
drops the condition $G(w)\ge G(0)$, it finds kernels at $\eta=0.008$.
Positive semidefiniteness forces the quartic radial entries to satisfy
roughly $h_k\ge e_k^2/a_k$. The coupling entries $e_k$ are large and
$a_2=0.165$ is small, so the $h_k$ are large, and each atom pays
$-\tfrac12\sum_kh_k\zeta^4$ in $G$. This is the small quadrupole margin
again, now at fourth order in the radii. So the window obtained this way is
about $0.4\%$ of the radius. In contrast, \Cref{lem:sharp}
uses all thirteen force equations. Sampled tests of a $10\%$ window
under the weaker force hypothesis found candidate kernels. Their exact
verification was not completed, so this is evidence only.

\section{What the deletion identity implies}\label{sec:state}
Write $T=11\Ih/13$ and $e(Y)=\min_i\max_{j\ne i}|y_i-y_j|$.
Every pair survives eleven of the thirteen single deletions, so
\[
 \frac1{13}\sum_i\E(X\setminus\{x_i\})=\frac{11}{13}\E(X).
\]
In particular some deletion of a configuration with $\E\le\Ih$ has
energy at most $T$. A separate question, denoted by (L12), asks
whether \emph{every} twelve-point configuration of energy at most $T$
has $e(Y)\le1.1$. The hypotheses differ from those in
\Cref{centred12} both in the energy cutoff and in the absence
of stationarity.

\begin{proposition}
For the unrestricted twelve-point problem,
\[
 \inf_{e(Y)>1.1}(\E(Y)-T)<0.1035<0.0028\,|T|.
\]
Also, replacing $1.1$ by $1.085$ in (L12) makes it false.
\end{proposition}
\begin{proof}
Put one atom at the origin and a second at $(0,0,h)$. Take two regular
pentagons perpendicular to the vertical axis, with radii $r,s$, heights
$a,b$ and azimuths $2k\pi/5,(2k+1)\pi/5$ respectively, $0\le k<5$.
Use the following two exact choices for $(h,r,a,s,b)$.
\begin{align*}
 A&=(1.100001,\ 0.838,\ 0.518,\ 0.900,\ -0.333),\\
 B&=(1.0851,\ 0.8403,\ 0.5111,\ 0.8974,\ -0.3405).
\end{align*}
In both cases the origin has maximum distance $h$ and each ring atom
has a diagonal longer than $h$. Thus $e=h$. For an explicit energy check let
$c=(\sqrt5-1)/4$, $d=-(\sqrt5+1)/4$ and put
\begin{align*}
 U(x,z)&=W(x^2+z^2)+W(x^2+(z-h)^2)
          +\sum_{t\in\{c,d\}}W(2x^2(1-t)),\\
 V(t)&=W((a-b)^2+r^2+s^2+2rst).
\end{align*}
Each pentagon contributes five edges and five diagonals. Across rings the
cosines are $-1,-c,-d$ with multiplicities $5,10,10$. Hence
\[
 \E=W(h^2)+5\{U(r,a)+U(s,b)+V(1)+2V(c)+2V(d)\}.
\]
Substitution gives $T<\E(A)<T+0.1035$ and $\E(B)<T$.
One can bound $\sqrt5$ between $2.236067977499$ and $2.236067977500$
by squaring, then use monotonicity of $W$ on each side of one.
The replay in \texttt{local/independent.py} enumerates the 66 pairs independently.
\end{proof}
This gives an upper bound on the possible margin, with no positive lower
bound implied. For (L12) at its
stated radius, $A$ is above threshold and $B$ has a centre.

\subsection*{Which distance constraints survive averaging?}
For a twelve-point set define $d_i=\#\{j:|y_i-y_j|>1.1\}$. The negation
of centrality requires $d_i\ge1$ at \emph{every} atom. The following
obstruction applies irrespective of the degree of the angular kernels.

\begin{proposition}
No lower bound valid for all twelve-point configurations with
$\sum_i d_i\ge12$ can prove (L12), even with the floor $0.684$. The same
holds if one adds all constraints $\sum_i p(d_i)\ge0$ for polynomials of
degree at most two nonnegative on the integers $1,\ldots,11$.
\end{proposition}
\begin{proof}
Delete a shell vertex of the optimal-scale centred icosahedral trial shape.
Set $y=24256/19443$ and $w=y^2-2y$. All centre bonds contribute $w$.
By vertex transitivity, deleting one shell atom removes one sixth of the
shell--shell energy, leaving
\[
 11w+\tfrac56(\Ico-12w)=w+\tfrac56\Ico<T.
\]
The remaining centre has $d=0$. Each of the five neighbours of the
deleted vertex has $d=6$, and the six other vertices have $d=5$. Indeed
the four squared distances are $R^2$ times $1,2(1\mp1/\sqrt5),4$,
where $R=y^{-1/6}$. Only the last two in increasing order exceed $1.1^2$,
and all exceed $0.684^2$. Thus $\sum d_i=60$. For every quadratic or
lower degree polynomial,
\[
 p(0)+6p(5)+5p(6)=\tfrac32p(1)+\tfrac92p(5)+6p(6).
\]
The right side is nonnegative under the stated hypothesis. This identity
uses real weights and makes no claim of a second realizable configuration.
\end{proof}

The obstruction ends at degree two for this particular example.
The cubic $(d-1)(d-5)(d-6)$ is nonnegative at the integers
$1,\ldots,11$, yet its sum on the fragment is $-30$.
Thus a third moment distinguishes the fragment. It involves up to
three neighbours at the same atom and cannot be read from the
first two moments alone.

\subsection*{What stationarity adds to a deletion}
For a stationary parent, the net physical force $F_i$ on atom $i$ in
the deletion must satisfy, for a single missing point $z$,
\[
 F_i=2W'(|y_i-z|^2)(y_i-z),\qquad i=1,\ldots,12.
\]
These equations are also sufficient for stationarity of the completed
configuration, by cancellation of internal forces. For $F_i\ne0$, $z$
lies on the line through $y_i$ parallel to $F_i$. For $F_i=0$, the
required distance is one. Mere concurrence omits the magnitude equations.

\begin{proposition}
Neither of the pentagon examples $A,B$ above admits a stationary completion by
one atom with all distances at least $0.684$.
\end{proposition}
\begin{proof}
Every distance from the tip $(0,0,h)$ to the other eleven atoms exceeds
one, by direct substitution. The tip feels a strictly downward axial
force by symmetry. Thus the missing atom must lie on the axis. To exert
an upward force it must either be below the tip by less than one or above
it by more than one. In the first case its height is strictly between
$0$ and $h$, impossible since $h<2(0.684)$. In the second it is above
all twelve atoms and more than one from each, so its own force has a
strictly negative vertical component.
\end{proof}
The examples therefore test (L12) for arbitrary deletions, while
the extra force equations exclude both examples for stationary
parents.

\subsection*{A constraint from an outer atom}
If eleven partners of a stationary thirteen-atom configuration
are within $1.1$ of a distinguished atom, the twelfth must be
strictly within $2.1$. Otherwise its force from each of the eleven
has nonpositive outward component, and the distinguished atom
contributes a strictly inward component. This conclusion needs
no energy threshold.

\section{Inputs, literature and verification scope}\label{sec:inputs}
\emph{Small-cluster inputs.} Li~\cite{li} (arXiv, 27 November 2026) states
$E_6=-3267/257$ (Theorem~1.1), the exact seven-atom minimum $E_7$ attained
only by the pentagonal bipyramid (Theorem~1.2), and the rational bound
$E_7>-\Ksev$ with the comparison $L_n$ (Theorem~1.3(i), equation~(7)). Li uses
$r^{-12}-2r^{-6}$, our pair-minimum normalization. We use the
stated bounds without rerunning the certificate trees.
Shen~\cite{shen} also gives a computer-assisted argument for uniqueness
of the seven-atom pentagonal bipyramid. Kuznetsov and
Sahinidis~\cite[Section~5, Table~3 and accompanying text]{ks}
report global optimization runs for five and six atoms, including
a six-atom computation with BARON. We use no solver output from
these runs.

\Cref{th:subset}
is unconditional; \Cref{cor:13}, \Cref{tab:comparison},
the upper bound for $P_{\le7}$ in \Cref{th:obstruction} and
\Cref{th:profiles} use Li's values. \Cref{pr:dnn} and the
other statements of \Cref{th:obstruction} use no small-cluster input.

\emph{Distances and diameter.} For $n\ge2$ the following lower
bounds on the least pair distance at a global minimum are in
pair-minimum units. Xue~\cite[Theorem~4]{xue} gives $0.5$,
Blanc~\cite[Theorem~3.1]{blanc} gives $0.6108$, and Schachinger,
Addis, Bomze and Schoen~\cite[Corollary~5]{sabs} give $0.67985$.
Yuhjtman~\cite[Corollary~3.3]{yuhjtman} proves the strict bound
$0.684$ used in \Cref{th:profiles}. Kiessling and
Wales~\cite[Section~2.3, eq.~(12)]{kw} state their conjecture as
$r_{\min}\ge1$ in units where the pair optimum is $2^{1/6}$.
The displayed conjecture reads $r_{\min}\ge2^{-1/6}$ in our
units. Their abstract gives the stronger strict inequality.

For $5\le n\le150$, Kuznetsov and Sahinidis~\cite[Fig.~4]{ks}
report an empirical slope of about $0.798$ for their diameter
bounds. Lecomte~\cite[Theorem~2, eq.~(19)]{lecomte} shows why
this slope cannot be extrapolated. Under the hypotheses there
on the trial binding per atom, the original layer span is
$n-\Theta(\sqrt n)$. The asymptotic statement concerns the layer bound.
The actual diameter may be much smaller.

\emph{Evidence levels.} The scale argument, the incidence count, the
Cauchy--Schwarz step, \Cref{pr:dnn}, the reduction in
\Cref{th:obstruction}, and the geometric justification of the
profile algorithm are handwritten proofs, as are
\Cref{pr:accounting,pr:twoterm,pr:onefreq}, and the
degree-four range of \Cref{th:shell}. \Cref{pr:onefreq} uses a
table of twenty values of $\sin$.
In the appendices the simplex embedding and the ordinary-axis estimate
(\Cref{simplexlemma,axislemma}) are analytical. The endpoint force and
cap arguments (\Cref{endpoint-force,cap-centre}) and the deduction of
\Cref{rival12} are also analytical, conditional on their cited inputs.
In particular the separation and centroid bounds used there require
computer assistance.

The certificate points and the
constants $c_m$ of \Cref{th:obstruction}, the profile
classification, and the Hessian and third-derivative certificate of
\Cref{th:local}, \Cref{lm:strict}, and the checks behind
\Cref{th:approx,th:frob}, and the certificates of
\Cref{th:shell,th:radial} and \Cref{pr:shellnogo,pr:unitshell,pr:largeshell}, are exact
computer-assisted proofs in rational, integer or $\mathbb Q(\sqrt5)$
arithmetic. They are replayed by the verifiers in \texttt{relaxation/},
\texttt{profiles/}, \texttt{local/}, \texttt{shell/} and \texttt{rank/}
through \texttt{verify\_bounds.py}. The optimization runs in \Cref{sec:rank} and the
floating-point proposals provide numerical evidence only.

\subsection*{Verification index for the main comparisons}
The two tables identify the computer-assisted steps. Read paths
relative to the verification directory. Each name denotes a Python verifier
unless an extension is shown. A star means the rational or integer
records are in the same directory and have the same stem with
extension \texttt{.json}. Unstarred routines use source constants
or the inputs named in their row. The full SHA-256 digests of the
inputs and programs are keyed by path in \texttt{SHA256SUMS}.
Run \texttt{make} to check the manifest and run all standard checks.
Use \texttt{make STAGE=cross-check} for the three independent checks below.
The shell checks use Python integers, \texttt{Fraction}, exact SymPy
polynomials and matrices, and NumPy object arrays. The Bernstein
subdivision in \texttt{shell/tilted.py} uses signed 64-bit integers
after bounding the scaled coefficients.

\begin{center}
\small
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{9cm}@{}}
\toprule
\multicolumn{3}{@{}l}{\Cref{centred12} and the centroid corollary}\\
Step & Directory & Verifiers and records\\
\midrule
B.3, B.4, B.9 & \texttt{exact/} & \texttt{frequencies, separation, clearance*}\\
B.5 & \texttt{local/} & \texttt{basin}\\
D.1, D.14, E.1 & \texttt{local/} & \texttt{realize*, star\_return*, shell\_return}
(E.1 reuses D.14)\\
E.2, E.3, E.5 & \texttt{local/} &
\texttt{shell\_links*, shell\_defects*, sparse\_shell*}\\
E.8 & \texttt{local/} & \texttt{shell\_completion*}\\
E.10, E.12 & \texttt{local/} &
\texttt{shell\_density*, ordered\_shell*, shell\_spectrum*}\\
B.11, C.7, E.7 & \texttt{shell/} &
\texttt{annulus*}, \texttt{exact/surgery.py}, \texttt{exact/centroid.py}\\
E.4, E.6, E.9 & \texttt{local/} &
\texttt{centre\_bound*, missing\_centre*, global\_centre*}\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{9cm}@{}}
\toprule
\multicolumn{3}{@{}l}{\Cref{rotationresult}, also using B.3--B.5 and B.9}\\
Step & Directory & Verifiers and records\\
\midrule
\Cref{sec:shell} & \texttt{shell/} & \texttt{verify\_shell.py} with \texttt{certificate.json}\\
A.3 & \texttt{shell/} & \texttt{tilted*} and \texttt{verify\_outlier.py} with
\texttt{outlier.json} for the stronger alternative in B.1\\
C.1 & \texttt{local/} & \texttt{eleven\_rotation} calls \texttt{eleven} and \texttt{basin}\\
C.2 & \texttt{exact/} & \texttt{rotations, triads.cpp, halfturns.cpp}\\
\bottomrule
\end{tabular}
\end{center}

The standard run includes three second implementations, available
separately as stage \texttt{cross-check}.
\begin{itemize}[nosep,leftmargin=*]
\item In \Cref{basins}, \texttt{local/basin\_replay.py} constructs the
pentagons explicitly, uses geometric sums for both pair types and
checks the rounded forms by fraction-free elimination.
\item In \Cref{clearance}, \texttt{exact/clearance\_replay.py} takes the
same rational data, forms each orientation before averaging and
checks the two polynomial inequalities by a separate Bernstein
conversion and subdivision.
\item In \Cref{orderedgraph}, \texttt{local/census.cpp} enumerates the
graphs and covers the remaining edge sides with cycles. Only the
final comparison uses the original vertex ordering to match the
digest of the entire list in \Cref{spectrum}. This checks the
combinatorial census, not its geometric premises.
\end{itemize}
The second spectral check in \Cref{spectrum} concerns eigenvalue bounds.
The standard stage \texttt{summation} (\texttt{local/summation.py})
compares pair sums with energies and gradients computed directly in
Cartesian coordinates. Seeded, nonstationary configurations expose
sign and multiplicity errors that vanishing forces could hide.
The checks include the incidence sums in \Cref{shelldefects,shellcompletion}
and both the common and labelled rows in \Cref{spectrum}.
These numerical tests prove neither box inequalities nor census completeness.

\appendix
\section{Shared estimates for projections and shells}\label{app:tools}
We give the estimates needed in the appendices here so that the two
comparisons can be checked directly from their hypotheses.
Write $P(r)=-W(r^2)$ and call a sum of $P$ the binding.

\subsection{Separation and reinsertion}
\begin{lemma}\label{lem:floor}
If $\E\le\Ih$ for thirteen atoms, every pair distance exceeds
$d=0.8152$. For any $s$ atoms their binding is at most
\[
 M(s)=\min\left\{\binom s2,\,0.416\binom s2+1.357s\right\}.
\]
\end{lemma}
\begin{proof}
The first assertion follows from the thirteen-point minorant and the
single-pair slack estimate in \Cref{fourier}. For the second,
apply the twelve-point minorant there to any $s$ points. Its constant
exceeds $-0.416$, the sum of its weights is below $2.714$ and each
individual binding is at most one. These give the two bounds.
\end{proof}
\begin{lemma}[Reinsertion]\label{lem:reinsertion}
In a global minimum for thirteen atoms, removing any one or two atoms loses binding
strictly greater than three or six respectively, counting each
lost pair once.
\end{lemma}
\begin{proof}
Put $B=44.326<-\Ih$. The argument below also works for twelve atoms
with the change of threshold in \Cref{surgery}.
For $m$ sites separated by more than $4/5$, an admissible insertion
is a point outside the open unit balls and on at least three unit
spheres. Suppose none exists. Call a sphere exposed if any point of
it is outside all open balls. On such a sphere the balls of the other
sites cut open caps of angular radii $\alpha_j=\arccos(r_{ij}/2)$
for $r_{ij}<2$.

If a point of a cap rim is uncovered, its whole rim is uncovered.
Indeed the uncovered part is closed, and open on the circle because
no third sphere can pass through such a point. Every cap lies inside
one with an uncovered rim. To see this, follow a path from an
uncovered point to the cap and take its last uncovered point. This
point lies on exactly one rim by finiteness and the insertion
hypothesis. The path then stays inside that rim, since it cannot
recross it. Connectedness puts the entire destination cap inside too.
Consequently maximal caps have disjoint closures, and their defining
neighbours are exposed.

If some sphere is hidden, choose a closest exposed--hidden pair $i,k$.
Their distance is below two since every component of the graph
$r<2$ has an exposed extreme site. The cap of $k$ lies in one from
an exposed $j$, whence $\angle jik\le\alpha_j-\alpha_k$.
The cosine rule and $r_{il}=2\cos\alpha_l$ give
\[
 r_{jk}\le2\sin(\alpha_j-\alpha_k)
 \le 2\cos\alpha_k=r_{ik}
\]
with strict second inequality since $\alpha_j<\pi/2$. This contradicts
minimality. Moreover, for $r_{ik}\le\sqrt2$ we have
$\alpha_k\ge\pi/4$ and $\alpha_j<3\pi/8$. Containment in another
cap would give $r_{jk}<2\sin(\pi/8)<4/5$.

Thus the directions to neighbours within $\sqrt2$ have pairwise
negative inner products. There are at most four, since an affine
dependence would equate two convex combinations on disjoint supports
whose inner product is negative. At most $2m$ pairs contribute more
than $P(\sqrt2)=15/64$, so total binding is at most
$C(m)=2m+(15/64)(\binom m2-2m)$.
Deleting $k=1,2$ sites at cost at most $3k$ leaves binding at least
$B-3k>C(13-k)$. An admissible insertion therefore exists and gains
more than three, as all additional pairs have positive binding.
Separation persists, so for $k=2$ one can repeat at binding above
$B-3$. This improves a global minimum, a contradiction.
\end{proof}

\subsection{An interval bound for ordered projections}
\begin{lemma}\label{lem:projection}
Let $s_0\le\cdots\le s_{n-1}$ be projections of points separated by at
least $d>0$, with $l_i\le s_i\le h_i$. The quantities $U,V,D$ below
bound, respectively, the binding to the first endpoint, to the last
endpoint and within the whole interval of labels $[i,j]$.
\end{lemma}
\begin{proof}
\textbf{Estimating a row.}
If $m\ge1$ sites lie at projected displacement at least $t\ge0$
to the right of $i$, some squared distance to $i$ is at least
\[
 q(t,m)=t^2+d^2(m-1)/(2m).
\]
Indeed the mean squared distance is the squared displacement of the
group centroid plus $m^{-2}$ times the sum of the $\binom m2$
internal squared distances. Define
$p(t,m)=P(\sqrt{\max(1,q(t,m))})$.
Order sites $i+1,\ldots,j$ by actual distance to $i$. Among the first
$k$ at least $i+k-s+1$ have index at least $s$ for each $i<s\le i+k$.
Choose exactly $i+k-s+1$ such sites. The $k$th distance is at least
the largest distance in this subset.
Since $P$ decreases beyond one and is bounded above by one everywhere,
the row binding is at most
\[
 U(i,j)=\sum_{k=1}^{j-i}\min_{i<s\le i+k}
 p\big((l_s-h_i)_+,i+k-s+1\big).
\]
This argument allows the order in space to differ from the projection
order. Reverse indices and negate projections, interchanging and
negating interval endpoints, to get $V(i,j)$ for the row from $j$ back to $i$.

\textbf{Estimating the whole list.}
Starting with $D(i,i)=0$, use
\[
 D(i,j)=\min\{M(j-i+1),U(i,j)+D(i+1,j),V(i,j)+D(i,j-1)\}.
\]
The first term bounds the whole interval. The other two remove an
endpoint and account separately for its row.
The induction thus bounds each interval. For every $0\le k<n-1$
a second upper bound for the full binding is
\[
 D(0,k)+D(k+1,n-1)+\sum_{i\le k<j}p((l_j-h_i)_+,1).
\]
Each crossing pair is counted once. Use upward rounding to millionths
for $p$ by integer division, using $p=b^3(2a^3-b^3)/a^6$
when $\max(1,q)=a/b$. These bounds are implemented in
\texttt{exact/projection.py}.
\end{proof}

For the centroid test take a farthest atom $a$ from the centroid $c$,
and project from $a$ towards $c$. If $R=|a-c|$ the projections
are nonnegative by Cauchy--Schwarz and have mean $R$. At stationarity
a gap above one is impossible, since translating one side towards
the other lowers every crossing energy to first order. Start with
$[l_i,h_i]=[0,i]$. In addition to the binding bounds, discard if
$\min(U(0,n-1),V(0,n-1))\le3$ or $U(0,n-1)+U(1,n-1)\le6$
when the corresponding incident bounds have been proved.
\textbf{Cover.}
Bisect a widest interval, preferring the smallest index $i$.
Round the midpoint $b$ down to a multiple of $10^{-4}$. In the
lower child replace $h_j$ by $\min(h_j,b+(j-i)_+)$, and in the
upper child replace $l_j$ by $\max(l_j,b-(i-j)_+)$. These bounds
follow from order and the unit gap inequality. Both children
include their side of the common boundary. An unresolved interval
of width at most $10^{-4}$ at the selected index fails the test.

\subsection{A stationary shell about one atom}\label{sec:sharp}
\begin{lemma}\label{lem:sharp}
Suppose a stationary thirteen-atom configuration has one atom within
$1.4\rr$ of all twelve others. Its energy is at least $\Ih$, with
equality only on the trial orbit.
\end{lemma}
\begin{proof}
Assume $\E\le\Ih$ and put the distinguished atom at the origin.
In pair-minimum units all distances exceed $0.8152$ by \Cref{lem:floor}.
Measure lengths now in
units of $\rr$, put $y=\rr^{-6}$ and write the twelve points relative to
the distinguished atom as $x_i n_i$ with $|n_i|=1$. Then
\[
 V(Q)=y^2 Q^{-6}-2y Q^{-3},\qquad
 c(x)=y x^{-7}-y^2x^{-13},\qquad \sum_i c(x_i)n_i=0.
\]
The last equation is the force balance at the origin. Every $x_i>0.84$
and every squared pair distance $Q>0.68$, by taking sixth powers.
For a pair write $x=x_i$, $z=x_j$, $t=n_i\cdot n_j$ and
$Q=x^2+z^2-2xzt$.

Use column vectors $v_i$ specified below, rational columns $f,u$,
and symmetric positive semidefinite matrices $M_0,\dots,M_9$. Set
$D_i=v_i^{\mathsf T}u$, $F_i=v_i^{\mathsf T}f$ and use the Legendre polynomials
$P_k(1)=1$. Define
\begin{align*}
 K_{ij}(t)&=\sum_{k=0}^9 P_k(t)\,v_i^{\mathsf T}M_k v_j
                  +t(F_i c(z)+F_j c(x)),\\
 G_i&=\bigl(V(x_i^2)+12 c(x_i)D_i-K_{ii}(1)/2\bigr)/11,\\
 B_{ij}&= V(Q)+2V'(Q)\{D_i(x-zt)+D_j(z-xt)\}\\
 &\hspace{12mm} +G_i+G_j-\Ico/66-K_{ij}(t).
\end{align*}
To see the positivity used here, take real spherical harmonics
$Y_{km}$ orthonormal for surface area measure on the unit sphere.
The addition formula is
$P_k(n\cdot n')=\frac{4\pi}{2k+1}\sum_{m=-k}^kY_{km}(n)Y_{km}(n')$.
Factoring $M_k=L_k^{\mathsf T}L_k$ therefore makes $\sum_{i,j}P_k(n_i\cdot n_j)v_i^{\mathsf T}M_kv_j$
a sum of squares. The other part of the full kernel sum is
$2(\sum_i F_i n_i)\cdot(\sum_i c(x_i)n_i)=0$. For velocities $D_i n_i$ fixed at the current configuration,
holding the centre still, the derivative of the centre bond is $12c(x_i)D_i$.
The derivative of the shell pair is exactly the term in braces times
$2V'(Q)$. Consequently
\[
 \E-\Ico=\sum_{i<j} B_{ij}
             +\tfrac12\sum_{i,j}K_{ij}(n_i\cdot n_j)
          \ \ge\ \sum_{i<j} B_{ij}.
 \tag{S}\label{eq:sharp}
\]
Here both sums use shell indices only. Each $G_i$ occurs eleven times.

\textbf{All radii at most $1.4$.}
Use $v_i=v(x_i)$ where $v(x)=(1,6(x-1),36(x-1)^2)^{\mathsf T}$.
For the rational data in \texttt{shell/tilted.json}, the verification below
proves $B_{ij}\ge0$ on $[0.84,1.4]^2\times[-1,1]$ with $Q\ge0.68$.
Its only zeros have $x=z=1$ and $t\in\{-1,\pm1/\sqrt5\}$.

To verify this claim, \texttt{shell/tilted.py} reads rational matrices
in row order, checks symmetry, discards identically zero rows and
corresponding columns, and checks positive leading minors on the rest.
Clear the denominator by multiplying $B_{ij}$ by $(xz)^{13}Q^7$
and a positive integer. The resulting integer polynomial $A$ is
symmetric in $x,z$. The factors of $A(1,1,t)$ include
$(1+t)(5t^2-1)^2$, and those of $A_x(1,1,t)$ include
$(1+t)(5t^2-1)$. Hence the radial derivatives vanish at the three
zeros, as does the angular derivative at each interior zero.

Near those two interior zeros certify strict convexity. At the endpoint
$t=-1$ certify strict radial convexity and $A_t>0$ instead. For each
test expand at $(1,1,b)$ with $b=-1,\pm0.4472135955$ and use a cube
of half-width $2^{-k}$ for some $6\le k\le22$ containing the exact
zero, checked by squaring. For each derivative the sum of absolute
nonconstant coefficients weighted by the half-width to the total
degree bounds its variation. Subtract the row sums of these errors
from the Hessian diagonal and check positive leading minors. This
suffices by $2|uv|\le u^2+v^2$.

Elsewhere use tensor Bernstein subdivision. Split the radial intervals
at $1.12$ and the cosine at zero. Exchange symmetry leaves six boxes.
The degree-$n$ Bernstein coefficient at index $j$ of $x^i$ on $[a,b]$ is
\[
 \binom ni^{-1}\sum_{k=0}^i \binom jk\binom{n-j}{i-k}a^{i-k}b^k .
\]
Apply this in each variable with a common positive integer scale.
If $m$ is the largest absolute integer coefficient, take the least
integer $s\ge0$ with $m<2^{61+s}$. Divide by $2^s$ and round down.
Absolute values are then at most $2^{61}$. Subdivide on the longest
axis (first in $x,z,t$ order on ties) by
midpoint de Casteljau, rounding each average down by arithmetic right
shift. All resulting entries remain lower bounds and every sum fits
in signed 64 bits. Accept only if all coefficients are positive, the
box lies in a verified node region, or $Q$ is below its floor throughout. For the
last test maximize at the lowest $t$ and radial corners by separate
convexity. An unresolved box at depth 68 fails verification. This test visits 640 nodes, counting the roots of the six boxes.

By \eqref{eq:sharp} all pair residuals vanish. In particular every
radius equals one in the rescaled units. The force on the centre
vanishes, so the equality case of \Cref{th:shell} at physical
radius $\rr$ gives precisely the trial.
\end{proof}

\section{Force balance and local estimates}\label{app:forces}
How much can be deduced without minimizing over all configurations?
We first allow a single exceptional radius. We then derive the
separation estimates used for both sizes and isolate the twelve-atom
trial. Throughout these appendices $X_*$ denotes the optimally scaled
centred icosahedron. A rival means a configuration of energy at most
the relevant trial energy outside its orbit, under the hypotheses
of the comparison in question. The statements about hypothetical
thirteen-atom rivals use only the indicated hypotheses.

\begin{theorem}\label{main}
Let $X$ be stationary with thirteen atoms. Suppose some atom has either
\begin{enumerate}
\item all twelve neighbours within $1.4\rr$, or
\item at least eleven neighbours within $1.2\rr$.
\end{enumerate}
Then $\E(X)\ge\Ico$, with equality only at $X_*$ up to rigid motion and
relabelling. The first case is \Cref{lem:sharp}. The second
permits one unrestricted neighbour.
\end{theorem}

The new ingredient here is a separate velocity and a separate
angular block for one exceptional atom.

\begin{corollary}\label{gap}
If a stationary thirteen-atom configuration of energy at most $\Ico$
lies outside the orbit of $X_*$, then at \emph{every} atom the
largest incident distance exceeds $1.4\rr$ and the second largest exceeds
$1.2\rr$. Some deletion $Y$ has $\E(Y)\le T_{12}=11\Ico/13$, and every
atom of $Y$ has a partner farther than $1.2\rr$.
\end{corollary}
\begin{proof}
Apply \Cref{main}. Deleting a single atom cannot remove both far
partners of any survivor. The mean deletion energy is $11\E(X)/13$.
\end{proof}
The deletion is generally not stationary. \Cref{sec:state}
gives the force equations it inherits from a stationary parent.

\subsection{A radial velocity with one exception}\label{exception}
Use the notation of \Cref{sec:sharp}, with distances in units
of $\rr$. In particular $x_i n_i$ denotes a shell vector, $Q$ the
squared distance of a shell pair and $v(x)=(1,6(x-1),36(x-1)^2)^{\mathsf T}$.
Recall identity (S),
$\E-\Ico=\sum_{i<j}B_{ij}+\tfrac12\sum_{i,j}K_{ij}\ge\sum_{i<j}B_{ij}$.
Its derivation allows different feature vectors at different labels.
It suffices to treat $\E\le\Ico$.

\textbf{One exception.}
By \Cref{sep} the radii exceed $0.9$ and $Q>0.81$ in these units.
Assume eleven radii are at most $1.2$ and the twelfth exceeds $1.4$.
Its radius is less than $1.2+1/\rr<2.24$. Otherwise every interaction
at this atom has nonpositive outward force, and the centre contributes
strictly inward. Use $v_i=(v(x_i),0)$ for the eleven and $v_j=(0,0,0,1)$
for the exception. Each of the four closed intervals with consecutive
endpoints $1.4,1.5,1.6,1.7,2.24$ has one record in \texttt{shell/outlier.json}.
With $H(x)=v(x)^{\mathsf T}h$ for its stored $h$, the verified inequalities are
\[
 B_{ij}-H(x)-H(z)>0\quad\text{(two inner)},\qquad
 B_{ij}+10H(x)>0\quad\text{(one inner, one outer)}.
\]
The ten negative occurrences per inner atom cancel its one positive
contribution. Equation (S) gives strict inequality.

\subsection{Verifying the exceptional intervals}\label{exceptioncheck}
Apply the tensor Bernstein test of \Cref{sec:sharp} to each
strict inequality in \Cref{exception}. The format for
\texttt{shell/outlier.json} is a list of four records. Each supplies
the interval endpoints, inner domain, floor, ten symmetric matrices
of order four in row-major order, vectors $f,u$ of length four and
$h$ of length three. Rational strings use reduced fractions.
Check the blocks by positive leading minors after deleting zero
rows and columns at zero diagonals, and verify that the ordered
closed intervals cover $[1.4,2.24]$ without a gap.
Clear $(xz)^{13}Q^7$ and positive denominators. Use both cosine
halves in the inner and mixed domains without any equality regions.
The \texttt{outlier} stage checks these four records.
Strictness excludes equality with an exceptional atom. The first
case of \Cref{main} supplies the equality classification.

\subsection{Fourier bounds and their exact scope}\label{fourier}
Put $T_{13}=\Ico$, $T_{12}=11\Ico/13$, $U=\binom n2$ and
$\operatorname{sinc}(a)=\sin(a)/a$, continuously extended at zero. For any finite
nonnegative measure $\mu$ on $[0,\infty)$ consider
\[
 g(r)=c+\int \operatorname{sinc}(kr)\,d\mu(k)\le W(r^2),\qquad
 L=Uc-\tfrac n2\mu([0,\infty)).
\]
Averaging $\big|\sum_i e^{ik\omega\cdot x_i}\big|^2$ over the unit
sphere gives $\sum_{i,j}\operatorname{sinc}(kr_{ij})\ge0$, so $L$ bounds the energy below.

\begin{theorem}
Whether the minorant is required for all $r>0$ or for $r\ge0.684$,
the supremum of $L$ lies in the following open intervals:
\[
 \begin{array}{ll}
 n=12 &(-43.72676282,-43.72676281),\\
 n=13 &(-49.81295038,-49.81295037).
 \end{array}
\]
The lower endpoints apply to all configurations. The upper endpoints
bound only the Fourier method.
\end{theorem}
\begin{proof}
The rational records in \texttt{exact/frequencies.py} give two frequencies
and positive weights, with a constant $c$ proving the lower endpoints.
The matching upper certificates are probability measures $\nu$ supported
at two distances above the floor, satisfying
$\int \operatorname{sinc}(kr)\,d\nu(r)>-1/(n-1)$ for every $k\ge0$.
Integrating the minorant gives $L\le U\int W(r^2)\,d\nu(r)$ by Fubini.

For the primal check at $r\le3$ use the upper bound
\[
 \operatorname{sinc}(a)\le\sum_{j=0}^{40}(-1)^j a^{2j}/(2j+1)! .
\]
Multiply the slack by $r^{12}$
and certify positivity on $0\le(r/3)^2\le1$. For the dual check at
$k\le11$ use the lower polynomial ending at $j=41$ in the variable
$(k/11)^2$. In each use the omitted alternating terms decrease in
magnitude from the first omitted term. The checks use exact univariate
Bernstein subdivision. The tails follow from $|\operatorname{sinc}(a)|\le1/a$ for $a>0$
and $W(r^2)\ge-2/r^6$.
\end{proof}

\textbf{Single-pair and count consequences.}
Let $\Delta(r)=W(r^2)-g(r)>0$ for the primal witnesses. If $\E\le T_n$,
then $\sum_{i<j}\Delta(r_{ij})\le T_n-L$. On $0<r\le0.8097$ for $n=12$
and $0<r\le0.8152$ for $n=13$ the individual slack exceeds this budget.
The same polynomial proof checks these strict inequalities. Under
stationarity $\sum_{i<j}J(r_{ij})=0$ for $J(r)=r^{-12}-r^{-6}$ by dilation.
Scaling by $\lambda$ multiplies the energy by $2\lambda^{-6}-\lambda^{-12}$,
so one can repeat the test at a different scale.

The verifier also checks minorants of
$aW(r^2)+bJ(r)+\mathbf1_{\{|r-1|<\epsilon\}}$ for $a>0$ with $b=0$
unless the virial identity is available. The indicator vanishes at both
endpoints, which are checked on the outside pieces. Summation shows that the
count strictly exceeds $L-aT_n$. At stationarity the resulting
minimum counts for
$\epsilon=0.10,0.15$ are respectively $16,24$ for twelve atoms and
$23,31$ for thirteen.

\subsection{Forces at the shortest pair}\label{shortest}
\begin{theorem}\label{sep}
For $n=12,13$ any stationary configuration of energy at most $T_n$ has
all distances greater than $h=109/125=0.872$.
\end{theorem}
\begin{proof}
Suppose the shortest pair has distance $d\le h$. The preceding section
allows us to assume every distance is at least $4/5$. Write $m=n-2$.
For each remaining point let $r\le s$ be its distances to the endpoints,
and write $R=r^2,S=s^2,D=d^2$. Move the endpoints with opposite velocities
equal to their displacements from their midpoint. Differentiating gives
\[
 \sum T=2J(d),\qquad
 T=\tfrac12\{(S-R-D)J(r)/R+(R-S-D)J(s)/S\}.
\]
Indeed the derivatives of the shortest bond and the two incident bonds
are $-12J(d)$ and $6T$ respectively.

For each of two frequencies give the two endpoints amplitude $t_k$
and the other points amplitude one in the squared Fourier sum.
Let $S_j(r)=\sum_k w_k t_k^j \operatorname{sinc}(kr)$, where $j$ counts endpoints in
the bond. The weighted sum of these pair kernels is at least
$-\sum_k w_k(t_k^2+m/2)$. Add the zero virial term with coefficient
$\alpha$ and the zero projection term with coefficient $\beta>0$.
Put $A=W+\alpha J-S_1$, using $W=W(r^2)$ here, and
$P(r)=-J(r)/r^2$, $C=A-\beta h^2P/2$.
The rational data in \texttt{exact/separation.py} give strict lower
bounds $L_j$ on the following functions over the indicated intervals:
\[
\begin{array}{cll}
 j & \text{function} & \text{interval}\\\hline
0 & W+\alpha J-S_0 &[0.8,\infty)\\
1 & A-\beta J/5 &[0.8,1]\\
2 & A+\beta hJ/r &[1,1.22]\\
3 & A-\beta hJ/r &[0.8,1]\\
4 & A+\beta hJ/r &[1.22,\infty)\\
5 & C &[1,1.01]\\
6 & C-\beta(r^2-1)P/2 &[1,\infty)\\
7 & C &[1,\infty)\\
8 & C+\beta(r^2-1)(1/20-P)/2 &[1,\infty)\\
9 & W+(\alpha+2\beta)J-S_2 &[0.8,h].
\end{array}
\]
The checks clear $r^{14}$ and use the same upper sinc polynomial up to
$r=3$, then $-r^{-6}\le J\le0$ and the sinc tail bound.

To bound $A(r)+A(s)-\beta T$, first take $r\le1$. The absolute
projection coefficients of $J(r),J(s)$ are bounded by $h/r,h/s$
by the cosine law. If $s\le1.22$, both coefficients are at most
$(1.22^2-2(0.8)^2)/(2(0.8)^2)<1/5$. Thus for $s\le1$,
$1\le s\le1.22$, $s\ge1.22$ use respectively $2L_1,L_1+L_2,L_3+L_4$.

For $1\le r\le s$, the expression is at least
\[
 C(r)+C(s)+\tfrac{\beta}{2}(S-R)(P(r)-P(s)).
\]
If $P(r)\ge P(s)$ use $2L_7$. Otherwise $r<1.1$, since $P$ decreases
beyond $(7/4)^{1/6}$. For $r\le1.01$ use $P(r)\ge0$ and $S-R\le S-1$
to get $L_5+L_6$. For $1.01\le r\le1.1$, unimodality and the two
endpoints give $P(r)\ge1/20$, yielding $L_7+L_8$. With $b$ the least
of the six bounds, the exact check gives
\[
 \E>\binom m2 L_0+mb+L_9-\sum_k w_k(t_k^2+m/2)>T_n ,
\]
a contradiction.
\end{proof}

\begin{corollary}[Local planarity]
Under the preceding hypotheses, join pairs at distance at most
$L$, where $0<L\le1.141$. The graph induced on the neighbours of each
atom is planar.
\end{corollary}
\begin{proof}
Put the atom at zero and project its neighbours radially to the unit
sphere. If the nearest distance $d$ exceeds $L$ there is nothing to prove.
Otherwise $d^2>(7/12)L^2$. Two neighbours cannot be on the same ray
since $L-d<d$, and no edge between neighbours can pass through zero
since $2d>L$. Edges project to minor arcs.

Suppose two disjoint edges have intersecting projections. There are convex
combinations of their endpoints on one ray at distances $a\le b$.
Choose one endpoint of each edge independently according to the convex
weights. Their variances about the two means are $u,v\le L^2/4$.
The mean squared distance between the samples is at least $d^2$ and
at most
\[
 u+v+(b-a)^2\le
 u+v+\bigl(\sqrt{L^2-v}-\sqrt{d^2-u}\bigr)^2
 \le \tfrac12 L^2+
 \bigl(\sqrt{3L^2/4}-\sqrt{d^2-L^2/4}\bigr)^2 < d^2.
\]
Indeed $a^2+u\ge d^2$ and $b^2+v\le L^2$. The middle expression
increases in both variances by expansion, and the final inequality
is equivalent to $d^2>7L^2/12$. The same contradiction with one
variance zero excludes a vertex in the interior of a nonincident arc,
which also excludes overlap of incident arcs.
\end{proof}

\textbf{A graph test from separation alone.}
At cutoff $1.1$, any rival to the icosahedron has maximum degree
at most ten by \Cref{main}. Local planarity bounds the number
of edges among $k\ge3$ neighbours by $3k-6$. Neither condition bounds
the full energy of a realization. A stronger necessary test for a rival
is to require at each vertex both far distances from
\Cref{gap}, together with the force equations. Dropping the
root indices before imposing these requirements loses information, as
the deletion example in \Cref{sec:state} shows.

\subsection{Local energy comparison in all shape directions}\label{basins}
Mehta, Hauenstein and Wales~\cite{alpha} use $\alpha$-theory to
certify stationary points for small Lennard--Jones clusters.
Here we need an energy comparison on a specified neighbourhood.
Use $V(q)=y^2q^{-6}-2yq^{-3}$, with $y=1$ for LJ12 and $y=\rr^{-6}$
for LJ13. Accordingly the LJ13 coordinates in this section are in units
of $\rr$. Distance to a labelled trial means the Euclidean norm of the
concatenated displacements after optimal translation and rotation.

The twelve-atom trial $X$ has the origin, the pole $(0,0,h)$, and
two regular pentagons of radii $r,s$ at heights $a,b$ about the same
axis. The lower pentagon has opposite horizontal directions to the
upper pentagon. Define the exact rationals
\begin{align*}
 h&=0.97792833619644,\\
 (r,a)&=(0.85799219847254,\,0.45957781971996),\\
 (s,b)&=(0.87929994047243,\,-0.39311614995883).
\end{align*}
For thirteen atoms use $X=X_*$. Replace the parameters
by $(1,2/\sqrt5,1/\sqrt5,2/\sqrt5,-1/\sqrt5)$ and add the south pole.

\begin{theorem}
In the closed aligned ball of radius $0.12$ about the twelve-atom trial
there is a unique energy minimizer modulo rigid motions. It lies within
$10^{-9}$ of the trial, has its pentagonal symmetry, and has energy
\[
 -37.967599562364<\E<-37.967599562363.
\]
For thirteen atoms at aligned distance $\delta\le0.19$ in the indicated
units, $\E\ge\Ico+\delta^2$.
\end{theorem}

\begin{proof}
Let $\rho$ be the respective radius. A best alignment exists by
centroid matching and compactness of the rotation group. Differentiating
at the optimum places the displacement $u$ in the linear slice
$\sum u_i=0,\ \sum X_i\times u_i=0$.
For one pair put $d=X_i-X_j$, $w=u_i-u_j$, $p=|d|^2$,
$\ell=2d\cdot w$, $v=|w|^2\le2\rho^2$ and $t=\ell+v$.
Define the continuous divided difference
\[
 c(t)=\frac{V(p+t)-V(p)-V'(p)t}{t^2},\qquad c_0=c(0)=V''(p)/2.
\]
We construct $B<c_0$ with $Bc_0>0$ such that
\[
 c(t)t^2\ge B\ell^2-\frac{Bc_0}{c_0-B}v^2. \tag{B.1}\label{eq:basin-stretch}
\]
Whenever $c(t)\ge c_0$, completion of the square gives \eqref{eq:basin-stretch} directly.
Let $a_0\le\sqrt p\le b_0$ be rational enclosures, $e=1.41422\rho$,
$L=(a_0-e)^2$, $U=(b_0+e)^2$. The verifier checks $a_0>e$.

\textbf{Short pairs.} For $4p^3<5y$ and $x=(p+t)/p$,
\[
 \frac{p^8 c(t)}{y^2}=
 \sum_{i=1}^6(7-i)x^{-i}
 -\frac{2p^3}{y}\sum_{i=1}^3(4-i)x^{-i}.
\]
Thus $x c(t)$ decreases because the coefficients for $i\ge2$ are
positive. Set $B=c(U-p)(1+\sqrt U/b_0)^2/4$, checked to satisfy
$0<B<c_0$. This also proves positivity of $c$ over the whole interval.

For $t\le0$ we have $c(t)\ge c_0$. If $t\ge0$ and $\ell\ge0$,
Cauchy gives $\ell\le2p(\sqrt{x}-1)$, hence
\[
 c(t)t^2\ge c(t)(1+\sqrt x)^2\ell^2/4\ge B\ell^2.
\]
The coefficient decreases as the product of $xc(t)$ and
$(1+1/\sqrt x)^2/4$. For $t\ge0$ and $\ell<0$, $\ell^2\le v^2$
and $Bc_0/(c_0-B)>B$.

\textbf{Long pairs.} For $5L^3>14y$, $V'''(q)=24yq^{-9}(5q^3-14y)>0$
on the interval. The integral formula
$c(t)=\int_0^1(1-s)V''(p+st)\,ds$ gives monotonic increase.
Use $B=c(L-p)<c_0<0$. When $t\ge0$ use completion of the square.
When $t\le0$ we have $\ell\le t\le0$, so $c(t)t^2\ge B\ell^2$.
The two tests cover every pair of both trials.

\textbf{Matrix certificate.} Let $g=\nabla\E(X)$. Summing \eqref{eq:basin-stretch} yields
\[
 \E(X+u)-\E(X)-g\cdot u\ge
 \sum_{i<j}\left\{\left(V'(p)-2\rho^2\frac{Bc_0}{c_0-B}\right)v
                         +B\ell^2\right\}\ge\|u\|^2.
\]
For the last inequality \texttt{local/basin.py} uses the basis
$(e_1,\sin(2\pi/5)e_2,e_3)$, so coordinates and metric lie in
$\mathbb Q(\sqrt5)$. Subtract the metric and add ten times the
squared coordinate norms of the two slice equations. The cross product
computed on coordinate triples has the same vanishing condition by the
invertible change of basis. Each matrix entry is enclosed within $10^{-5}$
of its rational rounding. Subtract $3n\,10^{-5}I$ to dominate the error
by row sums and verify strict positivity by rational elimination.
The comparison uses only the individual bounds $|u_i-u_j|\le\sqrt2\rho$.

\textbf{Existence and uniqueness.}
For LJ13 exact stationarity finishes the proof. For LJ12 the verifier
gives $\|g\|<\epsilon=10^{-9}$ and places the trial energy inside the
stated interval with lower slack greater than $\epsilon^2/4$. A minimum
on the compact slice ball lies within $\epsilon$ by the comparison,
and its energy is at least $\E(X)-\epsilon^2/4$. On the slice at $X$
the Hessian is at least $2I$. Throughout the ball of radius $10^{-6}$
all pair distances exceed $r=0.95$. The third derivative norm per pair
is bounded by
\[
 D=8(336r^{-15}+120r^{-9})+12(42r^{-15}+24r^{-9}).
\]
Using $\sum_{i<j}|w_i-w_j|^2\le n\|w\|^2$ and Cauchy on two directions
bounds the cluster norm by $2nD<10^6$. Thus the slice Hessian varies
by less than one there, giving uniqueness. Every aligned competitor
lies in the slice ball, and every member of that ball is an aligned-distance
competitor. The minimum is interior and therefore stationary in full
space. The joint dihedral symmetries of the labelled trial preserve
the slice and fix its unique minimizer, giving the asserted symmetry.
\end{proof}

\subsection{Crossing the two-frequency bound by a rank estimate}
\begin{theorem}\label{inertia}
In the pair-minimum units of \Cref{sec:scale}, without any separation
or stationarity assumption,
\[
 E_{12}\ge-\frac{10865990704557}{250000000000},
 \qquad
 E_{13}\ge-\frac{99095500758761}{2000000000000}.
\]
\end{theorem}
\begin{proof}
For a real polynomial $p$ of degree at most two with $p(0)=1$ set
$M_{ij}=p(|x_i-x_j|^2)$. Every monomial of this expression has degree
at most two in at least one of $x_i,x_j$. Thus the quadratic form
vanishes on the orthogonal complement of the ten evaluation vectors
of monomials in three coordinates of degree at most two. The positive
eigenspace has dimension at most ten, since it meets this complement
only at zero. On $s$ points the trace is $s$, so the sum of the positive
eigenvalues is at least $s$ and $\|M\|_F^2\ge s^2/10$. Consequently
\[
 \sum_{i<j} M_{ij}^2\ge G(s),\qquad G(s)=s\max(0,s-10)/20.
\]
Fix $n=12$ or $13$, and put $b=G(n)-G(n-1)$. The same inequality holds
for $s\le n$ if every summand is replaced by $\min(M_{ij}^2,b)$.
Indeed if a term reaches the cap, discard one endpoint. The removed
terms pay at least $b\ge G(s)-G(s-1)$, and induction applies to the
remaining points. If no term reaches the cap the original inequality
applies.

Use the primal function $g$ of \Cref{fourier} and the two support
distances $a_1,a_2$ of its dual certificate. Take
$p(q)=(1-q/a_1^2)(1-q/a_2^2)$. Its zeros put the extra cost precisely
at zero on that two-distance law. The exact check in
\texttt{exact/inertia.py} proves
\[
 W(r^2)>g(r)+w\min\{p(r^2)^2,b\}\qquad(r>0).
\]
For twelve atoms use $(w,r_0)=(0.219,1.944)$, for thirteen
$(0.136,1.9556)$. Up to $r_0$ check the stronger right side with
$p(r^2)^2$ alone, and from $r_0$ onward use $b$ alone. The tests use
the upper sinc polynomial through $j=60$ on $[0,6]$, clearing $r^{12}$
and subdividing in squared distance. Beyond six use the elementary
tail bound as before. Summing now gives $\E>L+wG(n)$. Taking infima
gives the claimed bounds, both strictly above the dual ceilings.
\end{proof}

\textbf{Link to the deletion problem.}
Every twelve-atom deletion in the aligned neighbourhood from
\Cref{basins} has a distinguished atom within
$0.978+\sqrt2(0.12)<1.2\rr$ of all eleven others, by the trial
coordinates. Hence \Cref{main} covers every stationary parent
with even one such deletion. Any rival global minimizer must avoid
that neighbourhood on all thirteen deletions. The rank estimate above
still allows energies below both trial energies. This rank estimate alone cannot exclude
the remaining configurations.

\subsection{An obstruction to averaging over triangles}\label{triangle}
Sample three different atoms in order, uniformly. Write $a,b$ for the
two distances from the first and $c$ for the opposite side. Let $p$ be
the marginal distribution of $a$, $e_a$ its coordinate vector, and put
\[
 t=(a^2+b^2-c^2)/(2ab),\qquad
 A_k=\operatorname{diag}(p)+(n-2)\mathbb E[P_k(t)e_a e_b^{\mathsf T}].
\]
The following necessary conditions keep the entire law of the three
distances but discard the identities of the atoms. The law is symmetric
and supported on triangles, and for $v_a=J(a)/a$,
\[
 A_0\succeq(n-1)pp^{\mathsf T},\quad A_k\succeq0\quad(k\ge1),\qquad
 A_1v=0,\qquad \mathbb E[J(a)]=0. \tag{B.2}\label{eq:triangle-law}
\]
Indeed at each root form the angular Gram matrix on its neighbours,
group rows and columns by radius and average over roots, dividing
by $n-1$. This gives $A_k$. For $k=0$ the matrix before averaging
is the outer product of the count vector with itself, giving the
covariance inequality. For $k=1$ the force vanishes at each root,
giving the null vector. Dilation gives the last identity. Only these
last two conditions need stationarity.

\begin{theorem}
There are rational triangle laws satisfying \eqref{eq:triangle-law} and \emph{all} the
capped quadratic inequalities from \Cref{inertia}, with
$\binom n2\mathbb E[W(a^2)]$ below $-38$ for $n=12$ and below
$-44.33$ for $n=13$. Even the following additional tests hold.
\end{theorem}
The support distances in order are
\[
 (0.9638,0.993,1.0134,1.415,1.637,1.695,1.91,1.952).
\]
Call the first three short. Both $1.2\rr$ and $1.4\rr$ lie in the gap.
The following are exact counts implied by the probabilities, with
$N_j$ the number of triples with $j$ short edges.
\[
\begin{array}{c|c|rrrr}
 n&\text{short edges}&N_0&N_1&N_2&N_3\\\hline
 12&36&16&88&76&40\\
 13&41&23&121&96&46
\end{array}
\]
For the short-distance indicator $s$ the degree moments
$\mu=(n-1)s^{\mathsf T}p,\ \nu=(n-1)s^{\mathsf T}A_0s$
are compatible with an integer supported on $3,\ldots,9$. This follows
by the convex hull of $(k,k^2)$, with upper chord $\nu\le12\mu-27$
and lower chords $\nu\ge(2k+1)\mu-k(k+1)$ for $3\le k<9$.
Also $3N_3/n<3\mu-6$, the averaged planar edge test for such degrees.
The conditional means of common short neighbours,
$(n-2)\Pr(a,b\text{ short}\mid c)$, are below the respective limits
$(5,5,5,4,3,3,1,1)$ proved below.

These are obstructions only to the listed tests. Neither law is a
configuration. Already $\binom n2p_1$ for the smallest distance is
nonintegral. There is no claim of an underlying graph with these counts.

\textbf{Common neighbours.}
For a pair at distance $c$, a common short neighbour has transverse
radius at most $R=(h^2-c^2/4)^{1/2}$ about the bond axis and axial
position in an interval of width $D=(h^2-l^2)/c$, where
$l=0.9638,h=1.0134$. These bounds follow by averaging and subtracting
the two squared distances. Among $m$ such neighbours two differ
in azimuth by at most $2\pi/m$ (choose any azimuth on the axis).
Their squared separation is at most
\[
 D^2+R^2\max(1,2-2\cos(2\pi/m))
\]
by separate convexity in their transverse radii. Taking $m$ one
larger than each stated limit gives a value below $l^2$ in all eight
cases, using $\cos(2\pi/5)>3/10$. Thus the conditional test is necessary
for a configuration on this support. Without this test and integrality
the two other records even attain energies below $-39.99$ and $-44.99$.
Both violate the common-neighbour test at $c=1.952$.

\textbf{Exact verification.}
The records in \texttt{exact/triangle.json} specify positive integer
proposals on the 119 unordered strict triangles in lexicographic
order. Use all six permutations with multiplicity. For the records
marked \texttt{packed}, set the masses of classes one and two by
correcting one entry each, on initial scale $10^{12}$. Correct
equilateral weights by $-2(A_1v)_i/(nv_i)$ since unit mass there
contributes $n/2$ at diagonal $i$. Correct classes zero and three by
adding a mixed triangle within each class together with its own
equilateral correction. Normalize. The verifier \texttt{exact/triangle.py}
rechecks positivity, counts, forces, virial and energy by rational
arithmetic. For each of the $2^8$ possible uncapped subsets minimize
the uncapped cost over $p_0(q)=1+bq+c'q^2$ by weighted least squares,
adding the cap on the complement. This proves every required rank
bound simultaneously, even without imposing the subset conditions.

For $A_0-(n-1)pp^{\mathsf T}$ and $A_1$ add respectively
$\mathbf1\mathbf1^{\mathsf T}$ and $vv^{\mathsf T}$ on the known null
directions. Truncate entries at scale $S=10^{16}$, subtract $8I$ for
row errors and check positive leading minors by integer elimination.

For $2\le k\le512$ compute $SP_k$ by the three-term recurrence rounding
down at each step. For consecutive entries $(x,y)$ use the norm
\[
 \|(x,y)\|_t^2=x^2+(y-tx)^2/(1-t^2).
\]
The update $(x,y)\mapsto(z,x)$ with $z=tx-k(y-tx)/(k+1)$ contracts
this norm since the new squared norm is $x^2+(z-tx)^2/(1-t^2)$.
One rounding costs at most $100$ as $1-t^2>10^{-4}$. Thus the error
is at most $100k$ including initialization. In $6S^2 A_k$ each ordered
triangle term costs at most $(n-2)(1+100k)S$ in error by rounding the
mass down at scale $S$ and using $|P_k|\le1$. Subtract the sum of
these allowances from every rounded-down diagonal and check positive
leading minors. At degree 512 the rounded norm plus its error bounds
all subsequent scaled values. With these bounds and masses rounded up,
the absolute row sums of the triangle part are strictly below the
corresponding marginal diagonals. This verifies the infinite tail.

\subsection{A connected graph and tests for minima}\label{minima}
\begin{theorem}
For either size, every local minimum below or at $T_n$ has a connected,
locally planar, $K_5$-free graph at cutoff $\lambda=(11/5)^{1/6}$.
Every edge of that graph belongs to the interval $(0.872,\lambda]$.
For a rival global LJ13 minimizer the maximum degree is at most ten.
\end{theorem}
\begin{proof}
Set $h_r=2W'(r^2)$ and $g_r=4W''(r^2)$. The pair Hessian on relative
velocity $u$ at displacement $d$ is
$h_r|u|^2+g_r(d\cdot u)^2$, $r=|d|$. Its trace is
$3h_r+g_rr^2=132r^{-14}-60r^{-8}$.
Translating any subset in the three coordinate directions and summing
second variations shows that the sum of these traces across the cut
is nonnegative. Every nontrivial cut therefore meets the graph.
\Cref{sep} and $\lambda<1.141$ give the claimed edge interval and
local planarity. Five points have an affine dependence. Separating its
signs gives two independent random vertices on disjoint supports of
sizes $a,b$ with the same mean, $a+b\le5$. In a clique their variances
are at most $\lambda^2(1-1/a)/2$ and $\lambda^2(1-1/b)/2$, by averaging
squared distances of independent copies. Their expected squared
distance would be at most $7\lambda^2/12<0.872^2$, impossible.
Finally $\lambda<1.2\rr$, so \Cref{main} gives the degree claim.
\end{proof}
Thus after translation every rival has all coordinates bounded by
$(n-1)\lambda$ in absolute value. A global minimizer exists by induction.
The union of minimizing subclusters placed with all cross distances
larger than one strictly beats their separate energies. An unbounded
minimizing sequence modulo translations would, on a subsequence,
split into bounded subclusters at diverging distances, contradicting
this strict comparison. Collisions are excluded by the repulsive core.

\textbf{Additional checks on the obstruction.}
The four laws of \Cref{triangle} pass three averaged Hessian
tests as well. Fix a root, keep it still, and assign to each neighbour
at radius $a$ and direction $u$ one of the velocities
$f(a)e$, $f(a)u$, $f(a)e\times u$. Here $f$ is arbitrary and in the
first and third cases sum over the three coordinate vectors $e$.
Average the resulting quadratic forms over roots and divide by $n-1$.
For the root bonds the diagonal entries are $p_a$ times respectively
$3h_a+g_aa^2$, $h_a+g_aa^2$, $2h_a$. For the other pairs add
$(n-2)/2$ times the triangle expectation of the following expressions,
with $x=f(a),z=f(b)$ and $L=x^2+z^2-2txz$,
\begin{align*}
 &(3h_c+g_cc^2)(x-z)^2,\\
 &h_c L+g_c((a-bt)x+(b-at)z)^2,\\
 &2h_c L+g_c(1-t^2)(bx-az)^2 .
\end{align*}
These follow by substitution into the pair Hessian. The verifier
checks the three matrices as for low degrees above,
removing the verified rotation null direction $f(a)=a$ in the last
test. These comparisons average over roots before checking positivity.
They do not impose the Hessian at each individual root or connectivity
of a single graph.

\subsection{Interchanging the two endpoint shells}\label{clearance}
\begin{theorem}
For $n=12,13$ any stationary configuration of energy at most $T_n$ has minimum
separation strictly above $0.89$. In particular the local planarity
argument now applies through the cutoff $1.2\rr$.
\end{theorem}
\begin{proof}
Suppose a shortest bond $pq$ has length $d\le0.89$.
\Cref{sep} gives $d>0.872$. Project onto a line through a
diametral pair. Any gap greater than one in the ordered projections
would make all interactions across the gap strictly attractive, giving
a nonzero total force on one side. Hence the diameter is at most
$n-1<14$.
Fix one orientation, $p$ at the origin, $q$ at $de$ with $|e|=1$.
There are $m=n-2$ other atoms $x_i n_i$ with $|n_i|=1$.
Write $J(r)=r^{-12}-r^{-6}$ and $c(r)=J(r)/r$.

Use scalar functions $f,h,u$ interpolated linearly on the knots
\[
 0.872,0.94,0.97,1,1.08,1.2,1.4,1.55,1.7,1.85,2.1,2.3,2.6,3,
\]
constant beyond 3. Use a vector $a(x)$ similarly interpolated between
the first seven standard basis vectors in $\R^8$ on the shorter list
$0.872,1,1.2,1.55,1.85,2.3,3$. Set $a_q=e_8$ and
$\eta(x)=a_7(x)$. For the stored positive definite matrices put
\[
 K(A,B,t)=\sum_{k=0}^8 P_k(t)\,A^{\mathsf T} M_k B.
\]
Extend the shell indices to include $q$, with radius $d$, direction $e$,
and multiplier $u_q=0$. In the orientated sum use the kernel
\[
 \widehat K_{ij}=K(a_i,a_j,n_i\cdot n_j)
 +(n_i\cdot n_j)(u_i c(x_j)+u_j c(x_i)).
\]
Here $a_i=a(x_i)$ and $u_i=u(x_i)$ except at $q$.
Then $\sum_{i,j}\widehat K_{ij}\ge0$ by the addition theorem and the
equilibrium equation $\sum_i c(x_i)n_i=0$ at $p$.

For a pair of the $m$ other atoms put $x=x_i$, $z=x_j$,
$t=n_i\cdot n_j$, $Q=x^2+z^2-2xzt$. Use the residual
\begin{align*}
 B_{ij}={}&W(Q)-J(\sqrt Q)
 \frac{f(x)x(x-zt)+f(z)z(z-xt)}{Q}
 -\widehat K_{ij}-h(x)-h(z)\\
 &-\eta(x)\eta(z)\{W(Q)+0.8J(\sqrt Q)+0.469\}.
\end{align*}
The last term handles points far from the chosen origin. Indeed
$W(r^2)+0.8J(r)=\frac{49}{45}W((7/9)^{1/3}r^2)$.
The one-frequency minorant at this scaled radius applies
since $(7/9)^{1/6}\,0.872>0.684$. As $0.469>(49/45)0.43$,
the sum over $i<j$ of the subtracted braces weighted by
$\eta_i\eta_j$ is at least $-(49/45)(2.7/2)\sum_i\eta_i^2
\ge-1.474\sum_i\eta_i^2$ by Fourier positivity.

Give $p,q$ velocities $b_p de/12,b_q de/12$ and each remaining
atom velocity $f(x_i)x_i n_i/12$. The derivative on $ij$ is the
second term in $B_{ij}$. For a single remaining atom write
$x=r_{pi},z=r_{qi}$ and denote by $\dot W_{ab}$ the pair derivative
for these velocities. Define
\begin{align*}
 G_i(p,q)={}& W(x^2)+W(z^2)+\dot W_{pi}+\dot W_{qi}
              +\frac{W(d^2)+\dot W_{pq}-T_n}{m}\\
   &-\widehat K_{iq}-\frac12\widehat K_{ii}
   -\frac{\widehat K_{qq}}{2m}
   +(m-1)h(x)-1.474\,\eta(x)^2 .
\end{align*}
The $h$ terms cancel on summation. The derivatives sum to zero.
Thus $\E-T_n\ge\sum_{i<j}B_{ij}+\sum_i G_i(p,q)$.
For the reversed orientation use the same coefficients, with the
origin and marked atom exchanged. The exact tests are
\[
 B_{ij}>0,\qquad \tfrac12\{G_i(p,q)+G_i(q,p)\}>0.
\]
Averaging the two inequalities for $\E-T_n$ gives a contradiction.
This interchange keeps the distances from each third atom to both
endpoints in one inequality. The individual $G_i$ need not be positive.

\textbf{Verification.}
The rational records in \texttt{exact/clearance.json} encode the upper
triangles of $M_k$ in row order followed by the values of $f,h,u$ and
$b_p,b_q$, each integer divided by $10^8$. The program
\texttt{exact/clearance.py} checks positive leading minors and reconstructs
both tests. For the averaged $G_i$ use the cosine
$(x^2+d^2-z^2)/(2xd)$ and its swap. For example, the averaged
derivative on the two incident bonds and the allocated central bond is
\begin{align*}
 &-\tfrac12\{J(x)f(x)+J(z)f(z)\}
 -\tfrac{x^2+z^2-d^2}{4}\left(\frac{J(z)f(x)}{z^2}+
                              \frac{J(x)f(z)}{x^2}\right)\\
 &-(b_q-b_p)\left(\frac{J(x)(x^2+d^2-z^2)}{4x^2}
               +\frac{J(z)(z^2+d^2-x^2)}{4z^2}+\frac{J(d)}m\right).
\end{align*}
Clear $x^{13}z^{13}Q^7$ for $B_{ij}$ and $x^{14}z^{14}d^{14}$
for the other test. Use the tensor Bernstein procedure above on each
knot box, splitting the tail at $4,6,9$, with $-1\le t\le1$ or
$0.872\le d\le0.89$ respectively. Discard boxes entirely in
$Q<0.872^2$ or $|x-z|>d$ respectively. For $B_{ij}$ with $x,z\ge3$,
$f=-0.8$ and $\eta=1$ cancel the potential terms. Use
$|P_k|\le1$ and $|c(x)|,|c(z)|\le3^{-7}$ instead.
Finally $0.89^2>7(1.2\rr)^2/12$, giving the planarity assertion.
\end{proof}

\subsection{A vertex with at least seven close neighbours}\label{bond}
\begin{theorem}
Every stationary LJ13 configuration with $\E\le\Ico$ has an atom
with at least seven neighbours at distances strictly below $1.349<1.4\rr$.
\end{theorem}
\begin{proof}
Call such pairs short and let $m$ count them. Use
$J(r)=r^{-12}-r^{-6}$ and $\operatorname{sinc}(t)=\sin(t)/t$ as in \Cref{fourier}.
For $(a,b,c,w)=(1.50446,-0.07627,-0.2447,1.410675)$ set
\[
 D(r)=aW(r^2)+bJ(r)+\mathbf1_{r<1.349}-c-w\operatorname{sinc}(4r),
 \quad S=39-78c+13w/2+a\Ico.
\]
The univariate test of \Cref{fourier} gives $0<S<1$, $D(r)>0$
for all $r>0$, and $D(r)>S$ for $0<r\le0.91$ or $1.16\le r<1.349$.
The indicator is zero at the cutoff. Thus
$0<\sum_{i<j} D(r_{ij})\le m-39+S$ and $m\ge39$.

If every degree is at most six, then $m=39$ and every degree equals six.
Each short length now lies in $(0.91,1.16)$, by the slack bound.
Two nonadjacent vertices have six neighbours each among eleven others,
so they have a common neighbour. Thus each long length belongs to
$[1.349,2.32]$. This uses the graph before averaging over the triples.

In a uniform ordered triple of distinct atoms let $x,y$ be the two squared
distances from the first atom and $z$ the opposite squared distance. Put
$t=(x+y-z)/(2\sqrt{xy})$, $s(x)=\mathbf1_{\sqrt x<1.349}$,
$j(x)=x^{-6}-x^{-3}$, $v(x)=j(x)/\sqrt x$. For arbitrary real functions define
\[
 B_k(f,g)=f(x)g(x)+11P_k(t)f(x)g(y).
\]
Then $\mathbb E B_k(f,f)\ge0$ by angular positivity at every root, and
$\mathbb E B_1(f,v)=0$ by force balance. Also $\mathbb E j(x)=0$ and
$\mathbb E[h(x)(s(x)+11s(y)-6)]=0$, the latter by conditioning on the
first two atoms and using degree six.

For the rational amplitudes in \texttt{exact/bond.py}, the average over
the six permutations of $x,y,z$ of the following expression is strictly
positive:
\[
\begin{aligned}
 &W(x)-\Ico/78-\beta j(x)-h(x)(s(x)+11s(y)-6)\\
 &\qquad{}-B_1(f,v)-\sum_{k\in\{1,3,4,5,6,7\}}B_k(g_k,g_k).
\end{aligned}
\]
Here $\beta=58318/10^7$. With coefficients $(a,b,c,d,e,l)$ divided
by $10^7$ from \texttt{FORCE} and \texttt{DEGREE} respectively,
$\sqrt x f(x)$ and $h(x)$ are $a+du+lu^2$ on short pairs and
$b+cw+ew^2$ on long pairs, $u=5(x-1)$, $w=x-3$.
For $(A,B,C)$ from \texttt{AMPLITUDES} divided by $10^7$,
$x^{(k\bmod 2)/2}g_k(x)$ equals $A$ or $B+Cw$ respectively.
Parity cancels the square roots. The verifier clears $(xyz)^7$ and
positive integer denominators and uses the shell Bernstein procedure
with cyclic subdivision on all four closed boxes up to permutation,
according to the number of short sides. Taking expectations gives
$\E>\Ico$, a contradiction.
\end{proof}

\subsection{An origin that need not be occupied}\label{annulus}

\begin{theorem}
Any stationary thirteen-atom configuration contained in a closed ball
of radius $1.11$ has energy at least $\Ico$, with equality only on the
icosahedral orbit. In particular every rival global minimizer has
circumradius strictly above $1.11$.
For twelve atoms, if a stationary configuration of energy at most
$-37.967599$ lies in a closed ball of radius $1.05$, one atom lies
strictly within $0.25$ of its centre.
\end{theorem}
\begin{proof}
Assume the energy is no greater than the comparison value, denoted by
$T$ in this proof only. \Cref{sep} gives squared pair distances
above $0.76$. We exclude a configuration in the closed annulus
$[l,h]$ about an arbitrary point, with
\[
 (l,h)=(0.235,1.11)\quad(n=13),\qquad (0.25,1.05)\quad(n=12).
\]
Put the chosen origin at that point. All $n$ atoms now belong to the
shell. Write $x_i n_i$ for their positions with $|n_i|=1$. Let
\[
 v(x)=(1,a,a^2,a^3)^{\mathsf T},\qquad a=(2x-l-h)/(h-l),
 \qquad D(x)=v(x)^{\mathsf T}u,
\]
and $K(x,z,t)=\sum_{k=0}^9P_k(t)v(x)^{\mathsf T}M_kv(z)$.
With $Q=x^2+z^2-2xzt$ the verified inequality is
\begin{align*}
 W(Q)+2W'(Q)\{(x-zt)D(x)+(z-xt)D(z)\}
 &-\frac{T}{\binom n2}-K(x,z,t)\\
 &-\frac{K(x,x,1)+K(z,z,1)}{2(n-1)}>0.
\end{align*}
For the test use the interval above for both radii, $-1\le t\le1$
and $Q\ge0.76$. The records in \texttt{shell/annulus.json} contain
the ten rational matrices and the vector $u$.
The verifier \texttt{shell/annulus.py} checks positive definiteness by
leading minors. It clears $Q^7$ and applies the Bernstein test of
\Cref{exceptioncheck}, starting with the two angular halves. It needs no exclusion
zones around zeros.

Sum over unordered pairs. The velocities $D(x_i)n_i$ give zero total
derivative at stationarity. Every diagonal correction occurs $n-1$
times, giving
\[
 \E-T>\frac12\sum_{i,j=1}^n K(x_i,x_j,n_i\cdot n_j)\ge0
\]
by the addition theorem, a contradiction. Thus there must be an atom
at distance less than $l$ from the centre of any containing ball of
radius $h$. For thirteen it is within $1.345<1.4\rr$ of all others.
\Cref{main} finishes the proof.
\end{proof}
The argument for twelve needs stationarity of those twelve atoms.
It cannot be applied directly after deleting one atom of a stationary
thirteen-atom configuration.

\clearpage
\section{Rotation groups and distance distributions}\label{app:orbits}
We first compare all configurations with a prescribed rotation.
For configurations without that symmetry we use less information,
beginning with the distribution of distances. The bounds on this
distribution will restrict the graphs used in \Cref{app:geometry}.

\subsection{Global comparison under a fivefold rotation}\label{fivefold}
Let $Z_{12}$ be the local twelve-atom minimizer isolated in
\Cref{basins}, and $Z_{13}=X_*$. Both are invariant under a
rotation through $2\pi/5$.
\begin{theorem}\label{fivefoldresult}
For $n=12,13$, among all sets of $n$ distinct points in $\R^3$ invariant
under a rotation of order five, $Z_n$ is the unique energy minimizer up to
rigid motions and relabelling. No stationarity, reflection symmetry or
choice of the number of atoms on the axis is required.
\end{theorem}

\textbf{A larger comparison region for twelve atoms.}
Label the rational-parameter trial $X$ of \Cref{basins}.
Its 36 short pairs are the eleven incident to the origin, the five
from the pole to the upper ring, the ten ring edges and the ten nearest
cross-ring pairs. The other 30 are long. The following test allows
asymmetric deformations.

\begin{lemma}\label{edgecomparison}
Suppose $X+u$ has all short lengths at most $1.14$ and all long lengths
at least $1.4$. Assume $\sum u_i=0$, $\sum X_i\times u_i=0$, and
$|u_i-u_j|\le0.30$ for every pair. Then
\[
 \E(X+u)\ge\E(X)+\nabla\E(X)\cdot u+\tfrac14\|u\|^2
 \quad\text{and}\quad
 \E(X+u)\ge\E(Z_{12})
\]
with equality in the second comparison only on the orbit of $Z_{12}$.
\end{lemma}
\begin{proof}
Use \eqref{eq:basin-stretch} in \Cref{basins} with the following changes. For short
pairs use $U=1.14^2$ and multiply the stated $B$ by $2/5$ if
$b_0<0.97$. This only lowers the positive coefficient required in the
stretching case, and the same completion of the square applies with the
new $B$. For long pairs take $L=1.4^2$. Replace $2\rho^2$ in the matrix
by $0.30^2$ since $v\le0.30^2$. Subtract one quarter of the metric in
place of the full metric. The exact check in \texttt{local/eleven.py}
verifies the pair types and curvature signs and proves the resulting
matrix positive by the same rational elimination. This proves the first
comparison. If the energy is at most $\E(X)$ it follows that
$\|u\|\le4\cdot10^{-9}$, so \Cref{basins} applies.
\end{proof}

\begin{proof}[Proof of \Cref{fivefoldresult}]
Work in the pair-minimum units and assume $\E\le\E(Z_n)$.
By \Cref{fourier} all distances exceed $4/5$.
Each orbit is an axial point or a regular pentagon perpendicular to
the axis. For $m$ axial atoms their internal energy is at least
\[
 -(m-1)-2\sum_{j=2}^{m-1}(m-j)(4j/5)^{-6}
\]
by ordering them along the axis. This exceeds $-14$ for $m\le13$.
With one pentagon, $m=7$ or $8$ and this bound exceeds $-8$.
For any ring atom the $(j+1)$st closest axial atom has vertical
separation at least $2j/5$, by the spacing. Its total interaction
with the axis is at least $-3-2\sum_{j=3}^7(2j/5)^{-6}>-4$.
Together with the ten ring pairs the sharper sum gives
$-8-10-5(3+2\sum_{j=3}^7(2j/5)^{-6})>-37.2$.
Thus two pentagons are necessary.

\textbf{Compact domain.}
If a gap between consecutive occupied heights exceeds one, translate
all atoms above it down until the gap is one. This preserves the
symmetry and strictly lowers the energy since cross distances decrease
and stay at least one. After finitely many such steps the vertical
span is at most $n-9$. A strict decrease will be impossible once the
comparison is proved on this domain.

The pentagon radii exceed $0.68$ by the ring edge length. If one radius
is at least two, its ten internal pairs and five pairs per axial atom
each contribute at least $-2/2^6$. Of the 25 cross pairs, at least
15 have azimuthal cosine $\le0.31$ since a shorter arc than $4\pi/5$
contains at most two vertices of a pentagon. Their squared distances
are at least $4(1-0.31^2)>3.6$ by minimizing over the other radius.
Pricing these at $-2/3.6^3$ and every remaining pair at $-1$ gives
a bound above $-33$ for twelve and $-40$ for thirteen, excluding this case.

Use axial heights $0,h$ and, for thirteen, $-k$. Write $a\ge b$ for
the ring heights with radii $r,s$. By reversing the axis if necessary,
take $a+b\le h$ for twelve, $a+b\le0$ for thirteen. The lower ring is
turned by $\pi+\theta$ relative to the upper. By relabelling and reflection
we take $0\le\theta\le\pi/5$. Put $w=\tan(\theta/2)\in[0,0.33]$.
Writing $m=n-9$, the initial box uses
\[
 0.8\le h,k\le m,\quad -m\le a,b\le m,\quad
 0.68\le r,s\le2,
\]
with $b\le1.5$ for twelve and $b\le0$ for thirteen. Omit $k$ for twelve.

\textbf{Interval comparison.}
In addition to axial pairs use five copies of each ring-to-axis distance,
five of each ring edge and diagonal per ring, and five of each squared
cross distance
\[
 (a-b)^2+(r-s)^2+2rs\bigl(1+\cos(2\pi j/5+\theta)\bigr),\quad 0\le j<5.
\]
The short cross pairs in \Cref{edgecomparison} correspond to $j=2,3$.

The verifier \texttt{local/eleven\_rotation.py} uses closed boxes with
endpoints rounded out on grid $1/S$, $S=2^{14}$. It encloses the
pentagon sines, cosines and squared unit-radius chords on grid $10^{-6}$
by exact squaring. For the twist it uses $(1-w^2,2w)/(1+w^2)$
on grid $2^{-20}$ with the respective monotonicities. Squared distances
are enclosed on grid $1/S^2$. Discard boxes violating the ordering,
span or separation tests. For each squared-distance interval, round
outward to grid $1/S$, project one onto it and evaluate $W$ there,
rounding down to grid $10^{-7}$. Arguments above 16 may be reduced
to 16 by monotonicity and positive costs capped at one.
Discard if the summed lower bound exceeds the trial upper bound
from \Cref{basins} or $\Ico$, respectively.

\textbf{Returning to the labelled comparisons.}
For a remaining box, use the reference ring radii $r_0,s_0$ of $X$
or $X_*$ in physical units. Rotate around the vertical axis by an
angle $\alpha\in[-\theta,0]$ chosen so that
\[
 r r_0\sin\alpha+s s_0\sin(\alpha+\theta)=0 .
\]
This is possible by continuity. The horizontal components of the
rotation slice condition vanish by the fivefold symmetry, and the
equation above kills its vertical component. Match centroids by
a vertical translation, which preserves that condition and all
displacement differences.

Before translation, for the upper ring with reference height $a_0$
the squared displacement per atom is bounded by
\[
 (r-r_0)^2+(a-a_0)^2+4rr_0 w^2
\]
since $|\alpha|\le\theta\le2w$. The same bound with $s,b$ applies to
the lower ring. On the axis only the heights change. The verifier
truncates the reference coordinates on grid $1/S$ with a one-unit
error allowance, using sixth powers for $\rr,2\rr/\sqrt5,\rr/\sqrt5$.
For twelve it requires each displacement to be at most $0.15$ and
checks the short and long bounds of \Cref{edgecomparison}.
For thirteen it requires each displacement to be at most
$0.19\cdot0.96/\sqrt2$. All displacement differences then have norm
at most $\sqrt2\cdot0.19\rr$ since $\rr>0.96$. The matrix comparison
of \Cref{basins} applies directly on the slice, as it only
requires these pairwise bounds. Thus both returns prove the comparison
and characterize equality.

\textbf{Exhaustion.}
If no test settles a box, bisect a widest side, counting widths of
$r,s,w$ twice, at a grid midpoint rounded down and including the cut
in both children. An unsplittable box or a depth limit fails the check.
The verifier exhausts both initial boxes. All vector operations use
signed 64-bit integers. The absolute heights are at most $4S$ in grid
units, radii at most $2S$, and the twist parameter at most $S/2$.
The largest products in the angular and displacement bounds are below
$24S^2\,2^{20}+2^{20}$ and $4S^4+S^2$, respectively. Both fit with
room to spare. The energy table and the checks on the trial and the
angular constants use arbitrary precision integers or exact fractions.
\end{proof}

\subsection{Global comparison with at least three proper symmetries}\label{rotation}

\begin{proof}[Proof of \Cref{rotationresult}]
Every symmetry fixes the centroid. A collinear configuration admits
arbitrary rotations about its line. Otherwise the proper symmetry
group is finite since a rotation fixing all points is the identity.
Either there is a rotation of order $k\ge3$, or there are two different
half-turns. In the latter case their product is a rotation by twice
the angle between their axes. Unless that rotation has order at least
three, the axes are perpendicular, and their product is the half-turn
around the third perpendicular axis. Thus it suffices to treat one
specified cyclic group, or the group of the three coordinate half-turns
and the identity. \Cref{fivefoldresult} treats order five.

\textbf{Why the stationary tests suffice.}
Suppose some configuration with the specified symmetry has energy
at most $\E(Z_n)$. There is a minimum within that symmetry class.
For cyclic symmetry use the vertical gap compression of
\Cref{fivefold} and fix one height. A minimizing sequence can
therefore escape only by unbounded radii. Pass to a subsequence
with fixed orbit sizes and with each ring radius either bounded or
tending to infinity. Suppose $b\ge1$ regular $k$-gons escape.
Interactions with the bounded part and within each escaping ring tend
to zero. Between each two such rings at most $k$ distances can stay
bounded, since the distances within each ring diverge. More explicitly
one can pass to a subsequence with each pair distance converging in
$[0,\infty]$. Choose the sequence with energies at most $\E(Z_n)$
(a constant sequence suffices at equality). \Cref{fourier}
gives separation above $0.8$. On the $s=n-bk$ bounded atoms use the
one-frequency minorant of \Cref{clearance}. The limiting energy is at least
\[
 -0.43\binom s2-1.35s-k\binom b2>\E(Z_n)
 \quad(3\le k\le n,\ 1\le b\le\lfloor n/k\rfloor).
\]
For the perpendicular half-turns compress the ordered projections on
each coordinate axis in turn. Replace every gap exceeding one by one,
keeping the list symmetric about zero. This commutes with the sign
changes, decreases energy if any gap changes and bounds all coordinates.
For both arguments collisions are excluded by the energy bound, and
invariance under the fixed group persists at the limit.

At a minimum with the specified symmetry the full gradient is zero.
Indeed the gradient transforms with the configuration under each
rotation and induced permutation. Moving along the negative gradient
preserves the symmetry and would strictly decrease energy if it were
nonzero. Thus \Cref{sep} and \Cref{clearance} apply.
The diameter is at most $n-1$ by projection. If we exclude all
stationary configurations in the class of energy at most $\E(Z_n)$
except the trial orbit, this also proves uniqueness among arbitrary
competitors in the class. Any competitor at the minimum is itself
stationary.

\textbf{At most one ring.}
Write $d=0.872$ and $B(q)=2/\max(1,q)^3-1/\max(1,q)^6$.
If a squared distance is at least $q$, its energy is at least $-B(q)$.
For $p$ axial atoms their total benefit (negative energy) is at most
$A(p)=\sum_{j=1}^{p-1}(p-j)B(j^2d^2)$. With one $k$-gon put
$p=n-k$ and $L=d^2/3,d^2/2,d^2$ for $k=3$, $4\le k\le5$,
$k\ge6$ respectively. The squared ring radius exceeds $L$ by its edge
length. Nonadjacent chords are at least $2\cos(\pi/k)$ times the edge.
Thus total benefit is at most
\[
 A(p)+k+\frac{k(k-3)}2 B(cd^2)
      +k\sum_{j=0}^{p-1}B(L+j^2d^2/4),
 \quad c=\begin{cases}2& k\le5,\\3& k\ge6.\end{cases}
\]
The last sum uses the spacing argument in \Cref{fivefold}.
The verifier \texttt{exact/rotations.py} checks this bound for $3\le k\le n$
and $A(n)$ alone. Each is below $37.96$ or $44.32$ respectively.

\textbf{Cyclic layouts.}
With at least two rings, orders $3,4,6$ remain. List the $m$ rings
and $n-km$ axial atoms by height. Enumerate every binary word for
their types up to reversal, allowing zero gaps. The variables are the
$m$ radii and the consecutive gaps. Every gap is at most one by the
projection argument, with lower bound $d$ between axial atoms.
The radii are at most seven because each ring contains a chord at
least $\sqrt3$ times the radius. The lower bounds are $0.616$ for
orders four and six and $0.513$ for order three. For order three
we use separation $0.89$ throughout in place of $d$.

The internal squared lengths of a triangle of radius $r$ are $3r^2$.
For square and hexagon the squared lengths divided by $r^2$ are
$2,4$ and $1,3,4$ with respective multiplicities $4,2$ and $6,6,3$.
Axis-to-ring distances use the Pythagorean theorem with multiplicity
$k$. For rings at height difference $h$ with radii $r,s$ use
\[
 q=h^2+(r-s)^2+rs\,L(\theta),\qquad L(\theta)=2-2\cos\theta.
\]
There are $k$ angles in $[0,\pi]$ each with multiplicity $k$,
counted with ties. Their ordered values meet the successive closed
intervals of width $\pi/k$ partitioning $[0,\pi]$ by equal spacing.
For squares and hexagons use these intervals independently, rounding
the chord factors out to scale $10^{-4}$. The only irrational endpoint
values are $2\pm\sqrt2$ and $2\pm\sqrt3$.

\textbf{Triangular rings.}
The azimuth of a triangle is a point on a circle of circumference
$120^\circ$. For two triangles separated by phase distance
$\theta\in[0,60^\circ]$ the three angles are
$\theta,120^\circ-\theta,120^\circ+\theta$.
The verifier \texttt{exact/triads.cpp} partitions the phase distance
at $0,15,30,45,52.5,60$ degrees. Within each interval take the sum
of the three energy lower bounds with multiplicity three. Ignore an
interval if the nearest squared length cannot exceed the separation
floor. For each ring pair first use the least of these costs. Remove
any interval where replacing this minimum by the interval cost would
already exceed the target for the entire configuration. For every
triple of phases the three circular distances satisfy the triangle
inequalities and have sum at most $120^\circ$ by ordering the points
around the circle. Discard boxes where the remaining ranges violate
either test.

For four rings we also check common phases at selected depths.
Divide the phase circle into $2b$ closed equal arcs, where
$b=8,16,32,64$ according to depth. Fix phase zero for the first
ring and put the second in the first half by reflection. Enumerate
all arc assignments to the other three rings subject to this convention.
For each ring pair reprice the separation in bins of the same width.
For a ring in arc $i$ (starting at zero), its distance from the first
lies in bin $\min(i,2b-1-i)$. For two other arcs at circular index
distance $j$ the possible bins are $j-1,j$ clipped to $0,\ldots,b-1$.
Indeed the displacement of two points from their arc starts changes
the signed difference by at most one arc width. Take the cheaper bin.
Pruning a partial assignment charges the cheapest possible cost to
each unassigned pair. Failure of all assignments excludes the box.

All chord factors follow from interval bisection. On the mesh
$60^\circ/256$ start at multiples of $60^\circ$ and use
\[
 L(\theta)=2\mp\sqrt{4-L(2\theta)}
\]
with minus up to $90^\circ$ and plus beyond, reflecting double angles
above $180^\circ$. Use integer square root by bisection on scale
$2^{24}$, allowing one unit upwards. The coarser scale-$10^4$ enclosures
are checked against this table. Monotonicity then covers the intervals.
For thirteen atoms with four rings the remaining atom is axial.
When all its neighbours lie within $1.349$ the box returns directly to
\Cref{main}. This step retains the equality case.

\textbf{Perpendicular half-turns.}
With the common fixed point at zero, the group changes an even
number of coordinate signs. Its orbits are the origin, opposite pairs
on axes, and quadruples generated from $(x,y,\pm z)$ with $x,y,z\ge0$
and at least two nonzero coordinates. Zero coordinates are included
in the boxes. The origin occurs exactly for thirteen atoms.
For $g=0,1,2,3$ quadruples, distribute $6-2g$ pairs over the three
axes in nonincreasing counts by permuting axes. Sort pairs on each
axis by absolute coordinate. Order the quadruples by decreasing $x$.
If $g=3$ there are no pairs, so we may first choose the largest
coordinate of all as the first $x$, with $y\ge z$ in that quadruple.
One reflection makes the first quadruple's sign positive.
Enumerate all remaining sign choices. Every coordinate magnitude
is at most six since its negative also occurs in the projection.

The verifier \texttt{exact/halfturns.cpp} bounds squared distances
by summing squared intervals of coordinate sums or differences.
It counts each internal opposite pair once and each of the three
internal sign changes of a quadruple twice. Between two orbits
keep one representative of the first and all points of the second,
multiplying each cost by the size of the first, by transitivity.
It checks total multiplicity $\binom n2$. For thirteen use the
same return at $1.349$ with the origin as distinguished atom.

\textbf{Exhaustion and precision.}
All three verifiers use closed intervals on the mesh $1/S$ with
$S=4096$, rounding outwards. Enclose squared distances on mesh $1/S^2$.
Reject a box if a pair upper endpoint is at most the squared separation
floor, or a required ordering is impossible. Otherwise round the distance
squares outwards to mesh $1/S$ and price by projecting one onto the
interval as in \Cref{fivefold}. The energy table rounds down to
$10^{-6}$ with positive values capped at one and arguments above 16
reduced to 16. The rejection thresholds $-37.967599$ and $-44.326801$
are strictly above the trial energies. One may charge $-1$ to unprocessed
pairs. Bisect a widest interval at the grid midpoint rounded down,
including it in both children. An unresolved grid cell or a resource
limit fails the proof.

The table uses arbitrary precision or signed 128-bit arithmetic.
For $1\le i\le16S$, the scaled numerator is
$10^6S^3(S^3-2i^3)$ and denominator $i^6$. Even $10^6 i^6$ is below
$2^{117}$. Other integer operations fit signed 64 bits. In particular
$r s$ in grid units is at most $49S^2$, scaled chord factors are at
most $4\cdot2^{24}$, and a squared distance before scaling by $10^6$
is below $500S^2$. The replays exhaust all layouts.
\end{proof}
In consequence any different global minimizer has either trivial
proper symmetry group or just one half-turn. The argument does not
exclude either possibility.

\subsection{An exclusion for imperfect symmetry}\label{almost}
\begin{corollary}
If a global minimizer $X$ differs from $Z_n$, it has aligned distance
strictly greater than $10^{-7}$ from every configuration with at least
three proper symmetries, allowing arbitrary relabellings. Distance here
is the Euclidean norm of all displacements in pair-minimum units.
\end{corollary}
\begin{proof}
Let $\epsilon=10^{-7}$. Suppose $Y$ has the stated symmetry and, in
a common frame, $\|Y-X\|\le\epsilon$. The previous theorem alone
gives no explicit radius. We use the rounding margins of its tests.

Dilate $Y$ by $1+2\epsilon$ to $Y'$. All pair lengths exceed $0.89$,
since $(1+2\epsilon)(0.89-\sqrt2\epsilon)>0.89$.
If $r$ is an original length the change of its displacement vector
has norm at most
$2\epsilon r+(1+2\epsilon)\sqrt2\epsilon\le4\epsilon r$.
For $U(s)=W(s^2)$ and $s$ on the resulting segment of lengths,
$s\ge(1-4\epsilon)r>0.88$. The radial and tangential eigenvalues of
the Hessian of this individual pair potential satisfy
\[
 r^2\max(|U''(s)|,|U'(s)/s|)
 \le\frac{156(0.88)^{-12}+84(0.88)^{-6}}{(1-4\epsilon)^2}<1500.
\]
Taylor expansion at $X$ cancels the total linear term by stationarity.
Hence $\E(Y')-\E(X)\le78\cdot750(4\epsilon)^2<10^{-8}$.

For the cyclic test compress gaps on the rotation axis to at most
one. For the half-turn test do this on the three coordinate axes.
In any direction the sorted projections of $X$ have gaps at most
one by stationarity. Sorting changes each entry by at most $\epsilon$
under the initial perturbation, so before compression each gap of
$Y'$ is at most $(1+2\epsilon)^2<1+5\epsilon$.
The compressed configuration $Y''$ still has separation above $0.89$
because a changed pair retains a coordinate difference at least one.
Its energy has not increased. Each pair vector has changed from $X$
by at most $48\epsilon+60\sqrt3\epsilon<0.00002$, using diameter
at most twelve for $X$. After matching centroids,
$\|Y''-X\|<0.0001$ by summing squared pair differences.
Ring radii are below seven since diameter is at most $12.00002$.
In the half-turn test all coordinates have magnitude at most six
by the gap compression. For thirteen atoms every vertex still has
a partner farther than $1.349$, since $1.4\rr>1.34902$.

The exclusions of \Cref{rotation} therefore apply directly to
$Y''$, whose energy is below the rejection thresholds. For order five
the integer cutoffs actually accept energies up to $-37.9675995$ and
$-44.3268014$ respectively, both above $\E(Z_n)+10^{-8}$.
For thirteen a local return would put every atom within $1.349$ of
the middle axial atom by the displacement tests. For twelve the first
inequality of \Cref{edgecomparison} gives $\|u\|<0.001$,
since $\|u\|^2/4-10^{-9}\|u\|\le10^{-8}$. This places $X$ in the
original local ball, again impossible.
\end{proof}

\subsection{Global bounds from reciprocal radii}\label{stress}
The obstruction in \Cref{triangle} still leaves room to improve
the unconditional lower bounds. A compact parametrization makes it
possible to test every triangle in a single box.

\begin{theorem}
For the unrestricted minima in three dimensions,
\[
  E_{12}>-41.23,\qquad E_{13}>-46.55.
\]
\end{theorem}
\begin{proof}
Write $L_n$ for the asserted bound. A minimizer exists by
\Cref{minima}. If its energy is at most $L_n<T_n$, all
separations exceed $0.89$ by \Cref{clearance}.
Using the ordered sample of \Cref{triangle}, set
\[
 B_k(f,g)=f(a)g(a)+(n-2)P_k(t)f(a)g(b).
\]
By \eqref{eq:triangle-law}, $\mathbb E B_k(g,g)\ge0$ for $k\ge1$,
$\mathbb E B_1(f,v)=0$ and $\mathbb E J(a)=0$.
Consider the residual
\[
 W(a^2)-\frac{L_n}{\binom n2}-\beta J(a)
   - B_1(f,v)-\sum_{k,j}B_k(g_{kj},g_{kj}).
\]
The file \texttt{exact/stress.json} specifies $\beta$ as the virial
entry and $f$ as the force vector. Each amplitude row specifies
a degree $1\le k\le11$ and one independent vector for $g_{kj}$.
Divide the virial entry and all vector coefficients by $10^7$.
Vectors give coefficients in increasing order for the Chebyshev
basis $T_i(1.78/a-1)$ of the first kind, $0\le i\le6$.

Average the residual over all six permutations and now sort
$a\le b\le c$. Put
\[
 x=1/a,\qquad y=a/b,\qquad z=(c-b)/a,\qquad h=1+yz.
\]
Then $(x,y,z)\in[0,100/89]\times[0,1]^2$.
The reciprocals are $(x,xy,xy/h)$, and the cosines for incident
sides $(a,b),(b,c),(c,a)$ are respectively
\[
 \tfrac12 y(1-z^2)-z,\qquad 1-\frac{y^2(1-z^2)}{2h},
 \qquad \frac{y(1+z^2)+2z}{2h}.
\]
Multiplication by $3h^{19}$ gives a polynomial. The largest possible
denominator power comes from $f(c)v(c)$.

The verifier \texttt{exact/stress.py} constructs this polynomial
over the rationals and checks strict positivity on the whole box.
It converts to tensor Bernstein coefficients, scales by a common
positive factor and rounds down to integers of magnitude at most
$2^{61}$. It bisects cyclically in $x,y,z$ with each de Casteljau
average rounded down, accepting a box only when all lower
coefficients are positive. All averages preserve these lower bounds
and the intermediate sums fit signed 64-bit arithmetic.
The expectation of the residual is therefore strictly positive by
exchangeability. This forces energy greater than $L_n$, a contradiction.
\end{proof}

\subsection{A strict majority of short pairs}\label{majority}
\begin{theorem}
For $n=12,13$ let $H_{12}=-37.967599$, $H_{13}=\Ico$.
If $X$ is stationary and $\E(X)\le H_n$, strictly more than half of
its pairs have length below $1.349$. Thus there are at least $34$
such pairs for twelve atoms and at least $40$ for thirteen.
\end{theorem}
\begin{proof}
Put $N=\binom n2$ and let $m$ count these pairs. With $D,a,c,w$ as in
\Cref{bond}, the same Fourier average and virial identity give
\[
 0<\sum_{i<j}D(r_{ij})\le m-N/2+S_n,\qquad
 S_n=N/2-Nc+nw/2+aH_n.
\]
Here $0<S_{12}<S_{13}<0.6$. Suppose $m\le N/2$. Integrality forces
equality, so each short pair has length in $(0.91,1.16)$.
Moreover $D(r)>0.06$ for $r\ge2.1$, by the same sinc polynomial test
through $3$ and the tail bound beyond. If a pair were at least $4.2$
apart, every other atom would contribute a distinct pair of length
at least $2.1$ with an endpoint. This exhausts the budget.
These steps use no information about how evenly the edges are distributed.

On the squared knots corresponding to lengths
$(0.91,1.16,1.349,1.55,1.8,2.1,2.5,4.2)$ let $A(x)$ interpolate the
eight coordinate vectors affinely in squared distance $x$.
Use $s,j,v,t$ as in \Cref{bond}, and replace $11$ by $n-2$
in $B_k$. For $e_k=k\bmod 2$ set $a_k(x)=A(x)x^{-e_k/2}$ and
$f(x)=u^{\mathsf T}A(x)/\sqrt x$. The six-permutation mean of
\begin{align*}
 W(x)-H_n/N-\beta j(x)-\lambda(s(x)-1/2)-B_1(f,v)\\
 {}-\sum_{k=0}^9 a_k(x)^{\mathsf T}M_k
 \bigl(a_k(x)+(n-2)P_k(t)a_k(y)\bigr)
\end{align*}
is strictly positive on every triangle in this support.
In \texttt{exact/localize.json}, divide integers by $10^9$.
The force row gives $(u,\beta,\lambda)$ and successive blocks list
upper triangular entries by row for $M_k$. Positive leading principal
minors certify positive definiteness.

The check in \texttt{exact/localize.py} multiplies three times the mean
by $(xyz)^7$, clearing the powers by Legendre parity. It covers the
unordered triples of the six closed knot intervals remaining after
omitting the gap. It rejects a box as geometrically impossible only
if the lower length of one side strictly exceeds the sum of the two
other upper lengths, tested by squaring. Otherwise the integer Bernstein
test of \Cref{stress} applies, bisecting the widest squared interval.
This includes collinear triangles. Taking expectations, the count and
force terms vanish and every subtracted matrix term has nonnegative
expectation by \eqref{eq:triangle-law}. Hence $\E>H_n$, a contradiction.
\end{proof}

\subsection{The geometry of gaps in the distance list}\label{complex}
\begin{lemma}[Simplex embedding]\label{simplexlemma}
Join pairs at distance at most $L$ in a finite subset of $\R^3$
of minimum distance $d$ with $d^2>7L^2/12$.
Every clique spans a simplex, and any two such simplices meet
precisely along their common face, allowing the empty face.
\end{lemma}
\begin{proof}
A failure gives an affine dependence with disjoint positive and negative
supports, each a clique. For an improper intersection, subtract common
barycentric weights first. Normalize to two probability vectors with
the same barycentre. A minimal such dependence uses at most five points,
since otherwise a nonproportional dependence on the same support lets
us perturb coefficients until one vanishes without changing signs.
If the two support sizes are $a,b$, independent samples from the two
vectors have expected squared distance equal to the sum of variances.
Each variance is half the mean squared distance between independent
copies. Hence
\[
 d^2\le \tfrac12L^2(2-1/a-1/b)\le7L^2/12,
\]
a contradiction. In particular there is no $K_5$ and each triangle lies
in at most two tetrahedra, one on either side.
\end{proof}

\begin{theorem}
Let $X$ be stationary.
\begin{enumerate}
\item For thirteen atoms with $\E\le\Ico$, either $X$ is congruent to
$X_*$ or, for every $1.349/\sqrt2\le L\le1.2\rr$, at least one pair
has distance in $(L,\sqrt2L]$.
\item For twelve atoms with $\E\le-37.967599$, suppose every distance
is at most $1.11$ or at least $1.57$. Then the $36$ short pairs are
exactly those of \Cref{fivefold} after relabelling.
\end{enumerate}
\end{theorem}
\begin{proof}
Join pairs at distance at most $L$, taking $L=1.11$ for twelve atoms.
The minimum distance $d$ satisfies $d^2>7L^2/12$ by the separation
bound. Apply the simplex lemma above.

Suppose all nonedges have length greater than $\sqrt2L$, automatic in
the second case. There is no induced four-cycle, since the sum of squared
diagonals is at most the sum of squared sides. Write $m$ for the number
of edges and $D$ for the maximum degree. The three hereditary graph
conditions just obtained give the following exact census up to
isomorphism.
\[
\begin{array}{c|l}
 n=13,\ m\ge39,\ D\le10 & \text{only the third power of a 13-cycle}\\
 n=12,\ m\ge35 & \text{six at }m=35,\ D=11,\text{ and the
 trial graph with }m=36.
\end{array}
\]
Here the third power joins vertices one, two or three steps apart.

For reproducibility, \texttt{local/complex\_graph.py} deletes vertices
of minimum degree. A floor $b$ on the number of edges at order $k$
implies the floor $b-\lfloor2b/k\rfloor$ at order $k-1$, by monotonicity.
Reversing the deletions from order one, append a vertex with each possible
neighbour set that meets the new floor, degree cap and minimum degree
rule. For every old nonneighbour its common neighbours with the new
vertex must form a clique of size at most three. For every new triangle,
its common neighbours must be independent and number at most two.
Check also each old triangle gaining a common neighbour. These tests
exclude precisely the forbidden extensions. To remove duplicates,
refine an ordered vertex partition starting from one cell, splitting by
sorted vectors of neighbour counts in the cells until stable.
If needed, take the first smallest nonsingleton cell, try each member
as its first singleton and recurse. Interchangeable twins need only
one branch. Take the least resulting adjacency array. All choices
respect relabelling and every array is a relabelling of its input.

For thirteen atoms suppose a rival lacks a distance in the indicated
interval. Its graph is exactly the graph at strict cutoff $1.349$.
\Cref{majority} gives $m\ge40$. \Cref{main}
gives $D\le10$. The unique census graph is six-regular, a contradiction.

For twelve atoms use the energy cutoff $-\Theta$. The univariate method in
\Cref{fourier}, checked by \texttt{local/complex\_shell.py},
gives, on both allowed intervals,
\[
 \begin{gathered}
 aW(r^2)+bJ(r)+\mathbf1_{r\le1.11}> c+w\operatorname{sinc}(kr),\\
 (a,b,c,w,k)=(1.1765,-0.038,-0.109,0.562,3.68).
 \end{gathered}
\]
Summing yields $m>66c-6w+a\Theta>34$. Thus there is a vertex joined to
all eleven others. Use it as origin. Write $x,z$ for two shell radii,
$t$ for their angular cosine, $Q=x^2+z^2-2xzt$, and $s$ for their
mutual edge indicator.

The remaining test excludes $m=35$ using the shell edge count.
Use $v(x)=(1,h,h^2)^{\mathsf T}$ with $h=(x-1)/0.11$,
$D(x)=v(x)^{\mathsf T}u$ and
$K(x,z,t)=\sum_{k=0}^9P_k(t)v(x)^{\mathsf T}M_kv(z)$.
Put
\[
 B(x)=\frac{W(x^2)+12(x^{-7}-x^{-13})D(x)-K(x,x,1)/2}{10}.
\]
The same verifier checks the rational data in
\texttt{local/complex\_shell.json}, with $M_k$ positive definite and
$w'\ge0$, for the strict inequality
\begin{align*}
 &W(Q)+12(Q^{-4}-Q^{-7})\{(x-zt)D(x)+(z-xt)D(z)\}\\
 &\qquad+B(x)+B(z)+w'(s-24/55)-K(x,z,t)>-\Theta/55.
\end{align*}
It uses $0.89\le x,z\le1.11$, $-1\le t\le1$, and $Q\ge0.76$
for $s=1$, $Q\ge1.57^2$ for $s=0$. Clear $(xz)^{13}Q^7$
and apply the tensor Bernstein test of \Cref{exceptioncheck} separately to both
angular halves in each case.

Summing over the $55$ shell pairs counts each spoke once. The derivative
terms cancel by stationarity with velocities $D(x)$ along the outward
rays and the centre fixed. The kernel and its diagonal corrections give
a nonpositive total by the addition theorem. Hence
$\E+w'(m-35)>-\Theta$, forcing $m=36$ by the census.
\end{proof}
Identifying the graph does not control every realization. To apply
\Cref{edgecomparison}, it remains to bound the aligned pair
displacements. No symmetry was assumed in either census.

\subsection{Reinsertion and ordered projections}\label{surgery}

Write $P(r)=-W(r^2)$ and call a sum of $P$ the binding.
\begin{theorem}
In any global minimum of either size, the binding across every nontrivial
cut exceeds three. The binding of all pairs incident to a specified
two-element set, counting the internal pair once, exceeds six.
The graphs joining pairs strictly below $1.51$ and $1.96$ are respectively
$2$- and $3$-vertex-connected. The diameter is strictly below $4.2$.
\end{theorem}
\begin{proof}
Let $B_{12}=37.967599$, $B_{13}=44.326$, lower bounds on the optimal
binding by the trials. The reinsertion proof of \Cref{lem:reinsertion}
applies with either size $n$. Indeed the separation in
\Cref{clearance} exceeds $4/5$ and for $k=1,2$ we have
$B_n-3k>C(n-k)$ with $C$ as in that proof. This gives both incident
bounds. For the other cuts use the subcluster binding bound
$M(s)=\min\{\binom s2,0.416\binom s2+1.357s\}$ of \Cref{lem:floor}.
For $2\le s\le n-2$, $M(s)+M(n-s)+3<B_n$, proving the cut claim.
For $(b,R)=(1,1.51),(2,1.96)$ suppose removing $b$ vertices leaves
two nonempty parts of sizes $a\le c$ without a crossing edge at $R$.
For $a\le2$ except $(n,a,b)=(13,2,1)$, the binding lost by deleting the smaller part is at most
$\binom a2+ab+acP(R)<3a$. Otherwise the total binding is at most
\[
 M(a+b)+M(c+b)+\tfrac1{40}\binom b2+acP(R)<B_n,
\]
since $P(r)>-1/40$ for $r>0.89$. The finite comparisons use
$a+b+c=n$ and are checked by \texttt{exact/surgery.py}.
This proves the connectivity claims since one can always enlarge
a smaller separating set while keeping both parts nonempty.

For the diameter suppose it is at least $4.2$. Order the projections
onto a diametral line and rescale just these projections to $[0,4.2]$.
Their gaps are at most one by the projection argument, and rescaling
can only decrease each difference.
Use the row and interval bounds of \Cref{lem:projection} with
$d=0.89$, justified by \Cref{clearance}, and binding target
$B_n$. Only the two single-endpoint tests, the whole interval
test and all splits are needed for this diameter bound.
There is no lower bound on the mean in this application.

Start with fixed endpoints and propagate order and the gap bounds.
Bisect a widest interval at the midpoint rounded down to a multiple of
$10^{-4}$, retaining both closed children and propagating the new
bound. The verifier rounds $p$ upward to millionths using integers.
All boxes are excluded, with $2681$ and $7537$ visited respectively.
\end{proof}

\clearpage
\section{Recovering positions from short distances}\label{app:geometry}
The cutoffs used below specify intervals for distances. Two issues
arise when recovering positions. A graph may have more than one
realization, and independently chosen distances may have no common
realization at all. We first give a quantitative return to the
two-pentagon configuration, then examine cuts, faces and signs.

\subsection{Realizing the twelve-atom graph}\label{realize}
The graph in \Cref{complex} supplies labels for the angular
multipliers. This permits simultaneous control of the radii and all
inner products. The argument works on a wider interval than was
needed to identify the graph.

\begin{lemma}\label{strain}
Label a twelve-atom configuration as in \Cref{fivefold}.
Suppose its $36$ prescribed short pairs have lengths in $[0.89,1.12]$
and the other $30$ lengths are at least $1.46$. Place atom zero at the
origin and write $r_i n_i$ for the other atoms with $|n_i|=1$.
Let $t_{ij}=n_i\cdot n_j$, and let $r_i^0,t_{ij}^0$ denote the
corresponding data of the rational-parameter trial of
\Cref{basins}. If $\E\le-37.967599$, then
\[
  \sum_i (r_i-r_i^0)^2+
  \sum_{i<j}(t_{ij}-t_{ij}^0)^2 < 0.0022 .
\]
The sums use the eleven shell indices. No stationarity is needed.
\end{lemma}

\begin{proof}
Use rational approximants $a_i,c_{ij}$ to $r_i^0,t_{ij}^0$ within
$10^{-8}$ each. Write $d_i=r_i-a_i$. The witness
\texttt{local/realize.json} gives four positive definite matrices,
one for each Legendre degree from one to four. Divide all entries
by $10^{10}$. In degree one write the matrix in blocks of size eleven
as $\left(\begin{smallmatrix} A_1 & B^{\mathsf T}\\ B & D
\end{smallmatrix}\right)$. Denote the remaining three by $A_k$.
Use
\[
 K_{ij}(t)=\sum_{k=1}^4(A_k)_{ij}P_k(t)+
   t(B_{ij}d_i+B_{ji}d_j+D_{ij}d_i d_j).
\]
By the addition theorem, $\sum_{i,j}K_{ij}(t_{ij})\ge0$, using at
degree one the two rows per shell atom with amplitudes $1$ and $d_i$.

For $i<j$ define
\[
 Q=x^2+z^2-2xzt,\qquad
 F_{ij}(x,z,t)=W(Q)+\tfrac1{10}(W(x^2)+W(z^2))-K_{ij}(t)
\]
with $d_i=x-a_i$, $d_j=z-a_j$. At $(a_i,a_j,c_{ij})$ let $C_{ij}$
be the value of $F_{ij}$ less $10^{-7}$, and $L_{ij},L_{ji}$ its
partial derivatives in $x,z$ respectively.

The remaining data are symmetric $2\times2$ matrices $V_{ij}$.
With $E_{ij}d=(d_i,d_j)^{\mathsf T}$ the check gives
\[
  -\tfrac12\operatorname{diag}(D_{1,1},\dots,D_{11,11})
  -\sum_{i<j} E_{ij}^{\mathsf T}V_{ij} E_{ij}\succ0
\]
and for each pair
\begin{align*}
 F_{ij}(x,z,t)+(E_{ij}d)^{\mathsf T}V_{ij}(E_{ij}d)
 &> C_{ij}+L_{ij}d_i+L_{ji}d_j\\
 &\qquad+0.01\{d_i^2+d_j^2+(t-c_{ij})^2\}.
\end{align*}
Summing at the actual radii and cosines counts every spoke once.
Use the diagonal of $K$ to bound its off-diagonal sum, then the
matrix inequality to drop the remaining quadratic form. Since
$|d_i|<1$, the constant left after charging linear errors is at least
\[
 \sum_{i<j}C_{ij}-\tfrac12\sum_{k=1}^4\operatorname{tr} A_k
 -\sum_i\left|\sum_{j\ne i} L_{ij}-B_{ii}\right|>-37.96762 .
\]
Consequently $10\sum_i d_i^2+\sum_{i<j}(t_{ij}-c_{ij})^2<0.0021$.
Changing to the exact reference changes the unweighted norm by at
most $\sqrt{66}\,10^{-8}$, proving the lemma.

\textbf{Exact checks.}
The verifier \texttt{local/realize.py} takes midpoints of the radial
bounds of \texttt{local/basin.py}, checking widths at most $10^{-9}$.
It divides each trial scalar product by $a_i a_j$ and rounds its
enclosure midpoint to mesh $10^{-10}$. The division and rounding
are checked within $10^{-9}$ of the quotient. Since $0.9<a_i<1$,
these bounds imply the claimed precision.

Positive definiteness uses rational elimination. In zero-based shell
indices, represent a pair by its two rings (including the singleton
pole) and minimum index difference modulo five for two nonsingleton
rings. The nine matrices $V$ are in lexicographic order of the least
representative pairs. The verifier checks all orbit substitutions
including the mixed coefficients. It covers $0.89\le x,z\le1.12$,
$-1\le t\le1$ by the tensor Bernstein test of \Cref{exceptioncheck} after clearing
$(xz)^{12}Q^7$. Require $Q\in[0.89^2,1.12^2]$ for short pairs and
$Q\ge1.46^2$ otherwise. On each box use the maximum of $Q$ at corners
and the lower bound $2xz(1-t)$ evaluated with lower radii and upper
cosine to reject impossible intervals.
\end{proof}

\begin{theorem}\label{gapreturn}
Under the pair conditions of \Cref{strain}, the twelve-atom
energy is at least $\E(Z_{12})$, with equality only on its orbit.
In particular, any stationary rival of energy at most $\E(Z_{12})$
must have a pair with length in $(1.11,1.57)$.
\end{theorem}
\begin{proof}
It suffices to treat energies at most $\E(Z_{12})<-37.967599$.
Let $X,Y$ have as rows the eleven unit directions of the trial and
the competitor respectively. Apply an orthogonal motion to the competitor
so that $C=X^{\mathsf T}Y$ is symmetric positive semidefinite. Indeed
if initially $X^{\mathsf T}Y=U\Sigma V^{\mathsf T}$ take $YVU^{\mathsf T}$
as the new matrix. Reflections preserve the energy.

Write $A=X^{\mathsf T}X$, $B=Y^{\mathsf T}Y$. By summing the pentagons
of \Cref{basins}, $A$ has diagonal entries $p,p,11-2p$ and
zero off the diagonal, with
\[
 p=\tfrac52\left(\frac{r^2}{r^2+a^2}+\frac{s^2}{s^2+b^2}\right).
\]
The displayed trial parameters give $3<p<4.5$, hence $A\succeq 2I$.
The key point is to recover positions from all cosines simultaneously.
For $D=X-Y$, expansion of traces gives
\[
 \|XX^{\mathsf T}-YY^{\mathsf T}\|_F^2
 =\tfrac12\operatorname{tr}\!\left(D^{\mathsf T}D(A+B+2C)\right)
  +\tfrac12\|A-B\|_F^2\ge\|D\|_F^2 .
\]
Here $\|\cdot\|_F^2$ sums squared entries and the left side counts
each squared cosine error twice. Restoring radii, the squared displacement
of row $i$ is exactly
$(r_i-r_i^0)^2+r_i r_i^0\|D_i\|^2$. The centre has not moved.
Since $r_i^0<1$, the total is below $2(1.12)(0.0022)<0.12^2$.
The local comparison in \Cref{basins} now gives the first
assertion, including equality. Here $Z_{12}$ denotes the unique
local minimizer there. For the second, \Cref{complex} supplies
the labelling in the absence of an intermediate pair, and
\Cref{clearance} gives the lower endpoint.
\end{proof}

\subsection{Conditioning on the first bond}\label{vertex}
\begin{theorem}
Every global LJ13 minimizer has a vertex with at least seven neighbours
strictly closer than $1.21$.
\end{theorem}
\begin{proof}
By \Cref{clearance,surgery} all distances are in
$(0.89,4.2)$. In the notation of \Cref{bond} take
$s(x)=\mathbf1_{\sqrt{x}<1.21}$, and write $d_i$ for the degree
of atom $i$ with this convention. For any nonnegative $h$ we have
\[
 \mathbb E[h(x)(6-s(x)-11s(y))\mid i,j]=h(x)(6-d_i)
\]
conditional on the first two atoms of the ordered sample.
Under the hypothesis $\max_i d_i\le6$ this is nonnegative separately
for every oriented bond. Thus the first bond can carry a different
multiplier at each length.

Use the squared knots corresponding to
\[
 (0.89,1.05,1.21,1.21,1.55,1.8,2.1,2.6,4.2)
\]
and let $A(x)$ interpolate the nine coordinate vectors affinely in $x$.
The two entries for $1.21$ are the limits on the short and long branches,
respectively. At the cutoff use the latter.
Put $h(x)=w^{\mathsf T}A(x)$, $f(x)=u^{\mathsf T}A(x)/\sqrt{x}$ and
$a_k(x)=A(x)x^{-(k\bmod 2)/2}$.
The six-permutation mean of
\begin{align*}
 &W(x)-\Ico/78-\beta j(x)-B_1(f,v)-h(x)(6-s(x)-11s(y))\\
 &\qquad-\sum_{k=0}^9 a_k(x)^{\mathsf T}M_k
    \bigl(a_k(x)+11P_k(t)a_k(y)\bigr)
\end{align*}
is strictly positive for all triangles on this support.
In \texttt{exact/vertex.json} the force row gives $(u,\beta,w)$ and
the blocks give the upper triangles by rows of $M_k$, all at scale
$10^9$. The verifier \texttt{exact/vertex.py} checks $w\ge0$ entrywise
and positive leading minors for each matrix. It multiplies three times
the mean by $(xyz)^7$ and applies the Bernstein test of
\Cref{majority} on every unordered triple of the seven closed
knot intervals of positive length, including both cutoff conventions.
Taking expectations using stationarity, angular positivity and the
conditional inequality gives $\E>\Ico$, a contradiction.
\end{proof}

\subsection{Two short neighbours at every atom}\label{exposed}
\begin{theorem}
In any global minimum of either size every atom has at least two
neighbours at distances strictly below $1.349$.
\end{theorem}
\begin{proof}
Suppose an atom $p$ has at most one. By \Cref{minima}
there is one such neighbour $q$, at distance $d\le1.141$.
Write $m=n-2$, $e=(q-p)/d$, and $x_i n_i$ for the remaining
displacements from $p$, with $|n_i|=1$. Then $1.349\le x_i\le4.2$
by \Cref{surgery}. Set $t_i=e\cdot n_i$.
Use $J$ as in \Cref{clearance} and put
\[
 H_i=-12\left(\frac{J(x_i)}{x_i^2}+\frac{J(d)}{md^2}
       +(4x_i^{-8}-7x_i^{-14})(1-t_i^2)\right).
\]
By the pair Hessian of \Cref{minima}, $\sum H_i$ is half
the trace for moving $p$ alone in the plane perpendicular to $e$.
This is nonnegative. The short bond contributes just its tangential
curvature, however large the radial curvature.
Also $\sum_i[W(x_i^2)+(W(d^2)+3)/m]<0$ by reinsertion.

Keep the orientation $(p,q)$ of \Cref{clearance} throughout.
Use the same $B_{ij}$ and $G_i(p,q)$, replacing $T_{12}$ by
$-37.967599$ and using new coefficients. The verified tests are
\[
 B_{ij}>0,\qquad
 G_i(p,q)-\lambda H_i
    +\mu\left(W(x_i^2)+\frac{W(d^2)+3}{m}\right)>0,
 \qquad \lambda,\mu\ge0 .
\]
Summing yields $\E$ strictly above the trial threshold, a contradiction.

The records in \texttt{exact/exposed.json} use the coefficient order
and scale of \Cref{clearance}, appending $\lambda,\mu$.
Use the scalar knots
\[
 1.349,1.4,1.45,1.5,1.58,1.65,1.73,1.85,1.95,2.1,2.25,2.4,2.7,3
\]
and vector knots $1.349,1.45,1.58,1.73,1.95,2.4,3$.
The verifier \texttt{exact/exposed.py} reuses the bulk test with floor
$0.89$. In the second test take $x=x_i$, $z=r_{qi}$,
$t_i=(x^2+d^2-z^2)/(2xd)$ and clear $x^{16}z^{14}d^{14}$.
Check the Bernstein coefficients as before, covering every knot
interval through $4.2$ for $x$, $0.89\le z\le4.2$,
$0.89\le d\le1.141$ and $|x-z|\le d$.
\end{proof}

\subsection{Two intermediate pairs for thirteen atoms}\label{windows}
\begin{theorem}
Let $X$ be stationary, $\E(X)\le\Ico$, with thirteen atoms and
not congruent to $X_*$. For each of the following rows at least two
different pairs have length in the open interval $(L,H)$.
\[
\begin{array}{ccc}
L&H&t\\\hline
1.03&1.58&1.322\\
1.04&1.62&1.305\\
1.05&1.66&1.29\\
1.06&1.69&1.281
\end{array}
\]
The two pairs need not have different lengths and may depend on the row.
\end{theorem}
\begin{proof}
Suppose at most one pair is exceptional, with length strictly between
$L$ and $H$. Join pairs at distance strictly below $t$.
All the rows satisfy
\[
 0<L\le1.11,\quad 1.25\le t\le1.349,\quad H\ge1.57,
 \quad t^2/4+L^2/3\le0.89^2,
\]
\[
 3L^2+t^2\le2H^2,\qquad 4L^2<t^2+H^2 .
\]
In the variance argument of \Cref{complex} an exceptional edge
can increase the bound $7L^2/12$ by at most $(t^2-L^2)/4$,
since the two probability weights have product at most $1/4$.
Thus the cliques still embed. In a chordless four-cycle, if all
diagonals are at least $H$ then the sum of the four squared sides is
strictly below $3L^2+t^2$. If a diagonal is exceptional, the sides
are at most $L$ and the squared diagonals sum to at least $t^2+H^2$.
Both possibilities violate the quadrilateral inequality.

It remains to count edges. For the constants $a,b,c,w,k$ of the
twelve-atom test in \Cref{complex}, let
$D(r)=aW(r^2)+bJ(r)-c-w\operatorname{sinc}(kr)$. The same univariate method gives
$D>-1$ up to $1.25$, $D>-0.9$ from $1.25$ through $1.57$,
and $D>0$ thereafter. Thus every edge pays at most one unit and
there is at most one nonedge requiring $0.9$ units. Summation gives
$m>78c-13w/2-a\Ico-0.9>39$. A universal vertex is excluded by
\Cref{main}. Repeating the exact census of \Cref{complex}
with $m\ge40$ and maximum degree eleven leaves no graph.
The inequalities and the census are checked by
\texttt{exact/intermediate.py}.
\end{proof}

\subsection{Triangles sharing short bonds}\label{fans}
\begin{theorem}
In any global minimizer join pairs of length strictly below $1.349$.
The number $T$ of triangles is at least $25$ for twelve atoms and
$38$ for thirteen. In both cases some edge has at least three
common neighbours.
\end{theorem}
\begin{proof}
Write $N=\binom n2$ and let $q$ be $24$ or $37$ respectively. Use
the residual in \Cref{majority}, changing the squared knot list
to the squares of
\[
 (0.89,1,1.16,1.349,1.55,1.8,2.1,2.5,4.2).
\]
All eight intervals now participate. This is the entire support by
\Cref{clearance,surgery}. Replace $s(x)-1/2$ in
the term multiplied by $-\lambda$ by
\[
 (n-2)s(x)s(y)s(z)-3q/N.
\]
The six-permutation mean is strictly positive on every triangle in this
domain by \texttt{exact/fans.py}. The upper triangular entries and
force vectors in \texttt{exact/fans.json} use the format of
\Cref{majority} with nine radial coordinates. The check uses
the same clearing factor and Bernstein procedure, treating the two
closed branches at $1.349$ separately. Since $\lambda<0$ and the new
expression has expectation $3(T-q)/N$, the energy bound forces
$T>q$.

To recover an individual edge let $d_i$ be the degrees, $m$ the edge
count, $c_e$ the number of common neighbours of the endpoints of
$e=ij$, and $w_e=d_i+d_j$. Suppose $c_e\le2$ for all edges. Since
$w_e\le n+c_e$,
\[
 \sum_e(2-c_e)w_e\le 2nm-3nT+6T-\sum_e c_e^2.
\]
In a triangle the sum of its vertex degrees is at most $n$ plus the
sum of its three common-neighbour counts. Indeed a vertex adjacent to
$k$ triangle vertices contributes $k\le 1+\binom{k}{2}$, even when
it belongs to the triangle. Thus
$\sum_e c_e w_e\le2nT+2\sum_e c_e^2$. Adding and using
$\sum_e c_e^2\le6T$ gives
\[
 8m^2/n\le 2\sum_i d_i^2\le 2nm+(12-n)T\le2nm.
\]
This would give $T\le2m/3\le n^2/6$, impossible at both sizes.
\end{proof}

\textbf{Closing triangles along edges.}
\begin{corollary}
In every thirteen-atom global minimizer, there are at least three
linearly independent selections of short triangles in which every
edge occurs an even number of times. Independence is over
$\mathbb F_2$, with selections added by symmetric difference.
\end{corollary}
\begin{proof}
Use a second certificate of the same form as in \Cref{fans},
this time replacing the count expression by
\[
 11s(x)s(y)s(z)-s(x)-s(y)-s(z)+30/78.
\]
The strict positivity test in \texttt{exact/cycles.py} with
\texttt{exact/cycles.json} and $\lambda<0$ implies
$3(T-m+10)/78>0$, so $T\ge m-9$.
The short graph is connected by \Cref{minima}. Its binary
vertex-edge incidence matrix has rank twelve. Indeed the rows sum
to zero and a spanning tree supplies twelve independent columns
by stripping leaves.

Map each triangle to the sum of its three edges over $\mathbb F_2$.
The image lies in the kernel of the incidence matrix and hence has
dimension at most $m-12$. The kernel of the triangle map therefore
has dimension at least $T-m+12\ge3$.
\end{proof}
The conclusion concerns the two-dimensional complex with all short
triangles and no higher cells. A tetrahedron boundary counts as a
cycle. There is no assertion of three disjoint surfaces or of three
cavities in space.

\subsection{Two intermediate pairs for twelve atoms}\label{assignment}
\begin{theorem}
Every stationary twelve-atom configuration with $\E\le\E(Z_{12})$
has at least two distinct pairs with
lengths in $(1.05,1.66)$.
\end{theorem}

\begin{proof}
For $Z_{12}$ itself the five pole-to-lower-ring lengths are in the
window. At the reference trial $1.62<\sqrt{(h-b)^2+s^2}<1.64$,
and each changes by less than $2\cdot10^{-9}$ by \Cref{basins}.
We may therefore suppose the configuration is outside its orbit.
Put $L=1.05$, $H=1.66$, $t_0=1.30$ and $U(r)=-W(r^2)$.
Suppose at most one pair is exceptional, with length strictly between
$L$ and $H$. Join pairs of length strictly below $t_0$. With at most
$34$ edges one would have
\[
 -\E\le 34+31U(H)+U(t_0)<37.967599 .
\]
The graph conditions in \Cref{complex} hold. Indeed the
variance proof with an exceptional edge uses
$t_0^2/4+L^2/3<0.89^2$ as in \Cref{windows}.
The two four-cycle tests are $3L^2+t_0^2<2H^2$ and
$4L^2<t_0^2+H^2$. The census gives $35$ or $36$ edges, in either
case with a universal vertex.

\textbf{Counting at the universal vertex.}
There cannot be at most $25$ pairs shorter than $H$ among its
eleven neighbours. To verify this apply the last shell test of
\Cref{complex}, now with radii $x,z\in[0.89,1.30]$.
Map this interval affinely onto $[-1,1]$ in the radial basis,
take $s=\mathbf1_{Q<H^2}$ and replace $24$ by $25$ in the penalty.
The data in \texttt{local/assignment.json} satisfy the strict
inequality of that test, checked by \texttt{local/assignment.py}.
For $s=1$ the verifier uses $Q\ge0.76$. For $s=0$ substitute
\[
  t=-1+u\frac{(x+z)^2-H^2}{2xz},\qquad 0\le u\le1
\]
for the angular cosine. This covers the full range $Q\ge H^2$
since $|x-z|<H<x+z$. In the polynomial already cleared as in
\Cref{complex}, multiply by $(2xz)^d$ for angular degree $d$
and clear positive scalar denominators before the Bernstein test.
The sum, using stationarity, forces more than $25$ such pairs.

Thus the graph has $36$ edges and the exceptional pair is a nonedge
of length $e\in[t_0,H)$. The graph is the labelled trial graph,
so $e\ge1.46$ would suffice by \Cref{gapreturn}. We exclude
$e<1.46$ by charging the energy forced by an affine dependence.

Add the exceptional pair. There is still no induced four-cycle, since
$3L^2+1.46^2<2H^2$. The new graph has $37$ edges. Its cliques cannot
embed as in \Cref{complex}, by the same census. Consequently
there are two disjoint cliques of total size at most five carrying
probability weights $\lambda,\mu$ with the same barycentre. The
exceptional pair is internal to one of them, since the original
complex embedded. Neither support can be a singleton, since the
mean squared cross distance would be at most
$3L^2/8+(1.46^2-L^2)/4<0.89^2$. Thus the supports have sizes
at most two and three respectively, padding with zero weights as needed.

Write $a=\sum\lambda_i^2$, $b=\sum\mu_j^2$,
$\sigma=(a-1/2)+(b-1/3)\ge0$. If $\alpha,\beta$ are the two
weights on the exceptional edge, put
\[
 K=(e^2-L^2)(1/4-\alpha\beta)
   +\sum_{ij}\nu_i\nu_j(L^2-r_{ij}^2),
\]
where the sum uses each other internal edge once with the weights
$\nu$ of its own clique. Both terms are nonnegative. For $E\ge e$ set
$S=E^2/4+L^2/3$, $h=S^{-3}-1$. The variance identity gives
\[
 \sum_{ij}\lambda_i\mu_j r_{ij}^2\le S-L^2\sigma/2-K
\]
on the cross pairs. Define the loss on an original edge by
$1-U(r)=(r^{-6}-1)^2$. Write $P$ for the sum of these losses over
the $36$ original edges. For $E=1.45$ or $1.46$ we have $3S^{-4}>4.5$.
Use the tangent to $q^{-3}-1$ at $S$ and Cauchy--Schwarz on the
positive parts of $r^{-6}-1$, which vanish on all nonedges. Since
$\sqrt{6ab}\le (2a+3b)/2\le1+1.5\sigma$, the contribution from
original edges between the two supports alone is at least
\[
  6\left(\frac{h+4.5(0.55\sigma+K)}{1+1.5\sigma}\right)^2 .
\]

Use $(e_0,E)=(1.30,1.45)$ or $(1.45,1.46)$ with $e_0\le e\le E$.
Direct rational substitution in both cases gives
\[
 P\le36+29U(H)+U(e_0)-37.967599 <6h^2+0.14,
 \qquad 0.369<h<0.404 .
\]
For $\sigma\ge0.02$ the lower bound with $K=0$ increases with
$\sigma$ and already exceeds $6h^2+0.14$ at $0.02$.
For $\sigma<0.02$ it gives at least $6h^2+19K$, by expanding
the square and using $12h\cdot4.5/1.03>19$.

Every triple weight differs from $1/3$ by at most
$\sqrt{2\sigma/3}<0.116$, since the three deviations sum to zero.
Thus the triple really has three vertices. If the exceptional edge
belongs to the triple, its weight product is less than $0.45^2$,
so $19K>0.14$. Otherwise all three triple edges are original.
Each product $\mu_i\mu_j$ exceeds $0.06$, since
$\mu_i+\mu_j>0.55$ and $(\mu_i-\mu_j)^2\le2\sigma<0.04$.
The derivative $W'(q)$ is at most $1.04$ for $0<q\le L^2$,
by checking the upper endpoint and monotonicity. Hence the losses
on these three further edges are at least
\[
  3(1-U(L))-1.04\sum_{ij}(L^2-r_{ij}^2)
  \ge 3(1-U(L))-19K.
\]
Adding this to the cross contribution gives
$P\ge6h^2+3(1-U(L))>6h^2+0.14$, the final contradiction.
\end{proof}

\subsection{Rotating a component about a cut vertex}\label{hinge}
\begin{theorem}
In any global minimum of either size, the graph of distances strictly
below $1.349$ is $2$-vertex-connected.
\end{theorem}
\begin{proof}
Write $L=0.89$, $R=1.349$, $D=4.2$.
The graph is connected by \Cref{minima}.
Suppose deleting an atom $o$ leaves a partition $A,B$ without
crossing edges. Set $a=|A|\le b=|B|$, $a+b=n-1$.
By \Cref{exposed}, $a\ge2$ and if $a=2$ both atoms of $A$
are joined to each other and to $o$. By \Cref{clearance,surgery} all distances belong to $[L,D]$.

Use labels $A,B,O$, the last for $o$ alone, with multiplicities
$m=(a,b,1)$. Take pair types $AA,BB,AO,BO,AB$ in that order,
with counts $N=(\binom a2,\binom b2,a,b,ab)$. The record for
$(n,a)$ in \texttt{exact/hinge.json} specifies five constants
$\alpha_{ij}$ and two multipliers $\beta,\lambda$, all divided
by $10^8$. Each further row gives a frequency $k$ divided by ten
and a real triple $v$ divided by $10^8$.
Set
\[
 U_{ij}(r)=W(r^2)-\beta J(r)-\alpha_{ij}
           -\sum_{(k,v)}v_i v_j \operatorname{sinc}(kr).
\]
By Fourier positivity applied with the corresponding weight at
each atom, and by the virial identity, the binding convention of
\Cref{surgery} gives
\[
 \E\ge N\cdot\alpha-\tfrac12\sum_{(k,v)}\sum_i m_i v_i^2
             +\sum_{\rm pairs}U_{ij}(r).
\]
The first two terms together strictly exceed $-B_n$ in all nine
cases. For $a\ge3$ each $U_{ij}$ is positive throughout the allowed
range, where $r\ge R$ for $AB$.
For $a=2$ this holds for $AA,BB,AO$, with $r\le R$ for $AA,AO$.

For the two remaining terms when $a=2$, put $o$ at the origin and
rotate all of $A$ about each coordinate axis. Write $u\in A$, $w\in B$,
$x=|u|^2$, $y=|w|^2$, $z=|u-w|^2$, $s=x+y-z$. Only cross pairs change.
Their summed second derivatives over the three rotations are
\[
 H(x,y,z)=2W'(z)s+W''(z)(4xy-s^2).
\]
Indeed the derivatives of $z$ are the components of $-2u\times w$,
and the sum of its second derivatives is $4u\cdot w$.
Thus $\sum_{A\times B}H\ge0$ at the minimum.
The verified inequality with $\lambda\ge0$ is
\[
 U_{AB}(\sqrt z)+\tfrac12 U_{BO}(\sqrt y)>\lambda H(x,y,z).
\]
Every $BO$ pair is counted exactly once on summation. This proves
$\E>-B_n$, contradicting the trial.

\textbf{Verification.}
The program \texttt{exact/hinge.py} bounds $r^{12}U_{ij}(r)$ below
by a polynomial in $r^2$, using the sinc expansion through index
$58$ for positive weight products and $57$ for negative ones.
The omitted terms alternate and decrease since $kr\le6.6D$.
Convert to Bernstein coefficients, rounding down to multiples
of $10^{-14}$ initially and after every subdivision average.
Divide the lower bound by the endpoint of $r^{12}$ giving
the smaller quotient.

For the coupled test bisect the wider of the squared intervals
for $y,z$. The possible range of $x$ is
$[\max(L^2,(\sqrt y-\sqrt z)^2),R^2]$, possibly empty.
Since $W''(z)<0$, $H$ is convex in $x$, so only the endpoints matter.
For a constant endpoint use interval arithmetic on $s$ and
$4xy-s^2\ge0$. Both $W'$ and $-W''$ are positive decreasing on
$[R^2,D^2]$. At the variable endpoint the area factor
$4xy-s^2$ vanishes and $s=2\sqrt y(\sqrt y-\sqrt z)$,
where the signed difference lies in $[-R,-L]\cup[L,R]$.
Use integer square roots rounded outwards at scale $10^{10}$
and include every possible endpoint.
\end{proof}

\subsection{Four neighbours of a marked bond}\label{link}
\begin{theorem}
Every global LJ13 minimizer has a pair of distance strictly below
$1.2$ and four other atoms each strictly within $1.55$ of both endpoints
and strictly within $1.349$ of at least one endpoint.
\end{theorem}
\begin{proof}
Use the ordered sample of \Cref{bond} with squared distances
$x,y,z$. For a marked bond $ij$ of squared length $x$, let $c_{ij}$
count the other atoms satisfying these two restrictions. Set
$s(y,z)=\mathbf1_{\max(y,z)<1.55^2,\ \min(y,z)<1.349^2}$.
For any nonnegative $h$ vanishing on $x\ge1.2^2$,
\[
 \mathbb E\left[h(x)(3-11s(y,z))\mid i,j\right]
   =h(x)(3-c_{ij}).
\]
In the absence of the stated pair this is nonnegative by integrality.

Use the residual of \Cref{majority}, replacing
$\lambda(s(x)-1/2)$ by $h(x)(3-11s(y,z))$ and interpolating
in squared distance at the squares of the knots
\[
 (0.89,1,1.2,1.35,1.55,1.8,2.1,2.6,4.2).
\]
These cover the support by \Cref{clearance,surgery}.
Use \texttt{exact/link.json} at scale $10^9$ with the same matrix
format as in \Cref{majority}. After $u,\beta$ the two remaining
force-row entries give the nonnegative values of $h$ at the first two
knots. Use zero at all subsequent knots.

The verifier \texttt{exact/link.py} checks strict positivity of the
six-permutation mean on all triangles. It follows the Bernstein test
of \Cref{majority} on the unordered triples of closed knot
intervals. First use the knot $1.35$ in place of $1.349$.
Whenever this changes a nonzero term, exactly one side is below
$1.2$ and the other lengths in increasing order belong to
$[1.349,1.35]$ and $[1.349,1.55]$ respectively. Cover this region
again with the indicator zero, subdividing at $1.35$. Both one-sided
expressions are tested at each discontinuity.
To handle flat triangles the verifier can also add a positive
multiple of
\[
 x^2+y^2+z^2-2xy-2yz-2zx,
\]
which is nonpositive on squared side triples by Heron's formula.
It forms lower Bernstein coefficients of both polynomials at common
multidegree, each with its own positive scaling. For a proposed shift
it rounds down the coefficients of one tensor after division by
a power of two and tests the sum using integers. The shift proposal
is immaterial to validity. All additions stay within the signed
64-bit range. Taking expectations as before would give $\E>\Ico$,
a contradiction.
\end{proof}

\subsection{Nested graphs force a solid tetrahedron}\label{nerve}
\begin{theorem}
Every global LJ13 minimizer contains four affinely independent atoms
whose six pair distances are all strictly below $1.349$.
\end{theorem}
We first remove a possible obstruction to using the triangles as actual
simplices. A flat four-clique admits a diagonal deletion whose cost can
be charged to a single right or obtuse triangle. We will count all such
triangles, without needing to identify the diagonals in advance.

\begin{lemma}
For points in $\R^3$ separated by more than $0.89$, join pairs
strictly closer than $r\le1.349$. Suppose every four-clique is flat.
One can remove one diagonal per four-clique so that each deleted edge
has length at least $0.89\sqrt2$ and belongs to exactly two original
triangles, one right or obtuse opposite the edge. The remaining graph
is four-clique-free, and its edges and triangles form a linearly
embedded simplicial complex.
\end{lemma}
\begin{proof}
Every short triangle has all angles strictly between $36^\circ$ and
$108^\circ$. Indeed in the cosine law the cosine decreases with the
opposite side, and with one incident length fixed the other gives a
function of the form $au+b/u$, $a>0$. Its maximum is at an endpoint.
Putting $L=0.89$, $U=1.349$, the upper bound is
$\max(1-L^2/(2U^2),U/(2L))<\cos36^\circ$. For opposite side $U$
the cosine increases with either incident side and is bounded below
by $1-U^2/(2L^2)>\cos108^\circ$.

Thus a flat four-clique is a convex quadrilateral. An interior point
would see a gap of at least $120^\circ$ and at most $180^\circ$.
No two such quadrilaterals can share a triangle. Indeed their planes
would coincide. In the shared triangle a fourth vertex must lie inside
the angular sector of one corner, splitting its angle into two angles
above $36^\circ$. Only one corner can have angle above $72^\circ$.
Two possible fourth vertices in this sector would make an angle below
$36^\circ$ there. For this last step the fourth vertices need not be
joined, since the lower angle bound used only separation and the two
incident lengths.

Label a quadrilateral $ABCD$ in cyclic order. Put probability weights
on each diagonal with mean the intersection $O$. Call their variances
$V_{AC},V_{BD}$ and choose the labels so that $V_{AC}\ge V_{BD}$.
Delete $AC$. The mean over $Y$ on the endpoints of $BD$ of
$(A-Y)\cdot(C-Y)$ is $V_{BD}-V_{AC}\le0$. Thus at least one of the
two opposite angles is right or obtuse, giving the length bound.

If a further atom were joined to $A,C$, its mean squared distance to
$B,D$ would be at most that to $A,C$, since these means are its squared
distance to $O$ plus the respective variances. It would be joined to
$B$ or $D$, making another four-clique sharing a triangle. This proves
the common-neighbour count. In particular no selected diagonal belongs
to another four-clique, and the two lost triangles per deletion are
disjoint as sets of faces.

To prove embedding, scale $r$ to one and put $a=21/50$, $b=1-a$.
Squared separations exceed $a$. A failure gives two disjoint remaining
simplices with positive weights of sum one on each and coincident means,
by cancelling common weight. Take minimal support. It is an affine
circuit on at most five points, since a second independent dependence
would allow a sign-preserving perturbation until a coefficient vanishes.
A singleton is impossible since the other variance is at most $1/3<a$.

For supports of sizes two and three, no four of these points can be
coplanar by minimality, so there is no \emph{original} four-clique
among them. Two disjoint cross nonedges therefore exist. Each of the
two vertices misses one of the three, and if both miss only the same
one the remaining four form a clique. For two against two, if there
was an original four-clique then the crossing segments were its
diagonals, one already deleted. Otherwise there is a cross nonedge.
Pad one side with a zero weight missing both opposite vertices to
obtain two matched nonedges again.

Write the weights as $(1/2+u,1/2-u)$ and $(p,q,1-p-q)$ with the
first two positions matched. Put $s=p+q$, $z=p-q$. The mean squared
cross distance is at least $a+b(s/2+uz)$ and equals the sum of the
variances, at most
\[
 7/12-u^2-\tfrac34(s-2/3)^2-z^2/4.
\]
Since $u^2+buz+z^2/4\ge0$, completing the square in $s$ gives a
difference of lower minus upper bounds at least
$a-7/12+b/3-b^2/12=(-4+10a-a^2)/12>0$, impossible.
\end{proof}

\begin{proof}[Proof of the theorem]
Suppose all four-cliques at $1.349$ are flat. At each strict cutoff
$r\in\{1.141,1.21,1.27,1.349\}$ write $m_r,T_r,O_r$ for the original
numbers of edges, triangles and right or obtuse triangles.
Apply the lemma using \Cref{clearance}. Even after deletion
the graph contains the entire graph at $1.141$, connected by
\Cref{minima}. It has at least $30$ edges by the Fourier
test of \Cref{bond} at $1.141$, with
$(a,b,c,w)=(2.713,-0.497,-0.7625,4.889)$ and frequency $4.2$.
Indeed $78c-13w/2-a\Ico>29$.

Write $F=3T-4m+4v$ for a graph on $v$ vertices. In the embedded
graph repeatedly remove a leaf or a degree-two vertex with adjacent
neighbours. Connectivity persists, $m-2v$ starts positive and never
decreases, and $F$ increases by zero or one respectively. This cannot
end at a singleton. Each remaining link on $d$ neighbours has at most
$2d-4$ edges. For $d=2$ this follows from the stopping rule. For
$d\ge3$ intersect with a small sphere at the vertex. The link is
planar and triangle-free, so use Euler's bound, joining components
by bridges if needed. Summing gives $F\le0$ also before pruning.
Each diagonal deletion cost two units of $F$, and each can be charged
to a distinct right or obtuse triangle. Hence
\[
 3T_r-4m_r+52-2O_r\le0.
\]

Use \Cref{fans} with unchanged knots and matrices of the same
format. Put $s_r(x)=\mathbf1_{\sqrt x<r}$ and let $o$ indicate a right
or obtuse triangle. Replace $\lambda((n-2)s(x)s(y)s(z)-3q/N)$ by
\[
 \sum_r w_r\left(11(1-2o/3)s_r(x)s_r(y)s_r(z)
 -\tfrac43(s_r(x)+s_r(y)+s_r(z))+52/78\right).
\]
The parenthesis has expectation $(3T_r-4m_r+52-2O_r)/78\le0$.
All $w_r<0$, so the subtracted sum has nonnegative expectation.

The check in \texttt{exact/nerve.py} proves strict positivity of the
symmetrized residual, implying $\E>\Ico$. Data in
\texttt{exact/nerve.json} have scale $10^9$, unit last force entry and
weights in increasing cutoff order. Split intervals at every cutoff,
retaining the original affine interpolants. Check both closed sides
of jumps, using \Cref{link}. First set $o=0$ everywhere. Retest
with $o=1$ wherever relevant, discarding boxes for this second pass
only if the two smaller squared lengths must sum to more than the
largest, or the triangle is impossible. The longest side in such a
short triangle lies in a strictly higher band than either other side.
\end{proof}

\subsection{Returning to positions by an exact cut test}\label{signs}
At either size take a global minimizer. It spans three dimensions.
Indeed $\sum qW'(q)=0$ by dilation, with $q$ running over squared
pair distances. Since $W'(q)$ has the sign of $q-1$ and more than
four points cannot be equidistant in three dimensions,
$\sum W'(q)=-\sum(q-1)W'(q)<0$.
In a plane, the sum of second derivatives for moving each atom
separately in a fixed normal direction would be $4\sum W'(q)<0$.

Fix a noncollinear triangle, for instance a face from
\Cref{nerve} for thirteen or a triangle from
\Cref{fans} for twelve. The latter is noncollinear since
$2(0.89)>1.349$. Fix also the three distances of each other atom to
the triangle. Subtraction of squared distances fixes its projection
$p_i$ onto the plane, then its unsigned height $h_i$. For off-plane
atoms let $\sigma_i=\pm1$ be the height signs. Define
\[
 q_{ij}^{\pm}=|p_i-p_j|^2+(h_i\pm h_j)^2,\qquad
 D_{ij}=W(q_{ij}^+)-W(q_{ij}^-).
\]
Here $q^-$ is the same-side value. At $q^-=0$ require opposite signs
and omit the pair from the finite sum. Such equal projections and
heights occur at most twice in a collision-free realization.

\begin{lemma}
For fixed feasible distance data global minimizers must minimize
$\sum_{\sigma_i\ne\sigma_j}D_{ij}$ over admissible signs. Equivalently
every subset $S$ of the off-plane atoms whose sign flip is admissible
must satisfy
\[
 \sum_{i\in S,\ j\notin S}\sigma_i\sigma_jD_{ij}\ge0
\]
where $j$ also ranges only over off-plane atoms. If both sides are
occupied, some opposite-side pair must have $q^-=0$ or
$(q^-)^{-3}+(q^+)^{-3}\ge2$.
\end{lemma}
\begin{proof}
The energy differs from the sum by a constant. Flipping precisely
$S$ changes it by the displayed cut sum, and every competing assignment
is one flip away. If no pair forces opposite signs, flip all negative
signs. Some crossing $D_{ij}$ must be nonpositive. Factor the difference
of the two quadratic expressions in $q^{-3}$ to get the claim.
\end{proof}
Up to reflection this leaves at most $256$ or $512$ assignments per
distance array, respectively. All other distances are recovered by
the same signs. The continuous array still has to be controlled.

\textbf{Force balance before testing cuts.}
The three normal equations at the chosen face already contain a
discrete obstruction. Denote the face atoms by $a,b,c$, and write
$q_{ui}$ for the given squared distances. Form one column per
off-plane atom
\[
 b_i=h_i\big(W'(q_{ai}), W'(q_{bi}), W'(q_{ci})\big)^{\mathsf T}.
\]
\begin{theorem}
For one such array of distances, the number of labelled stationary
realizations up to rigid motion including reflection is at most
$70$ for twelve and $126$ for thirteen. More precisely, for rank $k$
of these columns the bounds are
\[
\begin{array}{c|rrrr}
 k&0&1&2&3\\ \hline
 n=12&1&70&40&24\\
 n=13&1&126&70&40
\end{array}
\]
\end{theorem}
\begin{proof}
Stationarity gives $\sum_i\sigma_i b_i=0$. A zero column requires
three unit distances, fixing the projection and unsigned height.
Thus at most two zero columns occur, and when there are two their
signs must be opposite. Zero columns allow at most two choices in
total, proving the rank-zero case up to reflection, including the
case of no off-plane atom.

For positive rank take a basis from the columns and let $V_j$ be the
span of its first $j$ vectors. Group the nonzero columns according
to $V_j\setminus V_{j-1}$, with group sizes $m_j\ge1$. Solve for
signs from $j=k$ downwards. Modulo $V_{j-1}$ the group must sum to
a fixed scalar, determined by the choices already made. Reverse
the signs of variables with negative coefficients. With all coefficients
positive the subsets assigned a plus sign form an antichain, since
strict inclusion strictly increases the sum. A random ordering of
the group has a given size-$s$ subset as a prefix with probability
$1/\binom{m_j}{s}$. These events are disjoint for an antichain, so
there are at most $B(m_j)=\binom{m_j}{\lfloor m_j/2\rfloor}$ choices.

Multiply the bounds and divide by two for simultaneous reversal.
For clarity put $P_1(t)=B(t)$ and
$P_j(t)=\max_{1\le u\le t-j+1}B(u)P_{j-1}(t-u)$ for $t\ge j$.
These maxima are nondecreasing. With $t=n-3$, taking the larger of
$P_k(t)/2$ and $P_k(t-1)$ accounts respectively for no zero column
and at least one, giving the table.
\end{proof}
Two stationary assignments can differ only on a subset whose original
signed columns sum to zero. The cut inequalities and these cancellations
must refer to the same subset.

\subsection{Two solid tetrahedra meet}\label{sharedvertex}
\begin{theorem}
In any global minimum for thirteen atoms there are two distinct
affinely independent four-cliques at strict cutoff $1.349$ with at
least one vertex in common.
\end{theorem}
Assume the contrary. Call the solid four-cliques at each cutoff
\emph{marks}. They persist as the cutoff grows, are pairwise disjoint
and number at most three. We use \Cref{nerve} with $L=.89$,
$U=1.349$, the same four cutoffs and $F=3T-4m+4v$.
Let $P$ be the sum of penalties on triangles of the cutoff graph.
A right or obtuse triangle pays two. A triangle with longest side at
least $1.258$ and middle side at least $1.11$ pays two, increased to
three for middle side at least $1.141$. The rules are disjoint since
$L^2+1.11^2>U^2$.

\begin{lemma}
At each cutoff $F-P$ is at most the number of marks. If every mark
survives the flat deletions below and the remaining links have no
crossings, then $F-P\le1$, with equality requiring three marks.
\end{lemma}

\paragraph{Flat deletions.}
Take the higher-variance diagonal $AC$ of every flat quadrilateral
$ABCD$ as in \Cref{nerve}. Its two base faces cost two units
of $F$, paid by the right or obtuse face. Any further common neighbour
$E$ of $A,C$ is short from $B$ or $D$ by the same variance comparison,
say $B$. Then $EABC$ is solid since two flats cannot share a face,
and $ED\ge U$ since otherwise $EACD$ would be a second intersecting
solid at the top cutoff. There is at most one such $E$, so in
particular no diagonal is selected twice. Writing $M$ for the
intersection and $\beta=MB/BD$ for the weight of $D$, we have
\[
 \beta\ge\sqrt{L^2-U^2/4}/U>.43,\qquad
 \max(EA^2,EC^2)\ge(1-\beta)EB^2+\beta ED^2>1.11^2.
\]
Indeed average the squared distances from $B$ to $A,C$ for the
first bound, then those from $E$ for the second. Since
$AC\ge\sqrt2 L>1.258$, each extra face pays at least two of its
cost three. For $d$ selected edges in one mark, the corresponding
$d$ base faces of the mark are distinct. At most $\min(d,4-d)$
distinct extra faces remain after removing all base faces.
Two extras require two opposite selected edges, since adjacent edges
cover only three faces. Then $EB$ too is a selected edge, so both
extras pay three by the same bound. Thus simultaneous deletions
cost at most one unpaid unit per broken mark.

\paragraph{Crossings.}
Intersect the surviving triangles incident to a vertex with a small
sphere there. Two rays cannot coincide since $2L>U$. A ray through
another arc or overlapping arcs would give an intersection of
smaller supports, excluded by the singleton and segment arguments
of \Cref{nerve}. For a proper crossing the two segments
opposite the root have coincident projections on a ray. Taking the
nearer point as a convex combination of the farther point and the
root gives a $2$ against $3$ circuit. Equal radial distances would
give crossing segments. Minimality follows by perturbing weights
until a coefficient vanishes, again impossible. Thus no four of its
five atoms are coplanar.

Scale the cutoff to one. The matching estimate of
\Cref{nerve} excludes two disjoint original cross nonedges.
At least two are needed to avoid intersecting marks, and all edges
to the root survive. Hence the missing entries form a two-edge
star. The other four atoms constitute a mark. Write the two weight
lists as $(u,1-u)$ and $(v,z,y)$ with $y=1-v-z$, and put
\[
 V=u(1-u)+(1-v^2-z^2-y^2)/2.
\]
If the mark is broken, one more cross entry is at least $2L^2/U^2$
in normalized squared distance. The three large entries contain a
matching, so their mass $t$ is, up to permutations,
$v+(1-u)z$ or $uv+(1-u)(1-v)$. The cross mean square is then
at least $17(1+t)/40$, strictly above its variance bound $V$
in either case. Thus the mark is intact.

With lower bound $a$ on normalized squared separation, write
$G=a+(1-a)t-V$ for the two missing entries of total mass $t$.
For cutoffs through $1.21$, take $a=.54$. Both the row star
$t=(1-u)(1-v)$ and the column star $t=v$ give $G>0$.
At $1.27$ take $a=.49$, still excluding the row star.
At $1.349$ take $a=.435$. In the row case $G+.13w>0$
for each $w=u(1-u),vz,zy$ and also $vy$ by symmetry.
Every support edge therefore has normalized squared length above
$.87$, and the triple pays three. All these strict quadratic tests
are by positive definite Hessian and positive unconstrained minimum,
checked in \texttt{exact/shared\_vertex.py}.

For the column star let $X$ of weight $v$ be the common endpoint
of the two missing edges, and $Y,Z$ the remaining triple vertices.
Their squared distances to the common mean are at least
$3/4,a-1/4,a-1/4$, respectively, by averaging against the pair.
The triple variance is at most $v(1-v)+(1-v)^2YZ^2/4$, so
\[
 YZ^2\ge B=\frac{4(a-1/4-av+v^2)}{(1-v)^2},\qquad
 \max(XY^2,XZ^2)\ge\frac{3}{4(1-v)^2}+\frac B4 .
\]
For the second inequality average against the conditional law on
$Y,Z$. Its variance is at least $B/4$ by the first comparison
before bounding the weight product. By a quadratic discriminant,
$B>.959$ at $1.27$ and $B>.73$ at $1.349$. Thus in actual units
the triple pays three, and in either star the mark has an edge
above $1.21$ at $1.27$ or above $1.141$ at $1.349$.

In the link of the root the star pattern gives precisely a side
of the mark's triangle crossing a spoke from the opposite corner.
This spherical triangle is convex in an open hemisphere since its
rays are independent. If two sides are crossed, the initial portions
of the corresponding spokes have alternating endpoints on its
boundary, so must cross inside, impossible since neither is a side.
Thus removing one side makes this link planar and triangle-free.
For $d\ge4$ a planar link on $d$ vertices with at most one triangle
has at most $2d-4$ edges by Euler and integrality. Join components
by bridges if needed, and observe that the triangle cannot bound
two triangular faces. A crossed link costs at most one more.
The four corners of a crossed mark thus cost at most four, offset
by one penalty of three on a surviving triple. Distinct marks
cannot charge the same triple since it contains an edge of its own
mark. None of these charges involves a lost face.

\paragraph{Pruning.}
After deleting the diagonals, repeatedly remove a vertex of degree
at most two or a tetrahedron tip (degree three with a complete
neighbourhood). With $c$ the component count, $F-4c$ never decreases
except by one at a tip. Indeed a degree-two deletion gains one in
$F$ for adjacent neighbours and four otherwise, enough for a possible
split. A leaf changes nothing and deleting an isolated vertex removes
a component. The initial graph is connected and $m-2v\ge3$ by
\Cref{nerve}. Only a tip decreases this quantity, by one,
so at most three tips keep it nonnegative. The core cannot be empty
since deleting a last isolated vertex would increase it by two to
zero. A crossing in this core
requires its whole mark to survive, since the four vertices were
among its five witnesses. As $F$ sums the quantities $e-2d+4$ over
links of $e$ edges on $d$ vertices, this gives the first assertion,
using one unit per broken mark, removed tip or surviving crossed
mark, with no overlaps.

Now suppose there are no broken marks or crossings. Write $p$ for
the surviving mark count and $x$ for the number removed as tips.
The bound is $F-P\le x-4(c-1)$ for core component count $c$.
It suffices in the connected case to save two units when $p=0$
and one when $p=1$ and $x\ge1$. We give the arguments together.

\paragraph{Edges in few triangles.}
Suppose the sum of the core link deficits $2d-4-e$ is at most one
for $p=0$ or zero for $p=1$. At most one vertex has positive
deficit. A link of zero deficit is connected, since joining
components by bridges would improve the Euler bound. A triangle-free
such link with a leaf is a three-vertex path by removing the leaf.
With one triangle a leaf is possible only for a triangle with one
pendant edge, by the same removal. In particular no edge is in zero
triangles, since both endpoint links would have an isolated vertex.

Follow the edges belonging to exactly one triangle. At an endpoint
with path link, exactly two such edges meet and their triangles
have the same third vertex, the hub. A cycle of these path vertices
fills its hub link by connectivity (also for a defective hub, since
a disconnected triangle-free link without isolated vertices loses
at least two). It makes the whole core a wheel, contrary to $m\ge2v$.
A path returning to a single defective endpoint attaches a cycle
at that endpoint alone in the extremal triangle-free hub link.
Such a link containing a cycle is 2-connected, since splitting at a
cut vertex gives strict Euler inequality. This again forces a wheel.
Indeed the defective endpoint then has a three-vertex path component
in its link, which cannot have any other component by the same
connectivity argument.

For $p=1$ the only other possibility is a path between two
pendant-link corners $v,w$ of the tetrahedron. Its hub $z$ is
also a corner, and we write $u$ for the last corner. There are
$k\ge2$ internal vertices, since $vw$ already lies in two triangles
and one internal vertex would give another tetrahedron. In the
link of $z$ the triangle $vwu$ and the path can meet additional
vertices only through $u$, by the known degrees of $v,w$ and the
internal vertices. For $q>0$ such additional vertices, equality
would require $k-2+2q$ edges on them together with $u$, impossible
by triangle-freeness there, also for $q=1$. If $q=0$, the triangle
$v w z$ is an isolated component of the link of $u$, impossible
since $u$ is not a tip. Thus every core edge lies in at least two
triangles in either case. All links are 2-connected. Indeed their
minimum degree is at least two and a cut vertex splits off two
graphs of order at least three, costing at least two in the Euler
bound without triangles or one with a single triangle.

\paragraph{The case $p=0$.}
The triangles of this core form an embedded complex by
\Cref{nerve}, since its vertices contain no original solid
clique and every flat clique lost a diagonal. The sum of excesses
of link face lengths over four is twice the total deficit, hence
zero or two. Take two copies of each triangle, one for each side.
Around each edge glue consecutive sides across each sector in
cyclic order. At a vertex the cycles of corners are exactly the
boundaries of faces in the spherical link. Split the vertex into
one per cycle. This constructs closed triangular surfaces, allowing
several copies of a vertex but always with distinct physical
neighbours at each copy since the link is 2-connected.

For a connected surface with $s$ vertices and total degree excess
$D$ over four, $6\chi=2s-D$ and $\chi\le2$. Thus $D$ is even.
If $D=2$, then $s\le7$. One degree-six vertex requires six distinct
neighbours, each of degree four. Besides the apex and the six-cycle
the remaining edges form a matching. The four remaining triangles
need at least eight rim-edge incidences with only six available.
Two degree-five vertices would be two copies of the same defective
vertex, each joined to all five other vertices. Every common
neighbour would then see a repeated physical label, impossible.

Thus $D=0$, so $s$ is a multiple of three between five and six.
The surface graph has degree four on six vertices, hence is the
octahedral graph. Its images are distinct since any two vertices
have a common neighbour. Its faces are the eight distinct triangles,
since each cyclic list of neighbours is simple. Take the sheet
through the outward link sector at a strictly exposed vertex.
It is an embedded octahedral sphere. The chosen sides face its
exterior, first at that sector and then across each glued edge,
since the two sides bound a common sector. At each of its vertices
the entire exterior sector is therefore a face of the physical link,
with no other edge entering it. By connectivity and embedding all
other vertices are inside.

The shortest opposite diagonal $AB$ has $AB^2<2r^2$ by applying
the quadrilateral identity to a four-cycle of the other edges
through two opposite pairs. Cone from $A$ to nonincident faces
$BYZ$. These cones cover the interior by taking a last exit along
a ray from $A$, using generic rays and closure for exceptional ones.
An interior atom $X$ in such a cone is short from $Y,Z$ by convexity,
and
\[
 (XA^2+XB^2)/2<r^2
\]
by checking the four corners. Hence it gives a solid clique with
$AYZ$ or $BYZ$. Indeed an interior point in a nondegenerate cone
coplanar with either of these faces lies on that face. One may
take only nondegenerate cones, since the finite union of those of
lower dimension has empty interior. This contradicts $p=0$.
The core is therefore just the octahedron. Equality $m-2v=0$
now forces exactly three tips and four degree-two deletions, each
saving at least one unit of $F$ for the latter four. This more
than compensates for the octahedron's zero deficit.

\paragraph{The case $p=1$, $x\ge1$.}
There are at most twelve core vertices. Label each outside vertex
$i$ by its set $L_i$ of neighbours in the tetrahedron. Its size
is at most two. At each corner $a$, put $I=\{i:a\in L_i\}$,
$k=|I|$ and $h=\#\{i\in I:|L_i|=2\}$. There must be at least
two distinct double labels there by 2-connectivity and the absence
of tips. The graph on $I$ has $2k-1-h$ edges by equality in the
link of $a$, hence $h\ge3$ if $k\ge3$ by triangle-free planarity.
In particular there are at least four outside vertices.

Here is the complete small census in \texttt{exact/shared\_vertex.py}.
Sort the labels and retain the least sorted list under all permutations
of the corners. The tests just stated leave $1,3,11,35,105$ lists
on four through eight outside vertices respectively. For every $I$
choose every set of $2k-1-h$ edges, discarding triangles, edges
between identical double labels (another four-clique), and any
vertex with degree below $3-|L_i|$ there, since the edge to $a$
must have two common neighbours. These choices concern disjoint
sets of eligible pairs, since each eligible pair has only one
common label element. Only disjoint-label pairs remain to be set.

Complete one outside adjacency row at a time by all subsets of its
remaining eligible pairs. Require degree at least four, at least
two common neighbours for every edge whose rows are complete,
and no triangle among neighbours of an outside vertex. For each
completed outside row of degree $d$, the target of $2d-4$ edges
on its neighbours must lie between the current count and that
count plus the number of eligible pairs still free there.
Only a row adjacent to the vertex being completed can have either
bound changed by this step. At completion these bounds coincide.
No graph survives. This proves the claimed strict savings and
finishes the lemma.

\begin{proof}[Proof of the theorem]
Use the unchanged negative weights $w_i$ and other coefficients
of \Cref{nerve}. The check in \texttt{exact/shared\_vertex.py}
gives
\[
  \sum_i(-w_i)(F_i-P_i)>.073.
\]
Indeed add $.073/78$ to the correction subtracted in that section,
repeating both the ordinary and right-or-obtuse checks. Also
retest with the other penalty $b$ by subtracting
$(11b/3)\sum_i w_i$ from that correction, summing over cutoffs
containing the triangle. Sort the three sides by symmetry and clip
the lower endpoints of the middle and largest squared sides at
$1.11^2$ and $1.258^2$ respectively. The band boundary at $1.141$
determines $b$. Both closed sides of the jumps are tested.
The ordinary, obtuse and additional passes use respectively
$9819,49,34$ nodes. Averaging the strictly positive residual gives
the displayed inequality since $\E\le\Ico$.

The lower two cutoffs allow neither broken marks nor crossings.
If $F_1-P_1=1$, all three marks are already present and none can
break or cross later, by the length conditions above. Otherwise
$F_1-P_1\le0$. If now $F_2-P_2=1$, all three are present by the
second cutoff and none can break or cross at the third. Consequently
the four values are bounded coordinatewise by one of
\[
 (1,1,1,1),\qquad (0,1,1,3),\qquad (0,0,3,3).
\]
Each gives a weighted sum strictly below $.073$, a contradiction.
\end{proof}

\subsection{Three intermediate pairs for twelve atoms}\label{exceptions}
\begin{lemma}[Ordinary axis]\label{axislemma}
Suppose all distances exceed $D=0.89$. Call lengths at most
$L=1.05$ ordinary. For $1\le\sigma\le1.01$ put
$F_\sigma(x)=(\sigma^6 x^{-3}-1)_+^2$.
Suppose the sum of $F_\sigma$ of the squared ordinary lengths
is less than $4F_\sigma(b_0)$ for some $0.85\le b_0<\sigma^2$.
Take an ordinary axis $cp$ of length $\ell$ and put $q=\ell^2$.
For two common neighbours $u,v$ with all four arms ordinary let $\theta$ be their smaller azimuthal
angle and $y$ their squared distance. Then
\[
 \sqrt y\le2R\sin(\theta/2),\qquad R^2=L^2-q/4 .
\]
Moreover the angle is acute if $\sqrt y\le L$.
\end{lemma}
\begin{proof} For any axis of squared length $q$
and four squared arms $a,b,c',d$ to two points, twice the dot
product of the two transverse vectors is
\[
 N=(a+b+c'+d)/2-q/2-y-(a-b)(c'-d)/(2q).
\]
For $y\le L^2$ we claim $N>0$, even with one of the four
arms longer than $L$. This remains true after increasing any of
the original ordinary lengths up to $L$. For this claim clip each
squared arm above $\sigma^2$ to $\sigma^2$, starting with a possible
long arm. This only decreases $N$, since the other point's two
squared arms differ by at most $L^2-D^2<q$. The sum of clipped
losses is at most the initial budget, as increasing ordinary
lengths cannot increase loss. By convexity the mean clipped squared
arm exceeds $b_0$. Consequently
\[
 N>2b_0-3L^2/2-(L^2-D^2)^2/(2L^2)>0,
\]
using monotonicity of $q/2+(L^2-D^2)^2/(2q)$ on $[D^2,L^2]$.
This proves acuteness for ordinary opposite sides.

For the axis $cp$ and neighbours $u,v$ let $h_u,h_v$ be their axial
coordinates from $c$ towards $p$, $r_u,r_v$ their transverse radii.
They stay positive in radius for all ordinary arms by the strict
triangle inequalities. Differentiate the cosine formula while
increasing $a=|cu|^2$ and keeping the other five squared lengths fixed.
This gives
\[
 2r_ur_v\,\partial_a\cos\theta
 =(\ell-h_v-(\ell-h_u)r_v\cos\theta/r_u)/\ell .
\]
Its sign is that of $N$ computed on axis $pu$ with opposite pair
$cv$, since the displayed right side equals
$|pu|^2 N/(2\ell^2 r_u^2)$ there. This is an algebraic identity
even for intermediate data with cosine outside $[-1,1]$.
Only the arm $uv$ in this latter formula might be long.
The other derivatives follow by interchange. Thus increasing all four
arms to $L$ bounds the original cosine above by $1-y/(2R^2)$,
as claimed.
\end{proof}

\begin{theorem}
Every stationary twelve-atom configuration with $\E\le\E(Z_{12})$
has at least three distinct pairs with lengths in $(1.05,1.66)$.
\end{theorem}
\begin{proof}
The trial orbit has at least five by \Cref{assignment}.
Otherwise that section reduces us to exactly two exceptional pairs,
denoted also by their lengths $e\le f$. Put
\[
 \begin{gathered}
 D=0.89,\quad L=1.05,\quad H=1.66,\quad \Theta=37.967599,\\
 F(q)=(q^{-3}-1)^2,\quad U(r)=1-F(r^2).
 \end{gathered}
\]
All lengths exceed $D$ by \Cref{clearance}. Join the $m$
ordinary pairs of length at most $L$ to obtain $G$. Their total loss
$P=\sum_{ij\in G}F(r_{ij}^2)$ satisfies
\[
 P\le B_m(e,f):=m+(64-m)U(H)+U(e)+U(f)-\Theta .
\]
Thus $m\ge34$ since $B_{33}(L,L)<0$. All finite checks below,
including the scalar margins, are replayed in
\texttt{local/exceptions.py} with \texttt{local/exceptions.json}.

\textbf{Embedding and squares.}
We use $G$ with zero, one or both exceptional pairs inserted.
For a failure of the simplex embedding of \Cref{complex},
take its minimal dependence and write $a,b$ for the sums of squared
probability weights on the two supports. The weighted mean $M$ of
squared cross distances satisfies
\[
 D^2<M\le L^2(2-a-b)/2+\sum_s(s^2-L^2)\alpha_s\beta_s ,
\]
where $s$ runs over exceptional pairs internal to the supports,
with endpoint weights $\alpha_s,\beta_s$. Each product is at most
$1/4$, as is their sum for two incident pairs. The first term is at
most $7L^2/12$, or $3L^2/8$ with a singleton. Hence embedding
holds with just one insertion of length at most $1.30$.
If $M\le S<1$, the positive-part argument in \Cref{assignment}
gives $P\ge F(S)/(ab)$, since all nonordinary pairs exceed one.

A square means an induced four-cycle. Its sum of squared sides minus
the sum of squared diagonals equals the squared norm of the difference
of the two opposite vertex sums. When both exceptions are inserted
with lengths at most $1.32$, each square must use both as sides,
since $3L^2+1.32^2<2H^2$. There is at most one. For disjoint sides
the four vertices determine it, and for incident sides two possible
fourth vertices would be at distance at most
$2\sqrt{2(1.32^2+L^2-H^2)}<D$.

\textbf{Three graph censuses.}
In each row forbid $K_5$ and any triangle with more than two common
neighbours. Impose a cap on the number of squares and require all
squares to share a diagonal. Row C also requires a shared side.
These last conditions are vacuous in the absence of squares.
\[
\begin{array}{c|cc|r}
 &\text{edge floor}&\text{square cap}&\text{graphs at order 12}\\\hline
 A&37&4&0\\
 B&35&1&161\\
 C&36&3&12
\end{array}
\]
The hereditary tests permit the minimum-degree deletion and canonical
labelling of \Cref{complex}. In place of its square prohibition,
for every old nonneighbour of the appended vertex enumerate each
nonadjacent pair among their common neighbours. These give exactly
the new squares. Intersect the respective sets of diagonals, and in
row C of sides, with those from the parent.

\textbf{The case $m=34$.}
Here $P<0.703$ and $e<1.19$ by $B_{34}$. Insert all exceptions
strictly below $1.30$. If both are inserted, there is no square since
$2L^2+1.19^2+1.30^2<2H^2$. Embedding holds too. A singleton
would give $M<D^2$, and otherwise with supports padded to sizes
two and three and $\sigma=a+b-5/6$ we have
\[
 M\le S-0.55\sigma,\qquad
 S=7L^2/12+(1.19^2+1.30^2-2L^2)/4<0.869 .
\]
The tangent to $q^{-3}-1$ at $S$ and $\sqrt{6ab}\le1+1.5\sigma$
give $P\ge6F(S)>1.6$, a contradiction.

If $f\ge1.30$, then $e<1.105$ since $B_{34}(1.105,1.30)<0$.
A square needs $f$ as diagonal and $e$ as side, since
$4L^2<1.30^2+H^2$. Thus $e^2\ge1.30^2+H^2-3L^2>1.066^2$,
so $P<0.102$. Its three ordinary squared sides have mean at least
$p=(1.30^2+H^2-1.105^2)/3>1$, forcing $P\ge3F(p)>0.113$
by convexity on $(0,L^2]$. Thus either way the square-free census
of \Cref{complex} supplies a universal vertex with radii at
most $1.30$. Among its neighbours exactly $34+2-11=25$ pairs are
shorter than $H$, impossible by \Cref{assignment}.

\textbf{Row A with $m=35$.}
Suppose $f\le1.32$. Insert both exceptions. The graph has at most
one square, so it remains to show embedding. A singleton gives
$M\le3L^2/8+(1.32^2-L^2)/2<D^2$. Otherwise, with at most one
internal exception or with both incident, $M\le1.32^2/4+L^2/3$.
For disjoint internal exceptions one lies in each support. Partition
$[L,1.32]$ at $1.22,1.28,1.30$. In each of the ten ordered interval
pairs $e\in[u,A]$, $f\in[v,B]$ we have
\[
 M\le S=\max\left\{
 A^2/4+\frac{L^4}{4L^2-B^2},
 B^2/4+\frac{L^4}{4L^2-A^2}\right\}.
\]
Indeed the variance in a triangle increases with its squared lengths
at fixed weights. Replace its lengths by $L,L,B$ or $L,L,A$ and
bound the variance by squared circumradius. In all cases the original
variance estimate and $M>D^2$ imply
\[
 ab\le ((a+b)/2)^2<
 R(A,B):=\left(1+\frac{A^2+B^2-2L^2}{4L^2}-D^2/L^2\right)^2 .
\]
Direct substitution gives $S<1$ and $F(S)>R(A,B)B_{35}(u,v)$
on all ten rectangles. The same strict test holds in the incident
or single case using $A=B=1.32$, $u=v=L$, $S=1.32^2/4+L^2/3$.
Thus embedding cannot fail. Row A excludes this graph.

\textbf{Row A with $m\ge36$ and $e<1.30$.}
If $f\le1.17$, insert both. Embedding follows from
$7L^2/12+(1.17^2-L^2)/2<D^2$, with no square.
If the exceptions meet and $f<1.30$, inserting both works by
the incident product bound and the one-square test. In all remaining
cases insert only $e$. Each square has $f$ as diagonal since
$3L^2+1.30^2<2H^2$. Suppose $f\ge1.30$ and a square exists.
Each square then has $e$ as a side, so $e$ and $f$ meet.
The two ends of $f$ have at most three common neighbours
other than the third endpoint of $e,f$. Indeed these neighbours
are joined to both ends by ordinary edges, and form a clique since
$4L^2<1.30^2+H^2$. A fourth would give a $K_5$ with one end of $f$.
Thus there are at most three squares. This same observation places
$G+e$ in row C for $m=35$, $e<1.30$ and $f>1.32$.

It remains here to count squares for disjoint exceptions with
$1.17<f<1.30$. All common neighbours of the ends of $f$ are
joined to both by ordinary edges. In cylindrical coordinates about
$f$ with origin at its midpoint, put $R^2=L^2-f^2/4<0.872^2$.
Their heights $h$ and radii $r$ satisfy
\[
 |h|\le(L^2-D^2)/(2f)<0.133,\qquad
 0.607^2<D^2-f^2/4\le r^2\le R^2-f|h|-h^2.
\]
At azimuthal separation at most $54^\circ$ their squared distance
would be at most
$0.266^2+0.265^2+4(0.872)^2\sin^2(27^\circ)<D^2$.
For a pair of distance at least $H$ the smaller azimuthal angle
$\theta$ is obtuse, and using heights $h,k$ the term
$-f(|h|+|k|)-2hk$ is nonpositive. Thus the squared distance is at
most $2R^2(1-\cos\theta)$, so $\theta>144^\circ$.
Here $\sin27^\circ<0.455$ and $\sin72^\circ<0.9511$ follow from
$\sin^2 36^\circ=(5-\sqrt5)/8$ and
$\sin^2 72^\circ=(5+\sqrt5)/8$.

There are at most six such neighbours. For six, any two consecutive
gaps sum to less than $144^\circ$ since the other four exceed
$54^\circ$ each. Only the three opposite pairs can be far.
For five, only two-step gaps can be far and their sum is $720^\circ$,
so at most four are far. For at most four neighbours the far pairs
form a triangle-free graph, again at most four. Each square requires
one far pair as the other diagonal. This finishes row A.

\textbf{Ordinary axes in rows B and C.}
If $e\ge1.30$, apply row B to $G$. Any square must use both
exceptions as diagonals since $4L^2<1.30^2+H^2$. The census
gives $m\le36$, so $P\le B_{36}(1.30,1.30)<1.388$.
The remaining row C case uses $G+e$ as above with
$P<1.017$ and $P+F(e^2)<1.081$ by $B_{35}(e,1.32)$.
In either row choose an ordinary axis $cp$ of length $\ell$
such that all edges from the two ends to their common neighbours
are ordinary. Write $q=\ell^2$.

Apply the ordinary-axis lemma with $\sigma=1$, $b_0=0.855$.
The loss there is bounded above by $P<1.388<4F(0.855)$.
Write $R^2=L^2-q/4$.

Six common neighbours are impossible. Choose six in cyclic order.
The chord bound applies to each gap, including one over $\pi$.
By concavity of sine the six consecutive lengths have mean at most
$R$. The convex decreasing loss $(r^{-6}-1)_+^2$ vanishes on
nonordinary pairs. Hence $P\ge F(q)+6F(R^2)>1.43$ by the tangent
in $q$ at $0.928^2$, checked at $D^2,L^2$. In row C, five
neighbours must admit a cycle through all five using edges of
$G+e+f$. Otherwise a cyclic gap has length at least $H>\sqrt3 R$
and angle greater than $120^\circ$. The other four lengths have
mean at most $R$, forcing
$P\ge F(q)+4F(R^2)\ge5F(4L^2/5)>1.017$.

A square among common neighbours gives four tetrahedra around the
axis. Embedding makes their azimuthal sectors disjoint in their
interiors and the angles sum to $2\pi$. Indeed in a small transverse
circle at the axis midpoint the four arcs form an embedded cycle.
In row B every angle is acute by $N>0$, impossible.

\textbf{The square with one exceptional side in row C.}
Write $x=(a+b+c'+d)/4$ for a sector's mean squared arm and
$y$ for its squared opposite side, possibly $e^2$. We have
$x>0.86$ since $4F(0.86)>1.017$. With axial heights $h,k$ now
from the midpoint and transverse radii $r,s$,
\[
 N=2x-q/2-y-2hk,\quad
 2rs=2x-q/2-h^2-k^2-(r-s)^2,\quad \cos\theta=N/(2rs).
\]
As before, $0.718<r,s<0.952$, and
$h^2+k^2\le (L^2-D^2)^2/(2q)<0.061$.
For $N\ge0$ use
\[
 \pi/2-\theta\ge\cos\theta\ge1-\frac{y+0.061}{2x-0.552}.
\]
For $N<0$, use $2rs>2x-0.67$ and
$N>2x-0.596-y$ by the same monotonicity in $q$.
The resulting lower ratio exceeds $-0.54$. Since
$\sin(1.07\cdot0.54)>0.54$ even by the cubic lower estimate,
convexity of arcsine on $[0,0.54]$ gives
\[
 \pi/2-\theta\ge1.07\,\frac{2x-0.596-y}{2x-0.67}.
\]

Both lower bounds increase with $x$ for $y\ge D^2$. Clip $x$ at one.
Half the sum of the four arm losses is at least
$2F(x)\ge J(x)=18(1-x)^2+72(1-x)^3$ by the expansion at one.
For either $(u,v,w)=(0.613,0.552,1.6)$ or $(0.596,0.67,1.712)$
we have
\[
 J(x)+F(y)+w\frac{2x-u-y}{2x-v}>
 \begin{cases}
 0.328 & D^2\le y\le L^2,\\
 0.11 & L^2\le y\le1.30^2 .
 \end{cases}
\]
To check the endpoints $(y,b)=(L^2,0.328),(1.30^2,0.11)$,
the degree-four Bernstein coefficients of
$(J(x)+F(y)-b)(2x-v)+w(2x-u-y)$ on each half of $[0.86,1]$
all exceed $0.001$. Up to $L^2$ the expression decreases in $y$
since $F'(y)<1.04<w/(2-v)$. From $L^2$ to $1.21$ it falls
by at most $w(1.21-L^2)/(1.72-v)$ since $F$ increases,
leaving more than $0.11$. On $[1.21,1.30^2]$ use concavity.

Thus half the arm losses plus the opposite loss plus
$1.6(\pi/2-\theta)$ exceeds the indicated price in each sector.
Summation counts each arm once and cancels all angular terms,
forcing $P+F(e^2)>3(0.328)+0.11>1.081$, impossible.

\textbf{Filtering the censuses.}
In row B discard any graph exhibiting the six-neighbour or
square obstruction. The $16$ survivors all have a universal vertex.
Fifteen have $35$ edges and the last is the trial graph of
\Cref{fivefold}. In row C the only square-free graph is
the trial graph. For every other graph mark every possible common
side $e$ and common diagonal $f$ of the squares. For each of these
$70$ markings, some axis avoiding $e$ both on the axis and on the
arms exhibits one of the three obstructions just proved. The
five-neighbour check tries all cyclic orders with $f$ inserted.
This leaves only the trial graph in row C.

\textbf{The common shell test.}
For row B with $m=35$ we have $e\ge1.30$ and $f>1.32$ by
the earlier exclusion using row A. Now $P<0.481<F(0.91^2)$
so the universal vertex has radii in $[0.91,1.05]$.
Among its neighbours there are $24$ ordinary pairs, the two
exceptions and $29$ remaining pairs.

Use the last strict test in \Cref{complex} with right side
$-\Theta/55$ and the new interval mapped affinely onto $[-1,1]$
in the radial basis. Use the \texttt{common} data, with matrices
in increasing degree and row-major order. Replace its penalty by
\[
 p-(24w+a+b)/55,\qquad
 p=w,a,b,0
\]
on the four classes (ordinary, $e$, $f$, remaining).
Also subtract, with $C(x)=x^{-7}-x^{-13}$ and
$V(x)=v(x)^{\mathsf T}\mathbf f$ from the stored vector
\texttt{f},
\[
 t\{C(x)V(z)+C(z)V(x)\}+\{C(x)V(x)+C(z)V(z)\}/10.
\]
These terms sum to zero by the central force dotted with
$\sum_i V(x_i)n_i$ for unit directions $n_i$. The penalties
also sum to zero. The verifier checks positive definiteness by
leading minors and the strict inequalities by the Bernstein test
of \Cref{assignment}, using $Q\ge0.76$ on the ordinary
class and the long-pair substitution with thresholds
$1.30,1.32,H$ on the others. Summation gives $\E>-\Theta$.

\textbf{Trial graph with a shorter nonedge.}
It remains to consider the trial graph, either $G$ in row B with
$m=36$ or $G+e$ in row C with $m=35$. Its shortest missing
pair $s$ is respectively $e$ or $f$. Suppose $s<1.46$. Add it
and inspect all new squares. Each needs the other exception as a
diagonal in row B or as a side in row C, since
$3L^2+1.46^2<2H^2$. The verifier tries all $30$ nonedges.
For $20$ there is neither a shared diagonal nor a shared side
other than $s$. For the other ten there is one square.
Moreover $s$ completes a $K_5$ on its ends and their three common
neighbours. Its other nine edges are ordinary under either marking.

In row B, for either allowable diagonal $f$, adding just $f$
to the trial graph gives a square with neither diagonal equal
to $s$ and with at least one of its three ordinary sides outside
the $K_5$. These finite tests use exactly the adjacency rule in
\Cref{fivefold}. Thus $f^2\ge2H^2-3L^2>1.484^2$.
If $f\le1.50$ the indicated outside side has squared length at least
$2H^2-1.50^2-2L^2>1$, incurring loss greater than $0.022$.

Inside the $K_5$ repeat the affine dependence argument of
\Cref{assignment}. The original nine ordinary edges embed,
so $s$ is internal. Singletons are excluded by the same estimate.
Partition $[1.30,1.46]$ at $1.44,1.45,1.455$. For each piece
$[s_0,E]$ put $S=E^2/4+L^2/3$, $h=S^{-3}-1$. The loss inside
the clique on ordinary edges is at least
\[
 A=6h^2+3F(L^2).
\]
Indeed use the cross loss bound from that section with the same
$K$ and $4.5$ but split at $\sigma=0.025$. At and above that
cut the bound with $K=0$ exceeds $A$ by direct substitution and
monotonicity. Below it the bound gives $6h^2+19K$
since $12h\cdot4.5/1.0375>19$. Each triple weight differs
from $1/3$ by less than $0.130$. If $s$ is in the triple,
$19K\ge19(1.30^2-L^2)(1/4-0.464^2)>3F(L^2)$.
Otherwise each triple weight product exceeds
$(0.536^2-0.05)/4>0.059$ by bounding the sum below and squared
difference above. Now $19(0.059)>1.04$ pays for the slope on
the three remaining ordinary edges exactly as before. This proves
the bound. On every piece rational substitution gives
\[
 B_{35}(L,s_0)<A,\qquad B_{36}(s_0,1.50)<A,\qquad
 B_{36}(s_0,1.484)<A+0.022 .
\]
These contradict the respective budgets, including the outside loss
when needed. Thus $s\ge1.46$. Row B now returns to the trial orbit
by \Cref{gapreturn}.

\textbf{The labelled shell test for row C.}
The $36$ prescribed edges have lengths in $[0.89,1.30]$.
All nonedges have length at least $H$ except one in $[1.46,H)$.
Use atom zero as origin and index the other atoms from zero in
the order pole, upper ring, lower ring. Let $i<j$ be shell indices
with respective roles $r,r'$ numbered $0,1,2$ in that order.
Use the following nine pair types $k$ starting at zero, reducing
ring offsets modulo five up to sign.
\[
 (01),(02),(11)_1,(11)_2,(12)_0,(12)_1,(12)_2,(22)_1,(22)_2.
\]
Take the \texttt{labelled} arrays $(M,U_0,A,C,\beta)$ divided
by $10^7$. The three rows of $M$ correspond to degrees $d=1,2,3$.
For each degree use its first nine entries as the off-diagonal
entries by type of an eleven by eleven matrix $M_d$ and the last
three as the diagonal by role. Each matrix is positive definite
by exact elimination.

Set $Y(x)=(100x-97)/8$, $D_r(x)=(U_0)_{r0}+(U_0)_{r1}Y(x)$.
Give each shell atom this outward radial speed and fix the centre.
Let $B_{ij}=W(Q)+(W(x^2)+W(z^2))/10$ for radii $x,z$ and
cosine $t$ as in \Cref{complex}. The pair test is
\[
 B_{ij}+\dot B_{ij}+A_{2k}Y(x)+A_{2k+1}Y(z)
 -\sum_{d=1}^3 (M_d)_{ij}P_d(t)>C_k-\beta\,\mathbf1_{\rm exceptional\ nonedge}.
\]
Substitute $t=(x^2+z^2-Q)/(2xz)$ and clear $(xz)^{13}Q^7$.
Independently over both full radius intervals use $Q$ interpolated
affinely between $0.89^2,1.30^2$ for types $0,2,6,7$.
For each other type use $1.46^2,H^2$ for the exceptional case
and $H^2,(x+z)^2$ otherwise. The verifier checks all fourteen
polynomials by the tensor Bernstein test of \Cref{exceptioncheck}.

The derivatives sum to zero. The Legendre sums on the right after
rearrangement are bounded below by $-\tfrac12\sum_d\operatorname{tr}M_d$
by the addition theorem. The summed coefficients of $Y$ at each
vertex are $0,-10^{-7},10^{-7}$ respectively by role, and
$|Y|<5$. Hence
\[
 \E>\sum_{i<j}C_{k(i,j)}-\beta
 -\tfrac12\sum_d\operatorname{tr}M_d-0.000005
 =-37.8827384>-\Theta .
\]
This excludes the last case.
\end{proof}

\subsection{All force equations in the signed heights}\label{heights}
Fix the triangle and feasible squared-distance array of
\Cref{signs}. Write $p_i$ for the projections, $H_i=h_i^2$,
and $z_i$ for the signed heights. Keep the $m>0$ off-plane
heights as unknowns and put the others equal to zero. Use the two
edge vectors from a corner of the reference triangle as planar basis.
Their Gram matrix is positive definite and its entries are rational
functions of the data by polarization. In this basis subtraction of
squared distances and inversion of the Gram matrix give the $p_i$
and $H_i$ by rational functions as well.

\begin{theorem}
For fixed data the stationary realizations correspond, up to reflection,
to the solutions modulo simultaneous reversal of
\[
 Mz=0,\qquad z_i^2=H_i\quad(1\le i\le m),
\]
provided the fixed tangential equations at the planar atoms hold.
The matrix $M$ has entries rational in the squared-distance data
on each of the branches specified below. In particular a kernel of
dimension one allows at most one realization up to reflection.
\end{theorem}
\begin{proof}
Put $b=|p_i-p_j|^2+H_i+H_j$ and $t=z_i z_j$. For an off-plane pair
$q=b-2t$ is its squared length, with $t^2=H_iH_j$. Hence
\[
 W'(q)=u_{ij}+v_{ij}t.
\]
Indeed reduce the rational function modulo $t^2-H_iH_j$, using
$(b-2t)^{-1}=(b+2t)/(b^2-4H_iH_j)$. If the denominator vanishes,
the projections coincide and $H_i=H_j$. Impose $z_i+z_j=0$ as
a row of $M$ to avoid collision, and use the constant value at
$q=4H_i$. For a planar endpoint use $u_{ij}=W'(b)$, $v_{ij}=0$.
Feasibility excludes collisions of planar points.

In the normal equation at $i$ the contribution of $j$, omitting
a common factor two, is
\[
 (u_{ij}-H_jv_{ij})z_i+(H_iv_{ij}-u_{ij})z_j.
\]
For $H_i>0$ multiply the two tangential equations at $i$ by $z_i$.
The corresponding contribution becomes
$(u_{ij}z_i+H_i v_{ij}z_j)(p_i-p_j)$.
Add all these rows to $M$. The omitted tangential equations involve
only fixed distances and projections. Every step is reversible on
the prescribed height squares. In a one-dimensional kernel the
squares fix the magnitude of the scalar multiplier.
\end{proof}

\textbf{Retaining the second variation and global comparisons.}
For a configuration write $S=\sum q^{-3}$ and $A=\sum q^{-6}$
over all pairs. At stationarity $A=S$ by dilation and $\E=-S$.
For any admissible flip of a subset of signs let $\Delta$ denote
the change before rescaling.
\begin{lemma}
At a global minimum every admissible flip satisfies
\[
 \Delta\E\ \ge\ (\Delta S)^2/S.
\]
In particular a configuration with all off-plane atoms on one
side cannot share its global minimum with a different realization
of the same array up to reflection.
\end{lemma}
\begin{proof}
After the flip optimize the scale. With $b>0$ the inverse sixth
power of the dilation, the energy is
$b^2(A+\Delta A)-2b(S+\Delta S)$. Its minimum is
$-(S+\Delta S)^2/(A+\Delta A)$, which must be at least $-S$.
Clearing the positive denominator proves the inequality.
Starting on one side, a proper nonempty flip increases every
crossing distance between off-plane atoms, so $\Delta S<0$.
\end{proof}

Set $P=zz^{\mathsf T}$ with zero rows and columns understood at
planar atoms. The exact height constraints become
\[
 P\succeq0,\qquad \operatorname{diag}P=H,\qquad MP=0,\qquad
 \operatorname{rank}P=1
\]
on the off-plane block. Recover $z$ by factoring $P$.
The same pair reduction as above makes $S,A,\E$ affine in $P$,
as well as their changes under any admissible flip. A flip must
preserve each forced opposite pair. Its comparison is therefore a
positive semidefinite test on the two by two matrix with diagonal
$S,\Delta\E$ and off-diagonal $\Delta S$.

For the full Hessian take planar test velocities $v_i$ and normal
velocities $z_1 w_i$, indexing an off-plane atom first. This change
is invertible. Write $\delta$ for a difference across $ij$. The
pair contribution to the second derivative is
\[
 2W'(q)(|\delta v|^2+H_1(\delta w)^2)
 +4W''(q)\big(\delta p\cdot\delta v+(P_{i1}-P_{j1})\delta w\big)^2.
\]
Its coefficients are affine after using
$P_{ij}^2=H_iH_j$, $P_{ij}P_{i1}=H_iP_{j1}$ and
$(P_{i1}-P_{j1})^2=H_1(H_i+H_j-2P_{ij})$.
Thus dropping rank after reduction gives convex necessary tests for
fixed face data. Higher-rank feasible matrices need not give positions.

\subsection{Returning from the trial edges alone}\label{stars}
\begin{theorem}\label{starreturn}
Let a stationary twelve-atom configuration have a copy of the
$36$-edge trial graph of \Cref{fivefold} in its graph of
distances at most $1.05$. Then $\E\ge\E(Z_{12})$, with equality
only on the orbit of $Z_{12}$.
\end{theorem}
\begin{proof}
Assume $\E\le\E(Z_{12})<-37.967599$. We allow every extra edge
and impose no initial lower bound on nonedges. Select any such copy
and use its labels, with the universal vertex at zero. Put
$D=0.89$, $L=1.05$. All distances exceed $D$ by
\Cref{clearance}. Shell labels below are zero-based, starting
at the pole. Write $u_i=x_i n_i$ with $x_i\in[D,L]$ and $|n_i|=1$.

\textbf{From the graph to spherical stars.}
Only the edges of the selected copy are used. The simplices embed
by \Cref{complex} since $7L^2/12<D^2$. The shell's clique
triangles therefore project to an embedded spherical complex.
Indeed any intersection of their cones gives an intersection of
their tetrahedra arbitrarily near zero by scaling, hence comes from
a shared face. For each of the first six shell vertices the shell
neighbours form an induced five-cycle. The five spherical triangles
around that vertex fill its neighbourhood and form a closed disc
whose boundary consists of the five opposite arcs. To see the first
claim, intersect them with a sufficiently small circle around the
vertex. The resulting arcs embed a cycle, so fill the circle.

For any shell edge $ab$, write $y=(1-s)u_a+su_b$, $0\le s\le1$,
$M=(1-s)x_a^2+s x_b^2$. For any other shell vertex $u$, put
$q=|u|^2$. We have
\[
 |y|^2\ge M-L^2/4,\qquad 2u\cdot y\le q+M-D^2 .
\]
Thus its squared distance to the ray through $y$ is at least
\[
 q-\frac{(q+M-D^2)^2}{4(M-L^2/4)}\ \ge\ D^2-L^2/3 .
\]
The first lower bound is concave in $(q,M)$, since the square of
a linear form divided by a positive affine form is convex by
Cauchy--Schwarz. Checking the four corners of $[D^2,L^2]^2$
gives the second bound.

For a prescribed nonedge from one of the first six vertices to
another shell atom, the straight segment must exit the closed cone
over the first vertex's disc. Its exit point lies at zero or on a
ray through a boundary edge. Neither endpoint belongs to that edge.
The two distances to the exit point therefore sum to at least
$2\sqrt{D^2-L^2/3}>1.30$. This covers $25$ nonedges.
The remaining five, the diagonals of the lower pentagon, retain
only the bound $D$. The reference trial and its nearby minimizer
have exactly $20$ pairs in $(1.05,1.66)$, all covered by the first
bound. They consist of five pole-to-lower pairs, five upper diagonals
and ten upper-to-lower pairs of offset one up to sign.

\textbf{Adding terms that cancel by stationarity.}
Use the same notation and certificate as in \Cref{realize},
with new data. The arrays in \texttt{local/star\_return.json} use
the same $10^{10}$ scale. The extra matrices are $V,W_0$ of size
$3\times2$, followed by nine $2\times3$ matrices $A_{ij}$ in the
same order as the radial blocks. For any shell index $i$ write
$r$ for its role in the order pole, upper, lower. Define
\[
 v_i=d_i(V_{r0}+10d_i V_{r1}),\qquad
 w_i=d_i((W_0)_{r0}+10d_i (W_0)_{r1}),\qquad d_i=x-a_i,
\]
with indices starting at zero. Put $c(x)=x^{-7}-x^{-13}$ and
\begin{align*}
 R_{ij}&=2(x-zt)W'(Q)+xW'(x^2)/5,\\
 S_{ij}&=t c(z)+c(x)/10,\\
 b_i&=(10d_i^3,100d_i^4,W(x^2)-W(a_i^2)-2a_iW'(a_i^2)d_i).
\end{align*}
Use superscript $0$ for evaluation at the rational approximants
$(a_i,a_j,c_{ij})$. Add to the left side of the pair inequality
in \Cref{realize} the terms
\[
 (R_{ij}-R_{ij}^0)v_i+(S_{ij}-S_{ij}^0)w_i+A_{ij}[0]\cdot b_i
\]
and their counterparts for $j$ with the other row $A_{ij}[1]$.
Replace $0.01$ on the right by $0.004$.

The sum of $R_{ij}v_i$ over ordered pairs vanishes by radial
stationarity with the centre fixed. The sum of $S_{ij}w_i$ vanishes
by the central equilibrium equation dotted with $\sum_i w_i n_i$.
No symmetry of the realized graph or configuration is used.
Since $|d_i|<0.16$ and the entries in $V,W_0$ have magnitudes less
than three, $|v_i|,|w_i|<2$. The entries of $b_i$ are bounded
in magnitude by ten since $|W(x^2)|\le1$ on $[D,L]$ and
$|2a_i W'(a_i^2)|<25$. Let $B_i$ sum all the rows of $A$ used
at vertex $i$. The exact check gives
\[
 \sum_i\left(2\left|\sum_{j\ne i}R_{ij}^0\right|
 +2\left|\sum_{j\ne i}S_{ij}^0\right|+10\|B_i\|_1\right)
 <10^{-6}.
\]
Thus the extra terms cost at most this amount in the lower bound.

\textbf{Verification and return.}
The program \texttt{local/star\_return.py} checks the links, the
cone bounds and the reference pair counts including the
$2\cdot10^{-9}$ distance tolerance from \Cref{basins}.
It calls the matrix and constant checks of
\texttt{local/realize.py}, recovering the same lower constant
$-37.96762$ before the preceding extra cost.
For the nine pair tests substitute $t=(x^2+z^2-Q)/(2xz)$ and
clear $(xz)^{14}Q^7$. Interpolate $Q$ linearly over
$[D^2,L^2]$ for edges, $[1.30^2,(x+z)^2]$ for the $25$ pairs
controlled by cones and $[D^2,(x+z)^2]$ for the other five pairs.
With $x,z$ independently in $[D,L]$ apply the strict tensor
Bernstein test of \Cref{exceptioncheck} to each full box.

Summing gives
\[
 10\sum_i d_i^2+\sum_{i<j}(t_{ij}-c_{ij})^2
 <\frac{37.967621-37.967599}{0.004}=0.0055 .
\]
Changing to the exact reference gives an unweighted squared error
below $0.0056$. The alignment of \Cref{realize} puts the
total squared displacement below $2(1.05)(0.0056)<0.12^2$.
\Cref{basins} then gives the claimed comparison with equality.
\end{proof}
This test assumes no count of intermediate pairs. Whether every
global minimizer contains this subgraph at cutoff $1.05$ is precisely
the missing global comparison. The subgraph has a vertex adjacent to
all eleven others, and the trial itself contains it.

\textbf{Recognizing the graph from six local tests.}
Use the full graph at cutoff $1.05$. Given a vertex joined to
all others, call the graph on the other eleven the shell.
The link of a shell vertex here means the graph induced by its
shell neighbours.
\begin{corollary}
At separation greater than $0.89$, the graph contains the trial
graph if and only if there is such a centre and a shell vertex
whose link and the links of its five shell neighbours are all
five-cycles.
\end{corollary}
\begin{proof}
For necessity take the trial labels. The cone argument used only
the separation and the prescribed edges. Its $25$ nonedge bounds
forbid any extra shell edge at the pole or the upper ring.

Conversely embed the full shell clique complex as above. Write $p$
for the specified shell vertex and $y_i$ for its neighbours in cyclic
order modulo five. Each edge $y_i y_{i+1}$ lies in the triangle
with $p$ and exactly one more triangle, with third vertex $x_i$,
by the link at $y_i$. No $x_i$ is in the first ring since that
ring has no chords. At $y_{i+1}$ the link has length five, with
successive vertices
\[
 y_i,\ p,\ y_{i+2},\ x_{i+1},\ x_i.
\]
Thus $x_i$ and $x_{i+1}$ are distinct and adjacent. If $x_i=x_{i+2}$,
this vertex sees both $y_{i+1}$ and $y_{i+2}$, so it must equal
$x_{i+1}$ by uniqueness of the other triangle on their edge.
This is impossible. The $x_i$ therefore give five distinct vertices.
The two rings, pole and centre give all $36$ edges.
\end{proof}

Degrees alone lose information even for abstract embedded clique
complexes. In the trial shell add one diagonal inside the boundary
pentagon and remove an edge of the opposite ring. The two endpoints
gaining a degree and the two losing one preserve the degree multiset.
The new triangle fills one corner of the pentagon. Removing the ring
edge opens a second quadrangle. Its boundary is chordless, whereas
the trial shell has no induced four-cycle, as can be checked from
the two rings. This example asserts no distance realization.

\subsection{A crossing pair for every separating plane}\label{reflection}
\begin{theorem}
For a global minimum of either size, take any plane with at least
one atom in each open half-space. For a pair across the plane let
$R$ be its distance and $r$ the distance after reflecting one end.
Some crossing pair satisfies
\[
 r<0.89\qquad\text{or}\qquad R<1.34\qquad\text{or}\qquad
 (r<0.90\ \text{and}\ R<1.60).
\]
\end{theorem}
\begin{proof}
Reflect the negative half-space into the positive one. Suppose
each crossing belongs to at least one of the closed windows below.
The choice can vary from pair to pair. The last two columns bound
$x=r^{-6}$ and $y=R^{-6}$ from above.
\[
\begin{array}{cc|cc}
 r\ge & R\ge & X & Y\\\hline
 0.89 & 1.60 & 2.01215 & 0.05961\\
 0.90 & 1.34 & 1.882   & 0.173
\end{array}
\]
This covers the negation, including the boundaries. A collision
already gives the first conclusion. Planar atoms are fixed, and
all distances except the crossings stay unchanged. Write $h_i$
for unsigned heights. Since $R^2-r^2=4h_i h_j$ on a crossing,
$d=x-y>0$. The pair energy change is $d(x+y-2)$.

At the original minimum $S=\sum R_{ij}^{-6}=-\E$ over all original
pairs by stationarity under dilation. By the binding estimate of
\Cref{surgery},
$S\le0.416\binom n2+1.357n<C=50.1$.
Apply the optimized dilation comparison of \Cref{heights}
to the reflection. Its proof works for any plane. Indexing the
crossings by $a$, we obtain
\[
 \sum_a\psi(x_a,y_a)\ge \frac2C\sum_{a<b}d_a d_b,\qquad
 \psi(x,y)=d(x+y-2-d/C).
\]
Choose one crossing $*$ with $\psi\ge0$. This allows equality.
Since $y\le0.173$, the factor $x+y-2-d/C$ is negative at
$x=1.86$ and increases with $x$. Thus $x_*>1.86$,
$d_*>1.687$ and $r_*<0.903$. Each of its endpoint heights exceeds
$0.21$ since their difference in absolute value is at most $r_*$
and $4(0.21)(0.21+0.903)<1.34^2-0.903^2$.

For both windows $\psi(x_*,y_*)\le\psi(X,Y)<0.065$, using the
window of $*$ and monotonicity on $x\ge1.86$. For other crossings
put $\phi=\psi-3.374d/C$. Then
\[
 0\le \psi(x_*,y_*)+\sum_{a\ne *}\phi(x_a,y_a).
\]
For $0.22\le x\le X$ the polynomial $\phi$ increases with $y$
up to $Y$ and is convex in $x$. At $y=Y$ and $x=0.22,X$
its values in each window are below $-0.067$.
For $x<0.22$ it is negative since $x+y<0.4$.
Consequently every other crossing has $x<0.22$, $r>1.28$
and energy change below $-1.6d$.

\textbf{Moving the two ends.}
In the reflected configuration move the ends of $*$ directly
apart along their line, each at unit speed up to time $\tau=0.005$.
Account for their mutual energy separately. We first bound the
initial derivative of all other terms. Put
\[
 V(s)=W(s^2),\qquad g(s)=V'(s)/s=12(s^{-8}-s^{-14}).
\]
At each moving end $i$ transport its original zero gradient by
the linear part of the isometry applied to that end. In this frame
the gradients contributed by planar atoms and atoms originally on
the same side agree with the reflected gradients. For every other
crossing $ij$ incident to $i$, apart from $*$, the two displacement
vectors have lengths $R,r$ and differ by a vector of length $2h_j$.
Thus the norm of the gradient change is at most
\[
 r|g(r)-g(R)|+2h_j |g(R)|
 \le (16/r+2/h_i)d <23d.
\]
Indeed as a function of $u=s^{-6}$ the derivative of
$12u^{4/3}(1-u)$ is $4u^{1/3}(4-7u)$, between zero and $16/r^2$
for $y\le u\le x<0.22$. Also
$d\ge3R^{-8}(R^2-r^2)=12R^{-8}h_i h_j$.
The original contribution of $*$ at each end has norm
$V'(R_*)\le V'(1.34)<1.4$. No other crossing is incident to both
moving ends. Hence the required derivative is at most
$2(1.4)+23\sum_{a\ne *}d_a$, allowing also an empty sum.

\textbf{Curvature along the motion.}
All distances to third atoms are initially at least $0.89$
by the windows and \Cref{clearance}, so they stay at least
$0.885$. Throughout this range
\[
 V''(s)=156s^{-14}-84s^{-8}<640,\qquad V'(s)/s\le3.
\]
The former decreases while positive and is negative for
$s\ge1.15$. For the latter use $12u^{4/3}(1-u)\le12u(1-u)$
when $u=s^{-6}\le1$, and nonpositivity otherwise.

Fix one third atom and let $s,t$ be its current distances to
the moving ends, whose separation $\ell$ lies in $[0.89,0.913]$.
The axial curvature of either bond is the radial curvature times
the squared axial cosine plus the transverse curvature times the
squared sine. If either distance is at least $1.15$, their combined
curvature is at most $640+3$. Otherwise the cosine at the first
end satisfies
\[
 0<\frac{s^2+\ell^2-t^2}{2s\ell}
 \le\frac{1.15+(0.913^2-0.885^2)/0.885}{1.78}<0.68,
\]
and similarly at the second. Thus the sum in either case is below
$650$ since $2(640\cdot0.68^2+3)<650$.

Return to the original unscaled comparison. Let $(r_0,R_0)$
be the two lower bounds from the window of $*$. Its moved
length remains below one, so its net energy change is at most
$V(r_0+2\tau)-V(R_0)$ by monotonicity. There are at most eleven
third atoms. Taylor's inequality bounds the total change from
the original configuration by
\[
 V(r_0+2\tau)-V(R_0)+2(1.4)\tau+\frac{11\cdot650}{2}\tau^2
 +(23\tau-1.6)\sum_{a\ne *}d_a < -0.0019.
\]
This strict improvement contradicts global minimality. The rational
margins for both windows are checked in \texttt{exact/reflection.py}.
\end{proof}

In the reference triangle data of \Cref{heights}, take
$r=\sqrt{q^-}$ and $R=\sqrt{q^+}$ on every off-plane pair.
If every pair lies in the displayed union of closed windows,
all off-plane atoms must lie on one side at a global minimum.
Thus $Mh\ne0$ excludes that entire family of arrays without
testing signs. The fixed planar equations are still required.

\textbf{A finite test of all planes.}
For fixed positions, any separating plane with no crossing shorter
than $1.34$ must contain an atom $p$ by connectivity at $1.141$
from \Cref{minima}. Put $a_i=x_i-p$ and use a nonzero
normal $u$ up to scalar multiplication. For a pair of distance
$R\ge1.34$ put $\rho=0.90$ if $R<1.60$ and $\rho=0.89$ otherwise.
The signs of
\[
 u\cdot a_i,\qquad
 (R^2-\rho^2)|u|^2+4(u\cdot a_i)(u\cdot a_j)
\]
determine the two open sides and, on a crossing, whether
$r<\rho$. Indeed the second expression equals
$(r^2-\rho^2)|u|^2$. Reversing the normal just exchanges the sides.

Use the three charts in which one coordinate of $u$ is set to one.
Each requires only a finite arrangement of lines and conics.
For clarity, retain constant signs and take distinct irreducible
factors of the nonconstant polynomials, with multiplicities for
recovering signs. Split the first coordinate at roots of factors
depending only on that coordinate. For factors of positive degree
in the second coordinate also split at roots of their leading
coefficients, discriminants and pairwise resultants in that variable.
These last polynomials are nonzero since the factors are distinct
and square-free over the rational function field. In each open strip
the real roots are continuous ordered graphs by the linear and
quadratic formulas, without coincidences. Test a point on every
graph and between successive graphs, including the outer regions.
At each split value specialize first and test all roots and gaps
of the nonzero univariate polynomials, retaining identically zero
signs separately. This covers boundary planes as well.

\textbf{A uniform exclusion for planes through a line.}
Suppose that during an open interval of rotation of width at least
$k\pi/6$ about a fixed line, the off-axis atoms remain in two fixed
nonempty open sides, with every crossing of length at least $1.34$.
Here $k$ is a positive integer. In cylindrical coordinates
$(s_i,\alpha_i,b_i)$ about the line, with $s_i$ the radius, set
\[
 m_{ij}^2=(b_i-b_j)^2+(s_i-s_j)^2 .
\]
Then some crossing has $m_{ij}<0.86$, or at least $k+1$ crossings
have $m_{ij}<\rho_{ij}$.

Indeed, for plane angle $\theta$ modulo $\pi$, reflection gives
\[
 r^2=m_{ij}^2+4s_i s_j\sin^2(\theta-(\alpha_i+\alpha_j)/2).
\]
The interval has width at most $\pi$ since an off-axis atom meets
the plane once per half-turn. The open arcs $r<\rho_{ij}$ must
cover the interval modulo $\pi$. Each is empty
for $m_{ij}\ge\rho_{ij}$. Otherwise its length is
$2\arcsin\sqrt{(\rho_{ij}^2-m_{ij}^2)/(4s_i s_j)}$.
If $m_{ij}\ge0.86$, then $4s_i s_j\ge R^2-m_{ij}^2$ gives
\[
 \frac{\rho_{ij}^2-m_{ij}^2}{4s_i s_j}
 \le\frac{0.90^2-0.86^2}{1.34^2-0.86^2}
 =\frac1{15}<\frac{2-\sqrt3}{4}=\sin^2(\pi/12).
\]
Thus $k$ such arcs have total length strictly below $k\pi/6$.
This exclusion holds over the whole family of positions under
the stated hypotheses. It does not assert such a partition exists.

\subsection{A comparison for all height signs at once}\label{fold}
Use the fixed data of \Cref{heights} for either size.
Suppose placing all $m\ge1$ off-plane atoms on the positive side
gives a collision-free configuration $Y$. Let $S_0,A_0$ denote
its two inverse-power sums. Set $D=\operatorname{diag}(h_i)$,
$R=MD$, and on the complete graph of off-plane atoms set
\[
 d_{ij}=(q_{ij}^-)^{-3}-(q_{ij}^+)^{-3}>0,\qquad
 L_{ii}=\sum_{j\ne i}d_{ij},\quad L_{ij}=-d_{ij}\ (i\ne j).
\]
The following test compares the original configuration with a single
competitor built from its unsigned data.

\textbf{Optimizing the competitor.}
Let $Y'=(A_0/S_0)^{1/6}Y$. Its energy is $-S_0^2/A_0$.
Let $g=\nabla\E(Y')$, let $s$ be its minimum separation, and fix
$0<\delta<s$. Define
\[
 U=n(156\delta^{-14}+84\delta^{-8}),\quad
 \tau=\min\{1/U,(s-\delta)/(\sqrt2\|g\|)\},\qquad
 K=S_0^2/A_0+\tfrac12\tau\|g\|^2,
\]
omitting the second argument at $g=0$. Every pair distance on
the segment to $Y'-\tau g$ stays at least $\delta$, since a pair
displacement has norm at most $\sqrt2\tau\|g\|$. The radial and
transverse eigenvalues of each pair Hessian in its difference
variable are bounded above by $U/n$ by \Cref{reflection}.
Since $\sum_{i<j}|v_i-v_j|^2\le n\sum_i|v_i|^2$, Taylor's
inequality gives $\E(Y'-\tau g)\le-K$.

\begin{theorem}
Set $B=S_0-\max\{K,-\E(Z_n)\}$, with $Z_{13}=X_*$.
If a realization is globally minimizing then $B\ge0$. If
$A_0\le S_0$, necessarily $A_0=S_0$, $g=0$, $B=0$ and the
realization is $Y$ up to reflection. Otherwise $m\ge2$ and
\[
 B\ \ge\ \min_{\varnothing\ne F\subsetneq\{1,\ldots,m\}}
 \sum_{i\in F,\ j\notin F}d_{ij}
 \ \ge\ (m-1)\min_{i<j}d_{ij}.
\]
\end{theorem}
\begin{proof}
At a global minimum $S=-\E\ge S_0-B$. The difference $S_0-S$
is exactly the weight of the cut between signs. If $A_0\le S_0$
then $K\ge S_0$, so equality is forced throughout and the cut is
empty. If $A_0>S_0$ the empty cut would violate stationarity under
dilation. A nontrivial cut has at least $m-1$ pairs.
\end{proof}

\textbf{Keeping the force equations in the comparison.}
In the relaxation of \Cref{heights} explicitly impose the
additional affine inequality $S(P)\ge S_0-B$. Put $C=D^{-1}PD^{-1}$.
Then
\[
 C\succeq0,\qquad C_{ii}=1,\qquad RC=0,\qquad
 \operatorname{tr}(LC)=2\sum_{i<j}d_{ij}(1-C_{ij})
 =4(S_0-S(P))\le4B.
\]
Indeed the affine interpolation of the inverse sixth power between
the two possible distances loses $d_{ij}(1-C_{ij})/2$ from the
same-side value. A positive semidefinite matrix with unit diagonal
has $|C_{ij}|\le1$. Thus even after dropping rank, $B=0$ forces
$C=\mathbf1\mathbf1^{\mathsf T}$ and recovers the positions.
The positive minimum cut bound above uses actual signs.

\begin{corollary}
A trivial kernel of $R$ excludes the array. Otherwise, for $m\ge2$,
write $\lambda_2$ for the second eigenvalue of $L$ in ascending order.
For every nonzero $a$ in the row space of $R$ one must have
\[
 4B\ \ge\
 m\min_{\substack{v\in\ker R\\\|v\|=1}} v^{\mathsf T}Lv
 \ \ge\ \lambda_2\|\operatorname{proj}_{\operatorname{row}R}\mathbf1\|^2
 \ \ge\ m\min_{i<j}d_{ij}\,\frac{(a\cdot\mathbf1)^2}{\|a\|^2}.
\]
\end{corollary}
\begin{proof}
The range of $C$ lies in $\ker R$ and its trace is $m$.
Expand $C$ in orthonormal eigenvectors with positive eigenvalues.
For each such unit vector $v$,
\[
 v^{\mathsf T}Lv\ge\lambda_2(1-(v\cdot\mathbf1)^2/m)
 \ge \lambda_2\|\operatorname{proj}_{\operatorname{row}R}\mathbf1\|^2/m.
\]
The same estimate holds for every unit vector in the kernel.
Comparison to the constant-weight complete graph gives
$\lambda_2\ge m\min d_{ij}$. Projecting onto the line of $a$
gives the last inequality.
\end{proof}

One can also retain individual weights. Choose one row-space vector
$a^{(i)}$ per vertex with $a^{(i)}_j+a^{(j)}_i\le d_{ij}$ for $i<j$.
Then
\[
 \sum_i a^{(i)}\cdot\mathbf1
 =\sum_{i,j}a^{(i)}_j(1-C_{ij})\le2B
\]
since every chosen vector annihilates every column of $C$.
These tests exclude whole arrays when violated. They leave the
continuous choice of array open. A collision in $Y$ requires the
forced opposite signs of \Cref{heights} instead.

\subsection{A second bond across a projection gap}\label{planecut}
\begin{theorem}
At a local minimum of either size, any gap of at least $0.85$
between successive ordered projections on a unit vector has at least
two distinct crossing pairs of length strictly below $2^{1/6}$.
If the separation exceeds $0.89$, the two pairs can be chosen
vertex-disjoint at any gap of at least $0.93$. In particular every
atom is strictly closer than $0.93$ to the convex hull of all the others.
\end{theorem}
\begin{proof}
Orient each crossing displacement $v$ towards the higher side,
so $z=v\cdot n\ge G$ for gap $G$ and projection direction $n$.
Put $r=|v|$, $h(r)=12(r^{-8}-r^{-14})$. Translating that side
along $n$ gives $\sum h(r)z=0$. Unless all crossings have length
one there is a crossing $de$ of length $d<1$ and direction $e$.
Put $c=e\cdot n$, $w=v/r$, $t=e\cdot w$.
Summing the two second variations of the same side in orthogonal
unit directions perpendicular to $e$, then dividing by two, gives
\[
 0\le\sum_v \big[h(r)-12(4r^{-8}-7r^{-14})(1-t^2)\big].
\]
Subtract the first variation divided by $dc$. The chosen crossing
contributes zero. Every crossing with $r>1$ now contributes
\[
 h(r)\left[1-\frac{z}{dc}-k(r)(1-t^2)\right],
 \qquad k(r)=\frac{4r^6-7}{r^6-1}.
\]
Suppose all other crossings have $r\ge2^{1/6}$. Then $k(r)\ge1$.
We claim $ct^2<z$. Indeed if $ct^2\ge z\ge0.85$ then $|t|>0.92$,
and $t>0$ since $c\ge0.85$ and $w\cdot n>0$. But
\[
 ct^2-\tfrac58 z/r
 \le |t^2e-\tfrac58 w|\le\tfrac38,
\]
because $t^4-5t^3/4+1/4\le0$ on $[0.92,1]$ by its derivative
and endpoints. Thus $z(1-5/(8r))\le3/8$, impossible since
$r>1.12$. All remaining contributions are strictly negative.
This proves the first assertion, including the trivial all-unit case.

Suppose now that $G\ge0.93$ and every two crossings of length
strictly below $2^{1/6}$ share an endpoint. For any two of these
crossing vectors of lengths $d,r$, the distance between their
unshared endpoints is at most
\[
 \sqrt{d^2-G^2}+\sqrt{r^2-G^2}.
\]
Indeed their inner product is at least
$G^2-\sqrt{d^2-G^2}\sqrt{r^2-G^2}$.
Thus at most one crossing has length at most one. It has length
$d<1$ by force balance.

We claim some other crossing has $r<1.102$. Otherwise for
$1.102\le r<2^{1/6}$ the cosine is positive by $c\ge0.93$
and $w\cdot n\ge0.93/1.123$. Separation gives
\[
 t<\frac{d^2+r^2-0.89^2}{2dr}
 <\frac{1+1.123^2-0.89^2}{2(0.93)(1.102)}<0.72.
\]
Here $k(r)>1/6$ by taking sixth powers. The bracket in the
preceding comparison is below $0.07-(1-0.72^2)/6<0$.
For $r\ge 2^{1/6}$ it is again negative by the first part,
which proves the claim.

Take such an $r$. The distance estimate gives $r>1.066$ from
$d<1$, and $d>0.976$ from $r<1.102$. If $r\le1.09$ it gives
the stronger $d>0.98$. Yet normal force balance requires
\[
 0.93 h(r)\le -d h(d).
\]
On $[1.066,1.09]$ the left side exceeds $2.1$, whereas
$-0.98h(0.98)<2.1$. On $[1.09,1.102]$ the left side exceeds
$2.25$, whereas $-0.976h(0.976)<2.25$. These rational endpoint
tests suffice since $h$ has just one critical point, a maximum,
and $-d h(d)$ decreases below one. This is impossible.

Finally if the distance of an atom to the convex hull of the rest
were at least $0.93$, the line from its nearest point in the hull
to that atom would give a projection gap of at least $0.93$ by
the nearest-point inequality. Two disjoint crossings are then
impossible since that atom is alone on one side.
\end{proof}

\clearpage
\section{Shell graphs and the centred comparison}\label{app:graphs}
The objective is to prove \Cref{centred12}. First we recover
the trial from dense short graphs. For the remaining graphs we use
a wider cutoff, retaining the rank constraint on the very same
eleven directions. The centroid estimates also give restrictions
when no centre is known.

\subsection{Longer sides on the lower ring}\label{shellreturn}
\begin{theorem}
The conclusion of \Cref{starreturn} still holds if the five
lower pentagon sides have lengths at most $U=1.07$, with the other
$31$ prescribed distances at most $L=1.05$.
\end{theorem}
\begin{proof}
Again restrict to energies at most the trial value and use $D=0.89$.
The same spherical complex embeds since $7U^2/12<D^2$. The
cone estimate through an edge of length at most $L$ is unchanged.
For a lower side the squared distance to its ray is bounded below by
\[
 q-\frac{(q+M-D^2)^2}{4M-U^2}>(1.295/2)^2
\]
by the four corners of $[D^2,L^2]^2$. Thus the fifteen upper-to-lower
nonedges exceed $1.295$. The five pole-to-lower pairs still exceed
$1.30$, since the pole's boundary uses only upper sides.

\textbf{Two exits.}
Suppose an upper diagonal has length at most $1.30$. Starting at
each end, take the exit point from that star's cone. Each exit
must use a lower side, since any other exit gives length above
$1.30$. Both exit points are farther than $1.295/2$ from both
endpoints, so are less than $0.005$ apart. The two lower sides are
disjoint since the upper vertices are nonconsecutive. Write the exit
points as $\alpha y,\beta z$ where $y,z$ lie on those sides and
$\alpha\ge\beta>0$ after exchanging roles. Every point on the
diagonal has squared norm at least $D^2-1.30^2/4$ by interpolation,
so $\alpha\ge\sqrt{D^2-1.30^2/4}/L$.
Now $y$ and $(\beta/\alpha)z$ lie in disjointly labelled simplices
of two and three vertices respectively, using the centre in the
second. Independent barycentric samples have expected squared
distance above $D^2$ and total variance at most $7U^2/12$ as in
\Cref{complex}. Hence
\[
 |\alpha y-\beta z|\ge
 \sqrt{(D^2-1.30^2/4)(D^2-7U^2/12)}/L>0.005,
\]
a contradiction. The five upper diagonals therefore retain $1.30$.

\textbf{Rebalancing the inequalities.}
In \texttt{local/shell\_return.py} divide \texttt{DELTA} by $10^5$.
The first three rows increment the two columns of $V$ and then
the two of $W_0$ in \Cref{stars}, one row per role.
The remaining rows come in pairs in radial block order. Each
increments one diagonal entry of that radial block and the three
coefficients of the matching row of $A_{ij}$. The angular matrices
are unchanged. Replay all constant, positivity and error checks of
\Cref{stars} with these data. The nine Bernstein tests use
the revised bounds above, with the five lower diagonals still free
above $D$. Thus the same squared error and alignment comparison
apply.
\end{proof}

\subsection{Recognizing a centre by counting triangles}\label{shelllinks}
\begin{theorem}
Take a stationary twelve-atom configuration with $\E\le\E(Z_{12})$
and a centre within $L=1.05$ of all eleven others. Join shell pairs
at distance at most $L$. Fifteen shell triangles suffice to force
the trial orbit. Every shell degree is at most five, and every
cyclic link is a five-cycle. If there are at least $25$ shell edges,
there are exactly $25$. Outside the trial orbit this leaves at most
eight graph types, each with fourteen triangles and two quadrangular
faces.
\end{theorem}
\begin{proof}
\textbf{The cost of compression.}
Write $D=0.89$, $a=1.01$, $F(q)=(a^6q^{-3}-1)_+^2$.
We first certify
\[
 \sum_{i<j}F(r_{ij}^2)<2.06
\]
over all $66$ pairs. Use (S) with eleven shell atoms, in pair-minimum
units. Thus $V=W$, $c(x)=x^{-7}-x^{-13}$. Replace $11$ in the
denominator of $G_i$ by $10$ and $\Ico/66$ in $B_{ij}$ by
$-37.967599/55$. Use $v(x)=(1,h,h^2)^{\mathsf T}$ with
$h=(x-0.97)/0.08$. The same stationarity and addition theorem give
$\E+37.967599\ge\sum_{i<j}B_{ij}$ over shell indices.
The test for every shell pair is
\[
 B_{ij}>w\left(F(Q)+\frac{F(x^2)+F(z^2)}{10}-\frac{2.06}{55}\right),
 \qquad w>0.
\]
Summing yields the claim since $\E(Z_{12})<-37.967599$.

The verifier \texttt{local/shell\_links.py} reads the ten positive
definite matrices by rows and $u,f,w$ in the matching JSON at
scale $10^9$. Split $x,z$ at $a$ on $[D,L]$, retaining one
ordering of the two intervals by symmetry. For each of the three
choices interpolate $Q$ first on $[D^2,a^2]$, then on
$[a^2,(x+z)^2]$. Substitute $t=(x^2+z^2-Q)/(2xz)$ before
interpolation and use the exact tensor test of \Cref{stars}
after clearing $(xz)^{14}Q^7$. All six closed boxes pass.

\textbf{Links.}
Use the spherical embedding of \Cref{stars}. Every triangle
is filled, hence facial. Apply the ordinary-axis lemma of
\Cref{exceptions} from the centre to a shell vertex with
$\sigma=a$ and $b_0=0.85$, since $4F(0.85)>2.06$.
Thus all filled sectors are acute. The only possible cycles in a
vertex link therefore have length at least five.

If six common neighbours occur on this axis of squared length $q$,
their consecutive distances in azimuthal order have mean at most
$\sqrt{L^2-q/4}$ by the same chord estimate and concavity as in
\Cref{exceptions}. Since $r\mapsto F(r^2)$ is decreasing
up to $a$ and convex throughout, the total loss is at least
\[
 F(q)+6F(L^2-q/4)>2.06.
\]
The tangent in $q$ at $0.85852936$ exceeds $2.06$ at both endpoints
$D^2,L^2$, checked rationally by the verifier. This proves the
degree and link assertions.

\textbf{From triangles to edges.}
In any connected shell component on $s\ge3$ vertices, Euler's
formula and the face lengths bound its triangle count by $2s-4$.
Two or more components containing triangles thus give at most
fourteen. For fifteen or more, one component must have at least
ten vertices. On ten vertices it has at most sixteen faces, and
sixteen would require a triangulation with all degrees five, impossible
since the degree sum would have to be $48$. Fifteen faces could
not all be triangles by parity. Thus this component uses all eleven
vertices. Since fifteen faces again could not all be triangles, it
has at least sixteen faces and at least $25$ edges.

\textbf{The finite graph test.}
Any simple planar graph here with $m\ge25$ edges is connected
since a disconnected one on eleven vertices has at most $24$.
It has no cut vertex. Splitting at one into two graphs of orders at
least three would give at most $3\cdot12-12=24$ edges. A pendant
edge would leave a ten-vertex triangulation, already excluded.
Thus each face is a simple cycle. Euler's formula gives
$\sum_f(|f|-3)=27-m$. The nontriangular faces can only be one
pentagon, two quadrangles, one quadrangle or none.

The verifier starts from a singleton and reverses the minimum-degree
deletions of \Cref{complex}, with final edge floor $25$.
At every order keep maximum degree at most five, no four-clique,
at most two triangles per edge and no four-cycle in any vertex
link. The last test uses a pair of neighbours in the link with two
common neighbours in that link. All four constraints are hereditary.
At order $n\ge4$ with $e$ edges require at least $2e-4n+8$
triangles. Indeed join components by bridges in the plane if
necessary. In the connected graph each face has length at least
four except for triangles, which cannot bound two faces at this
order. Euler's formula gives the stated floor even before the
bridges were added.

Use the same canonical relabelling as in \Cref{complex}.
The successive class counts are
\[
 1,\ 1,\ 2,\ 3,\ 7,\ 29,\ 77,\ 333,\ 1609,\ 518,\ 12.
\]
At the last order require two copies of each edge minus one for
each incident triangle to be exactly the multiset of sides of the
listed nontriangular faces. Enumerate cyclic orders on distinct
vertices incident to the remaining sides, up to reversal and
rotation. In the two-face case the cycles must be distinct, since
a cycle bounding faces on both sides would exhaust the connected
graph.

Nine classes pass, all with $25$ edges. The unique class with
fifteen triangles is the trial graph on the shell, so
\Cref{starreturn} applies. The other eight have fourteen
triangles, two quadrangular faces if realized and between three
and five vertices with cyclic links. These necessary tests assert
no realizability of the eight graphs.
\end{proof}

\subsection{Excluding the eight shell graphs}\label{shelldefects}
\begin{theorem}
Take a stationary twelve-atom configuration with $\E\le\E(Z_{12})$.
If some centre is within $1.05$ of all eleven other atoms and
at least $25$ of the $55$ shell pairs are within $1.05$, then
the configuration belongs to the trial orbit.
\end{theorem}
\begin{proof}
Use \Cref{shelllinks}. Its trial case is settled by
\Cref{starreturn}. In each of the other eight cases keep
the vertex labels. The following comparison uses only radial
stationarity, the graph and separation above $0.89$.

For each shell vertex let $x_i n_i$ be its displacement from the
centre, with $|n_i|=1$. At an ordered pair $ij$ write
$x=x_i$, $z=x_j$, $t=n_i\cdot n_j$, $Q=x^2+z^2-2xzt$ and set
\[
 R_{ij}=2W'(Q)(x-zt)+\tfrac65(x^{-7}-x^{-13}).
\]
Radial stationarity at $i$ gives $\sum_{j\ne i}R_{ij}=0$, because
the second term represents a tenth of the central derivative.

For a fixed graph choose $v_i=(v_{i0},v_{i1})$, ordered coefficients
$u_{ij}$, unordered constants $b_{ij}$ and four symmetric positive
definite matrices $H_k$ of order eleven. Put
$e_i=x_i-0.97$ and $D_i=v_{i0}+10e_i v_{i1}$. The exact checks are
\[
 \sum_{j\ne i}u_{ij}=0,\qquad
 2\sum_{i<j} b_{ij}>\sum_{k=1}^4\operatorname{tr}H_k,
\]
and, on each pair domain,
\[
 R_{ij}D_i+R_{ji}D_j+u_{ij}e_i+u_{ji}e_j
 > b_{ij}+\sum_{k=1}^4(H_k)_{ij}P_k(t).
\]
Here $P_k$ denotes the Legendre polynomial with $P_k(1)=1$.
Sum over the $55$ unordered pairs. The left side vanishes using
one common velocity per vertex and the exact incidence sums.
The right side is strictly positive by the trace inequality and
the addition theorem applied to each $H_k$ with the diagonal
restored. Thus none of the eight graphs occurs.
\end{proof}

\textbf{The exact test.}
The verifier \texttt{local/shell\_defects.py} regenerates the
census of \Cref{shelllinks}, retaining the eight cases
with fourteen triangles. Order them lexicographically by their
canonical tuples of adjacency bit masks, bit zero denoting the
first vertex. The corresponding records in
\texttt{local/shell\_defects.json} give that tuple and the integer
coefficients $(v,u,b,H)$ in row order. All coefficients can be
used directly, since the inequalities are homogeneous. Pairs are
lexicographic with $i<j$, and the two entries of their $u$ row
are $u_{ij},u_{ji}$. Positive definiteness is checked by all
leading principal minors.

Both radii range independently from $0.89$ to $1.05$. Interpolate
$Q$ on $[0.89^2,1.05^2]$ for edges and on $[1.05^2,(x+z)^2]$
otherwise, allowing the cutoff on both branches. The substitution
$t=(x^2+z^2-Q)/(2xz)$ and factor $(xz)^{14}Q^7$ give polynomial
tests as in \Cref{stars}. The eleven basis terms are the
four velocity terms, the two radial deviations, $-1$ and the four
negated Legendre polynomials. Compute the two sets of Bernstein
tensors once, then form integer linear combinations separately
for every labelled pair.

To align the positive scales used when clearing rational denominators,
compare each integer polynomial with its original cleared term at
$x=z=1$ and the lower endpoint of $Q$. Both values are checked
nonzero with the same sign. The quotient recovers the constant
scale factor, since the polynomials differ only by clearing
denominators. Use a common multiple and pad the monomial tensors
to the same degrees before the Bernstein conversion.
The test of \Cref{exceptioncheck} subdivides cyclically in interpolation parameter, first
radius and second radius. All $440$ labelled pair boxes pass.

Consequently any remaining LJ12 rival with a centre at this cutoff
has at most $24$ shell edges. The absence of such a centre is
a separate possibility.

\subsection{Finding a twelve-atom centre from a free ball}\label{centrebound}
\begin{theorem}
Take a stationary twelve-atom configuration with $\E\le-37.967599$.
If a ball of radius $0.99$ contains the configuration, some atom
sees all eleven others at distances strictly below $1.05$.
For a unit ball the corresponding upper bound is $1.08$.
If unit balls exist but no atom sees all others within $1.05$,
their centres all lie at distances in $(0.05,0.10)$ from the
same atom, which sees all the others below $1.08$.
\end{theorem}
\begin{proof}
Use a ball centre as origin. By \Cref{annulus} some atom
$C$ has radius $x<0.25$, and it is unique by separation.
We retain one more label $F$ at distance at least $L$ from $C$.
The table gives simultaneous exclusions, with $R$ an upper bound
for every radius.
\[
\begin{array}{c|c|c}
 R & [l,h]\ \text{for }x & L\\\hline
 0.99 &[0.060,0.065]&1.05\\
 0.99 &[0.065,0.080]&1.05\\
 0.99 &[0.080,0.100]&1.05\\
 1 &[0.100,0.250]&1.05\\
 1 &[0.080,0.100]&1.08
\end{array}
\]
Indeed $x\ge L-R$ if the indicated bond exists. Thus the first
four rows give the smaller ball assertion, and the last two give
the unit ball assertion. Without a $1.05$-centre the fourth row
forces $0.05<x<0.10$. The set of unit ball centres is an intersection
of closed balls, hence convex. The open balls of radius $0.10$
about the atoms are disjoint, so a connected subset of their union
lies in just one.

\textbf{Why keep the marked bond?}
The trial translated relative to the origin by $0.061$ along the
pole axis, with the origin towards the pole from the central atom,
lies entirely in the annulus $[0.060,0.99]$. Thus an exclusion
of this annulus itself would be false. The bond condition fails
at the trial, whose eleven spokes are below $0.978$.
The test in \texttt{local/independent.py} uses the coordinates
and displacement bound of \Cref{basins} for both checks.

\textbf{Verification of the table.}
Let $A$ denote the ten remaining atoms. Their radii belong to
$[0.89-h,R]$ by separation, and $F$ has radius in $[L-h,R]$.
In each of the intervals for $A,C,F$ map the radius affinely to
$y\in[-1,1]$. Use seven coordinates in three disjoint blocks,
respectively $(1,y,y^2)$, $(1,y)$ and $(1,y)$, with the other
blocks zero. Use these vectors in the free-origin inequality of
\Cref{annulus} with $n=12$. Let $H,J$ be quadratics for
$A$ and $U,V$ affine functions for $C,F$, all in the local variable
$y$. In the four pair types the left side there is strictly above
\[
\begin{array}{c|l}
 AA&H_i+H_j\\
 AC&-9H_i+J_i+U_C\\
 AF&-J_i+V_F\\
 CF&-10(U_C+V_F).
\end{array}
\]
Every charge cancels. All velocities belong to the same twelve
atoms. Summing therefore contradicts the energy bound exactly
as in \Cref{annulus}.

The verifier \texttt{local/centre\_bound.py} reads
\texttt{local/centre\_bound.json} in table order at scale $10^9$.
The blocks are upper triangles by rows for degrees zero through
nine. The remaining data are the radial velocity coefficients
$u$ and the coefficient lists for $H,J,U,V$ concatenated in that
order. Check positive leading minors. For the first three pair
types clear $Q^7$ and test both cosine halves as in \Cref{exceptioncheck}
at $Q\ge0.89^2$.

For $CF$ let $z$ denote the radius of $F$. Substitute
$t=(x^2+z^2-Q)/(2xz)$, clear $(xz)^9 Q^7$, and use
\[
 z=L-x+a(R-L+x),\qquad Q=L^2+b\big((x+z)^2-L^2\big).
\]
The entire physical domain is covered by $x\in[l,h]$ and
$a,b\in[0,1]$ since $x+z\ge L$, including collapsed endpoints.
Apply the strict Bernstein test to the resulting polynomial on
this box.
\end{proof}

\begin{corollary}
If a global LJ12 minimum fits in a closed ball of radius $0.99$
and has at least $36$ pairs of length at most $1.05$, it is on
the trial orbit.
\end{corollary}
\begin{proof}
The preceding theorem supplies eleven spokes. At least $25$ of
the counted edges remain on the shell, so \Cref{shelldefects}
applies.
\end{proof}

\subsection{Three shared shell neighbours are impossible}\label{sparseshell}
\begin{theorem}
Under the hypotheses of \Cref{shelllinks}, any two shell
vertices have at most two common shell neighbours.
\end{theorem}
\begin{proof}
Put $a=0.89^2$, $b=1.05^2$ and $H=(b-a)/2.1$.
On a shell edge the conclusion follows from the embedding.
Suppose a nonedge $AC$ of length $r>1.05$ has three common shell
neighbours. Together with the central atom there are four points
whose squared distances to both $A$ and $C$ belong to $[a,b]$.
Use the midpoint of $AC$ as origin and let $h$ denote signed axial
height, $t$ transverse radius. Each of these four points satisfies
\[
 |h|\le H,\qquad
 a-r^2/4\le t^2\le b-r^2/4-r|h|-h^2.
\]
Indeed the two squared distances are $t^2+h^2+r^2/4\pm rh$.
Subtracting gives $2r|h|\le b-a$, so $h^2\le r|h|$.
If any transverse radius vanishes, then $r^2/4\ge a$ and the
squared distance from that point to another is at most
$b-a+4H^2<a$, impossible.

Of the three shell neighbours, two have transverse directions in
one closed semicircle starting at the central atom's transverse
direction. Thus there are three distinct points $U,V,W$ from the
four, with $U$ or $V$ the central atom, such that the transverse
projection of $P=\lambda U+(1-\lambda)V$ is a nonnegative multiple
of that of $W$. This follows by intersecting the intermediate ray
with the projected segment. For antipodal ends use their midpoint
in direction space, choosing the convex combination that projects
to zero. Exchange the end labels so that $\lambda\ge1/2$.
Put $p=t(P)$, $t=t(W)$ and $J=\lambda(1-\lambda)|U-V|^2$.
In particular $J\le\lambda(1-\lambda)b$.

For any $X$ let $m_X$ denote the weighted mean of its squared
distances to $U,V$, equal to $|X-P|^2+J$. Convex interpolation
gives $p^2+J\le b-r^2/4$. If $p\ge t$, then
\[
 m_W\le p^2-t^2+4H^2+J\le b-a+4H^2<a,
\]
again impossible.

Hence $p<t$. Average over $A,C,W$ with weights $1/4,1/4,1/2$.
Using $r\ge2H$ and the preceding transverse bounds gives
\[
\begin{aligned}
 M&=\tfrac14(m_A+m_C)+\tfrac12 m_W\\
 &=J+p^2-pt+h(P)^2+r^2/8
   +\tfrac12(t^2+h(W)^2)-h(P)h(W)\\
 &\le J+H^2+b/2\le B(\lambda),\\
 B(\lambda)&=H^2+b\big(1/2+\lambda(1-\lambda)\big).
\end{aligned}
\]
The two appearances of $r^2$ cancel. The six pairs are distinct,
and no weight exceeds $\lambda/2$. By \Cref{shelllinks} and
convexity of $F(q)=(1.01^6q^{-3}-1)_+^2$,
\[
 F(B(\lambda))\le F(M)< 2.06\,\lambda/2 .
\]
But $2F(B(\lambda))-2.06\lambda$ is convex, since $F$ is convex
nonincreasing and $B$ is concave. Its tangent at $\lambda=0.55$
exceeds $0.001$ at both $1/2$ and $1$, by rational substitution.
This contradiction proves the assertion.
\end{proof}
\textbf{Twenty-four shell edges.}
\begin{theorem}
Under the same hypotheses, if there are exactly $24$ shell edges,
the shell graph is the trial shell with a single side deleted.
\end{theorem}
\begin{proof}
Repeat the census in \Cref{shelllinks} at edge floor $24$.
At every order require also that any two vertices have at most
two common neighbours, a hereditary condition by the first
theorem. The successive class counts are
\[
 1,\ 1,\ 2,\ 3,\ 5,\ 17,\ 63,\ 160,\ 531,\ 379,\ 75.
\]
Of the final graphs, $72$ have exactly $24$ edges, all with
minimum degree at least two.

The actual graph is connected, since a disconnected planar
graph of order eleven with minimum degree two has at most
$3\cdot11-12$ edges. If splitting at a cut vertex, both pieces
have at least three vertices, so both must achieve the planar
edge bound for the sum to reach $24$. The larger is a triangulation
on $6\le n\le9$ vertices. It has minimum degree at least five,
since degree three gives a four-clique and degree four gives a
four-cycle in a link. But $6n-12<5n$, impossible.
Thus every face is a simple cycle. Euler's formula gives
$\sum_f(|f|-3)=3$. The nontriangular faces are one hexagon,
a quadrangle and a pentagon, or three quadrangles.

Apply the same face multiplicity test as in
\Cref{shelllinks}. Choose the first remaining side in
lexicographic order and extend it into every simple cycle of
length four through six using available sides. Remove one copy
of each side of the chosen cycle and recurse. Every true decomposition
can be obtained in this order, since some face must use the chosen
side. There are $44$ surviving graph classes.

Deleting each of the $25$ edges of the trial shell and canonically
relabelling gives four distinct classes among these. For every other
class apply exactly the labelled test of \Cref{shelldefects},
with a separate witness. All forty exclusions pass. The program
\texttt{local/sparse\_shell.py} checks the two scalar estimates from
the first theorem, the census and each labelled witness in
\texttt{local/sparse\_shell.json}, with the same ordering and
encoding as in \Cref{shelldefects}.
\end{proof}
The four possible deletions are a pole-to-upper edge, an upper
side, an edge joining the two rings, or a lower side. In the last
case the missing side must exceed $1.07$ by
\Cref{shellreturn}. None of the four cases is asserted to
occur at the energy bound.

\subsection{Ordered neighbours of a long spoke}\label{missingcentre}
\begin{theorem}
Take a stationary twelve-atom configuration with $\E\le-37.967599$.
Suppose an atom $C$ sees the other eleven within $1.08$.
At least five spokes have length strictly below $1.05$.
For any spoke $CF$ of length at least $1.05$, order the distances
from $F$ to the ten remaining atoms as $r_1\le\cdots\le r_{10}$.
Then
\[
 r_2<1.10,\qquad r_3<1.27<r_6.
\]
\end{theorem}
\begin{proof}
Partition the ten remaining labels arbitrarily into $A,B$ of sizes
$d,10-d$. The following rows are impossible. A restriction on a
pair type applies to every pair of that type. Unspecified distances
have no extra restriction.
\[
\begin{array}{c|c|c|c}
 d & CA & AF & BF\\\hline
 1 & - & - & \ge1.10\\
 2 & - & - & \ge1.27\\
 6 & - & \le1.27 & -\\
 6 & \ge1.05 & - & -
\end{array}
\]
Taking $A$ to consist of the nearest $d$ labels to $F$ gives the
first three applications. For the last, choose $A$ among the other
long spokes if there are at least seven including $CF$.

Use $B_{ij}$ as in \Cref{shelllinks}, centred at $C$.
The radial interval for each shell role has upper endpoint $1.08$
and lower endpoint $0.89$, raised to $1.05$ for $F$ and for $A$
in the last row. In disjoint blocks use $(1,y,y^2)$ for $A$ and
$B$, with $y$ mapping the respective interval increasingly onto
$[-1,1]$, and a constant $1$ for $F$. Other entries are zero.

For $i\ne F$ choose two quadratics $P_i,R_i$ in its local $y$,
common within each role. Let $a_i,b_i$ count its possible partners
in $A,B$, excluding itself. Charge $P_i$ towards each partner in
$A$, $R_i$ towards each in $B$, and $-a_iP_i-b_iR_i$ towards $F$.
Charge $(10-d)h$ from $F$ towards each label in $A$ and $-dh$
towards each in $B$. Each row sum vanishes. For each shell pair
$B_{ij}$ strictly exceeds its two directed charges added together.
Summation gives $\E+37.967599>0$, as required.

The verifier \texttt{local/missing\_centre.py} reads the matching
JSON in table order at scale $10^9$. Each record contains upper
triangles by rows for degrees zero through nine, $u,f$, and
the concatenated coefficients of $P_A,P_B,h,R_A,R_B$.
Check positive leading minors and use the exact tensor test of
\Cref{stars} on $AA,AB,BB,AF,BF$, omitting $AA$ for $d=1$.
Interpolate $Q$ from $0.89^2$ to $(x+z)^2$ with the respective
endpoint replaced by the squared table bound when specified.
\end{proof}

\begin{corollary}
If a unit ball contains such a stationary configuration and no atom
sees all others within $1.05$, the common atom $C$ of
\Cref{centrebound} has at least seven spokes strictly below
$1.05$.
\end{corollary}
\begin{proof}
Suppose five spokes have length at least $1.05$. Mark one as $CF$
and use the other four as $A$, so $d=4$. For a unit ball centre
$O$ let $\delta=|O-C|$. By \Cref{centrebound},
$0.05<\delta<0.10$. Each marked unit direction $e$ from $C$,
with spoke length $x$, satisfies
\[
 e\cdot\frac{O-C}{\delta}
 \ge \frac{x^2+\delta^2-1}{2x\delta}
 > b=\frac{15}{28}
\]
by monotonicity in $x$ and $\delta$ on these intervals.
The five directions have sum of norm greater than $5b$, hence
\[
 \sum_{i<j\ \mathrm{marked}}
 \left(t_{ij}-\frac{5b^2-1}{4}\right)>0.
\]
Also $t_{ij}\ge 2b^2-1$ on marked pairs, by the angular triangle
inequality. As $2b^2-1<0$, the squared distances are at most
$4(1.08)^2(1-b^2)<1.825^2$.

Repeat the preceding test with $CA\ge1.05$, adding
$\lambda(t_{ij}-(5b^2-1)/4)$ to the total charge on each $AA$
and $AF$ pair. The fifth record supplies the same coefficients
and a nonnegative $\lambda$ at the same scale. For these marked
pairs use upper endpoint $1.825^2$ for $Q$. For $AB$ split
the $B$ radius at $0.95$ and on its upper interval use the unit
ball diameter bound $Q\le4$. Use the default endpoints elsewhere.
All strict tests pass, contradicting the energy bound since
the added charge has nonnegative sum.
\end{proof}

\begin{lemma}[Force at the far endpoint]\label{endpoint-force}
Let a stationary twelve-atom configuration have $\E\le-37.967599$.
Suppose $e_C\le1.08$ and $s=|F-C|\ge1.05$. Order the distances
from $F$ to the ten atoms other than $C,F$ as $r_1\le\cdots\le r_{10}$.
Then $m=\#\{i:r_i\le1.27\}$ belongs to $\{3,4,5\}$ and
\[
 r_1<t_m,\qquad (t_3,t_4,t_5)=(0.987,0.990,0.992).
\]
\end{lemma}
\begin{proof}
The theorem at the start of this section gives $r_3<1.27<r_6$.
Set $C=0$, $F=se$ with $|e|=1$, and write $X_i$ for the other
positions, $z_i=e\cdot X_i$ and $a_i=|X_i|$. By
\Cref{clearance}, $a_i,r_i>0.89$ since $-37.967599<T_{12}$.
Put $G(r)=r^{-14}-r^{-8}$. Projecting the force at $F$ onto $e$
and dividing by twelve gives
\[
 s^{-7}-s^{-13}=\sum_i(s-z_i)G(r_i),\qquad
 s-z_i=\frac{s^2+r_i^2-a_i^2}{2s}>0,
\]
where $1.05^2+0.89^2>1.08^2$. The left side exceeds $0.18$ at
$s=1.05$ and increases up to $1.08$ since $7(1.08)^6<13$.
Only terms with $r_i<1$ are positive. For those terms
\[
 s-z_i\le\frac{s^2+1-0.89^2}{2s}\le0.63625,
\]
as the middle expression increases on $[1.05,1.08]$.
If $r_1\ge t_m$, there are at most $m$ positive terms, each at most
$0.637G(t_m)$ since $G$ decreases on $(0,1]$. For $m=3,4,5$
the values of $0.637mG(t_m)$ are respectively below
$0.174,0.172,0.168$ by rational substitution. This contradicts
the lower bound on the left side.
\end{proof}

\subsection{The projection cover for twelve atoms}\label{centroid12}
\begin{lemma}\label{centroidbound}
Every global LJ12 minimum has greatest centroid radius below $2.2$.
\end{lemma}
\begin{proof}
Use the twelve-point Fourier floor $0.8097$ in \Cref{fourier}
since $-B_{12}\le T_{12}$, and the two incident bounds from
\Cref{surgery}. Apply the algorithm of \Cref{lem:projection}
to indices $0,\ldots,11$ with $d=0.8097$, $B=B_{12}$, discarding
a box when its upper projection sum is below $12\cdot 2.2$ or a
binding test excludes it. The comparison with $B_{12}$ uses the
trial of \Cref{basins}. All leaves are excluded in $20\,591$
visited nodes by \texttt{exact.centroid.projection(12)}.
\end{proof}
The analogue of the remaining centroid argument requires different
witnesses. \Cref{shellcompletion,globalcentre}
combine the short shell graph and centroid restrictions. The two
radii in \Cref{orderedgraph} apply to different sets of pairs.

\subsection{Excluding a single missing shell side}\label{shellcompletion}
\begin{theorem}
Under the hypotheses of \Cref{shelllinks}, a stationary
configuration with $\E\le\E(Z_{12})$ cannot have exactly $24$ shell edges.
\end{theorem}
\begin{proof}
Use zero-based shell labels as in \Cref{realize}. By the
$24$-edge census, and rotation and reflection, the absent side $ab$
is one of $(0,1),(1,2),(1,8),(6,7)$. Put $d=|u_a-u_b|$.
Every remaining side and spoke has length in $[D,L]=[0.89,1.05]$,
and all other lengths exceed $L$. In the last case $d>1.07$
by \Cref{shellreturn}.

We first extract the distance domains. All shell 3-cliques give
triangular faces by the embedding argument, and all faces are
simple cycles by the $24$-edge census proof. In the first three
cases the two common shell neighbours of $a,b$ are respectively
$\{2,5\},\{0,9\},\{5,9\}$. The unfilled sides, counted with
multiplicity after deducting the triangles, are the quadrangle
joining $a,b$ to these two neighbours and the lower pentagon.
These are forced as faces. The cycles are disjoint, meet at just
one vertex, or share just the edge $89$, respectively. In the
last alternative each copy of $89$ belongs to a different face
and the two other paths are forced. For $(6,7)$ the only unfilled
cycle is the lower pentagon with $67$ replaced by $6,4,7$.

Nonadjacent vertices outside a common face are more than $1.30$
apart. Indeed project their segment radially. A segment passing
through zero is already long enough. Otherwise the projection
exits the closed union of faces incident to its first vertex.
At the exit it meets a side incident to neither endpoint,
including if the exit is a vertex. Apply the cone estimate of
\Cref{starreturn} to that side. Thus the only nonedges
besides $ab$ left at floor $L$ are lower diagonals and, in the
first three cases, the opposite diagonal of the quadrangle,
or, in the fourth, nonedges incident to $4$ within the hexagon.

In the first three cases split at $d=1.08$, allowing equality
on either side. For $d\le1.08$ the opposite diagonal has length
at least $1.29$. Restore the side and its two triangles.
The complex still embeds since $7(1.08)^2/12<D^2$, and the
argument of \Cref{starreturn} applies to the opposite
diagonal with the modified estimate
\[
 4\left(q-\frac{(q+M-D^2)^2}{4M-1.08^2}\right)>1.29^2.
\]
As before this follows at the four corners. Retain all other
bounds from the original complex.

For the seven resulting cases use $\Theta=37.967599$,
$X_i=10(x_i-0.97)$, $c_i=x_i^{-7}-x_i^{-13}$,
$t=n_i\cdot n_j$, $q=x_i^2+x_j^2-2x_ix_jt$.
For each ordered pair set
\[
 R_{ij}=2W'(q)(x_i-x_jt)+1.2c_i,\qquad
 S_{ij}=tc_j+c_i/10 .
\]
Each sums to zero over $j\ne i$ by the radial and central force
equations. Take quadratics $v_i,w_i$ and directed quartics
$U_{ij}$ without constant term with $\sum_{j\ne i}U_{ij}=0$
coefficientwise. Form
\[
 A_{ij}=W(q)+\frac{W(x_i^2)+W(x_j^2)}{10}+\frac{\Theta}{55}
 +\sum_{(a,b)=(i,j),(j,i)}
 \left(v_a(X_a)R_{ab}+w_a(X_a)S_{ab}+U_{ab}(X_a)\right).
\]
For $k=0,\ldots,4$ let $H_k$ be positive definite, of order
eleven except $H_1$ of order $22$. Put $f_{0i}=X_i e_i$,
$f_{1i}=e_i+X_i e_{11+i}$, $f_{ki}=e_i$ otherwise, and
\[
 K_{ij}=\sum_{k=0}^4 P_k(n_i\cdot n_j) f_{ki}^t H_k f_{kj},
 \qquad h_i=\sum_{k=1}^4(H_k)_{ii}.
\]
This kernel is positive semidefinite by the Legendre addition
formula. Certify on every pair box
\[
 A_{ij}-b_{ij}-K_{ij}
 -\frac{K_{ii}-h_i+K_{jj}-h_j}{20}>0,\qquad
 2\sum_{i<j}b_{ij}>\sum_i h_i .
\]
Summing yields $\E+\Theta>\tfrac12\sum_{i,j}K_{ij}\ge0$,
a contradiction.

The seven witnesses in \texttt{local/shell\_completion.json}
are ordered by the listed absent side and then by increasing
interval. The target records labels and interval endpoints in
hundredths with zero for no further upper bound. Other integers
use scale $10^{10}$. Rows of \texttt{v} give $v_i,w_i$ in
ascending powers, \texttt{u} gives the two directions of each
lexicographic pair in turn, smaller first, and \texttt{b} and
\texttt{H} use lexicographic and degree order.
The replay \texttt{local/shell\_completion.py} checks leading
principal minors, incidence sums, the scalar margin and the pair
inequalities. It uses the shared integer Bernstein basis method
of \Cref{shelldefects}, with $q$ affine between squared
endpoints, using $(x_i+x_j)^2$ at an unspecified upper end.
The common clearing factor is $q^7(x_i x_j)^{14}$.
\end{proof}

\subsection{The centroid window for twelve atoms}\label{globalcentre}
\begin{theorem}
Let $R$ be the greatest distance from a twelve-atom configuration
to its arithmetic centroid. If it is stationary with
$\E\le-37.967599$ and $R\le1.02$, some atom sees all others at
distances strictly below $1.05$. Every global minimum has $R<1.55$
and a unique atom at distance strictly below $0.275$ from its centroid.
\end{theorem}
\begin{proof}
Use the centroid as origin and the pair inequality of
\Cref{annulus} at $n=12$ with energy cutoff $-\Theta$. For radii $x,z$
and angle cosine $t$ subtract also
\[
 f_i(x)(zt+x/11)+f_j(z)(xt+z/11).
\]
Here $f$ uses the same radial basis as the velocity. This sums to
zero by the centroid identity. If an atom is at the origin choose
any unit direction for it. Both the velocity argument and the
centroid identity still apply.

\textbf{Small $R$.}
By \Cref{annulus} there is an atom $C$ of radius below
$0.25$. If it has a partner $F$ at distance at least $1.05$,
its own radius is at least $0.03$. Use the construction and
charges of \Cref{centrebound} with $R$ bounded by $1.02$
and $L=1.05$, splitting the radius of $C$ at
\[
 0.03,\ 0.06,\ 0.10,\ 0.12,\ 0.15,\ 0.25.
\]
With the centroid term included, all five records give strict
positivity after subtracting the specified charges. Their sum
therefore contradicts the energy bound.

\textbf{Large $R$.}
For a global minimum $R<2.2$ by \Cref{centroidbound}.
Mark an atom $F$ at radius $R$ and split its possible radius at
\[
 1.55,\ 1.60,\ 1.70,\ 1.80,\ 2.00,\ 2.20.
\]
For each successive interval $[l,h]$ use radii in $[0,h]$ for
the eleven remaining atoms. Map each role's interval increasingly
onto $[-1,1]$ with local coordinate $y$. In disjoint blocks of
dimensions five and two use $(1,y,y^2,y^3,y^4)$ for an ordinary atom
and $(1,y)$ for $F$, with all other entries zero.
For an ordinary atom $i$ let $H_i$ be a common quartic in its $y$.
Charge $H_i+H_j$ on ordinary pairs. On pairs from $i$ to $F$ charge
\[
 -10H_i+\left(p_0+p_1\frac{R-l}{h-l}\right)
 \left(2Q^{-3}-Q^{-6}-\frac3{11}\right),
 \qquad p_0,p_1\ge0.
\]
The $H$ terms cancel. The other charges have nonnegative sum by
\Cref{surgery}, using global minimality only here and in the
projection bound. Again every pair passes the strict test, yielding
the contradiction.

\textbf{A central atom.}
With $R<1.55$ apply the same centroid test, now assuming all
radii lie in $[0.275,1.55]$. Use the six monomials through degree
five in the local coordinate and no further charges. The strict
pair test again passes throughout the annulus. This proves existence,
and $2(0.275)<0.89$ proves uniqueness.

\textbf{Exact replay.}
The matching JSON for \texttt{local/global\_centre.py} stores the two
lists in increasing interval order at scale $10^9$. The first list
uses the encoding and checks of \Cref{centrebound}, appending
the coefficients of $f$. In the second list check positive leading
minors on the degree zero through nine matrices encoded by rows of
the upper triangles. The additional vectors give the coefficients
of the velocity, $f,H$ and $p$. Check both pair types on both cosine
halves as in \Cref{annulus}, with $Q\ge0.89^2$ throughout.
Apply the same check to the last record for the annulus,
with six-dimensional matrices and vectors for the velocity and $f$.
\end{proof}

\begin{corollary}
Every global LJ12 minimum outside the trial orbit has a unique atom
within $0.275$ of the centroid. Either it has a $1.05$ centre with
at most $23$ shell edges, or it has no such centre and
$1.02<R<1.55$.
\end{corollary}
\begin{proof}
Apply the theorem above. At any centre with at least $24$ shell edges,
\Cref{shellcompletion} excludes equality in the count and
\Cref{shelldefects} gives the trial orbit above it.
\end{proof}

\begin{lemma}[Identifying the centre by spherical caps]\label{cap-centre}
Let $Y$ be a global twelve-atom minimum with centroid $c$, and let
$P$ be its unique atom with $|P-c|<0.275$. Then $e_C>1.157$ for
every $C\ne P$. In particular, if $e(Y)\le1.157$, only $P$ attains
the minimum defining $e(Y)$.
\end{lemma}
\begin{proof}
Put $d=0.89$ and $b=1.157=13d/10$. The separation exceeds $d$
by \Cref{clearance}, since $Y$ is stationary and
$\E(Y)\le\E(Z_{12})<-37.967599<T_{12}$.
Suppose the eleven vectors from $C\ne P$ have lengths $r_i\le b$
and unit directions $n_i$. For distinct indices the cosine rule gives
\[
 n_i\cdot n_j<\frac{r_i^2+r_j^2-d^2}{2r_i r_j}
 \le 1-\frac{d^2}{2b^2}.
\]
The middle expression increases in either radius on $[d,b]^2$
since $b^2<2d^2$. Thus the caps on the unit sphere about the $n_i$
of angular radius $\alpha=\arcsin(d/(2b))$ are disjoint.
Here $\sin\alpha=5/13$ and $\cos\alpha=12/13$.

Put $t=|c-C|>d-0.275$ and $v=(c-C)/t$. The integral of the
position vector over cap $i$ is $\pi\sin^2\alpha\,n_i$, by symmetry
and integration of $2\pi\cos\theta\sin\theta$ from zero to $\alpha$.
The union of the caps with $v\cdot n_i>0$ has area at most
$11\cdot2\pi(1-\cos\alpha)=2\pi(11/13)$. The cap
$v\cdot u\ge2/13$ has exactly this area bound and at least as large
an integral of $v\cdot u$. Indeed, the part lost in passing to this
cap has height at most $2/13$, and the part gained has at least that
height and at least as much area. Hence
\[
 \pi(5/13)^2\sum_i(v\cdot n_i)_+
 \le 2\pi\int_{2/13}^1 z\,dz=\pi(1-4/169).
\]
Keep the actual length $a=|P-C|$ in direction $n=(P-C)/a$.
Write $\gamma=v\cdot n$. Since $a-t\gamma=(P-c)\cdot n<0.275$,
we have $\gamma>0$. Also $b-a<b-d<t$, so
\[
 b-(b-a)\gamma=a+(b-a)(1-\gamma)\le a+t(1-\gamma)<t+0.275.
\]
Using $b$ for the other positive projections now gives
\[
 12t=\sum_i r_i v\cdot n_i\le (33/5)b-(b-a)\gamma
 < (28/5)b+t+0.275 .
\]
Thus $11t<6.7542$, whereas $11t>11(0.615)=6.765$.
\end{proof}

\paragraph{How far the cap estimate reaches.}
For $1.157\le b\le1.158$ the same comparisons hold with
$q=\cos\alpha=\sqrt{1-d^2/(4b^2)}$. The cap of equal area now
starts at height $11q-10>0$, so the bound on the positive projections is
\[
 M(b)=\frac{1-(11q-10)^2}{1-q^2}=\frac{11(11q-9)}{1+q}.
\]
The last contradiction requires $b(M(b)-1)\le6.49$.
The left side increases strictly, since $q$ increases and $M(b)>1$.
Equality occurs between $1.15771$ and $1.15772$, as one checks by
squaring $(120b-6.49)q\le100b+6.49$ at those two endpoints.
This threshold concerns the estimate alone. The value $1.157$
keeps both trigonometric quantities rational.

\subsection{A wider planar graph for every centred LJ12 rival}\label{orderedgraph}
\begin{theorem}
Under the hypotheses of \Cref{shelllinks}, join shell vertices
at distance at most $L_*=1.2975$. The resulting graph has $24$ to
$27$ edges and all degrees between two and six. Radial projection
embeds it on the sphere with every triangle facial.
\end{theorem}
\begin{proof}
\textbf{The twenty-fourth shell distance.}
Write $L_*=1.2975$ in pair-minimum units. Suppose a stationary
twelve-atom configuration has $\E\le\E(Z_{12})$ and a centre
within $1.05$ of all eleven remaining atoms. Then at least $24$
of the $55$ shell distances are strictly below $L_*$.

Indeed use $B_{ij}$ from \Cref{shelllinks} with a new
choice of matrices and force multipliers. With $Q=r_{ij}^2$
the exact pair test is
\[
 B_{ij}>w\left(\frac{23}{55}-\mathbf1_{Q<L_*^2}\right),\qquad w>0.
\]
If $m$ shell distances are strictly below $L_*$, summing gives
$0\ge\E+37.967599>w(23-m)$, hence $m\ge24$.
The witness \texttt{local/shell\_density.json} uses the encoding
and scale of \Cref{shelllinks}. The replay
\texttt{local/shell\_density.py} uses both radial variables in
$[0.89,1.05]$ and the same integer Bernstein test on the two
closed ranges $[0.89^2,L_*^2]$ and $[L_*^2,(x+z)^2]$ of $Q$,
taking the indicator as one and zero respectively. Thus the
second test covers the strict cutoff's equality case.
The two tests visit $39,75$ boxes.

\textbf{Degrees.}
Mark any shell vertex $F$. Apply the three-role test of
\Cref{missingcentre} with \emph{all} spoke intervals changed
to $[0.89,1.05]$ and both quadratic bases rescaled accordingly.
Two rows suffice, with the ten remaining shell labels split into
$d$ of type $A$ and $10-d$ of type $B$:
\[
\begin{array}{c|c|c|c}
d & AF & BF & \text{box counts in order }AA,AB,BB,AF,BF\\ \hline
1 & - & \ge L_* & -,27,37,51,9\\
7 & \le L_* & - & 35,29,35,17,33
\end{array}
\]
The records in \texttt{local/ordered\_shell.json} use the same
scale and signs as that section. Its verifier with the changed
intervals proves strict positivity throughout each closed domain.
Taking $A$ to be the nearest $d$ neighbours proves that the second
distance is strictly below $L_*$ and the seventh strictly above.
\Cref{clearance} supplies the separation throughout.

\textbf{Disjoint convex hulls.}
Write $O$ for the centre, $m=L_*^2$, $b=1.05^2$, $k=1.01^6$,
$F(q)=(k/q^3-1)_+^2$ as in \Cref{shelllinks}.
Consider two disjoint sets of atoms of sizes at most three and
two respectively, each of diameter at most $L_*$, one containing $O$.
Suppose their convex hulls intersect with weights $\alpha,\beta$
and let $s=\sum\alpha_i^2$, $u=\sum\beta_j^2$.
The mean $M$ of the cross squared distances $q_{ij}$ with product
weights equals the sum of the two variances about the common point.
By convexity of $\sqrt F$ and Cauchy--Schwarz,
\[
 F(M)\le su\sum_{ij}F(q_{ij})<2.06\,su .
\]
Expanding each variance as a sum over unordered pairs within
its set gives $M\le Q$, where
\[
 Q=\begin{cases}
 m(1-s)/2+b(1-u)/2 & O\text{ on the smaller side},\\
 m(2-s-u)/2-(m-b)p(1-p)& O\text{ on the first side with weight }p.
 \end{cases}
\]
Here the smaller side means the side allocated two slots, allowing
zero weights. Since $s\ge1/3$, $u\ge1/2$, we have $0<Q\le7m/12<1$.
At fixed $p$ when applicable, the logarithmic derivative of
$F(Q)/(su)$ in $v=s,u$ is
\[
 \frac{3c}{Q(1-Q^3/k)}-\frac1v>0,
 \qquad c=-2\partial_v Q\in\{m,b\}.
\]
Thus the first case gives $F(M)/(su)\ge6F(m/3+b/4)>2.06$.
In the second put $s_0=p^2+(1-p)^2/2\le s$. Reducing $s,u$
to $s_0,1/2$ gives $Q=z=m(1+(1-p)^2)/4+bp(1-p)$.
Here
\[
 2(k-z^3)^2-2.06\,s_0 z^6>0\qquad (0\le p\le1)
\]
by exact midpoint Bernstein subdivision in
\texttt{local/ordered\_shell.py}. This again contradicts the cost bound.

\textbf{Embedding.}
No shell edge or triangle contains $O$, since the variance of a
convex combination of up to three vertices is at most
$m/3<0.89^2$. Thus each projects inside an open hemisphere.
Directions are distinct by separation and the interval of radii.
If disjoint edges project to intersecting arcs, the nearer point
of intersection on the common ray lies in the triangle formed by
$O$ and the farther edge. The disjoint hull result forbids this,
also if one edge is replaced by a single vertex. This excludes
overlap of incident arcs and degenerate projected triangles.

If another shell point $X$ projects into a triangle, its ray
meets that triangle at $P$. If $|OP|\le |OX|$ the triangle meets
the spoke $OX$, again forbidden. Otherwise $X$ is a convex
combination of $O$ and the three triangle vertices. The corresponding
mean square distance to $X$ is at most $b-|OX|^2<0.89^2$,
impossible. This proves faciality and Euler's bound gives $27$.
\end{proof}

\textbf{The finite graph test.}
Use minimum-degree deletion in reverse as in
\Cref{shelllinks}, starting from an edge floor of $24$
on eleven vertices. A floor $e$ on $n$ gives
$e-\lfloor 2e/n\rfloor$ at the previous order by monotonicity.
At each order $n\ge4$ require at least $2E-4n+8$ triangles
for $E$ actual edges, by adding edges to triangulate a planar
embedding or counting face sides in a connected planar extension.
In the latter argument connect components by bridges, which
create no triangle, and count only triangular faces.
A link is a union of paths, allowing isolated vertices, or a
single cycle of length at least four. Indeed each triangle forces
consecutive neighbours, so a cycle exhausts the rotation.
A tetrahedron would occupy all four faces, leaving no room for
the other vertices. These link conditions survive induced deletion.

At order eleven impose the degree bounds. Disconnection is impossible
since two parts of orders at least three give at most $21$ edges.
A cut vertex would split the graph into parts of orders at least
three summing to twelve, hence at most $24$ edges together. Equality
forces both triangulated, impossible since the larger triangulation
has no triangular face available for the other part.
Thus every face boundary is a simple cycle.
Subtract one side of each edge for each incident triangle.
Since the sum of face lengths in excess of three is $27-E$,
the possible totals of remaining sides are
\[
\begin{array}{c|cccc}
 E&24&25&26&27\\ \hline
 \text{sides}&6,9,12&5,8&4&0 .
\end{array}
\]
Take the first remaining edge in lexicographic order and try every
simple cycle of length four through six containing it and using
available sides. Remove its sides and repeat. Require some complete
choice in which at each vertex the neighbours are connected by the
pairs consecutive around that vertex in the proposed faces, including
the triangles. The actual faces pass, including at a degree-two
vertex where the same pair occurs twice.

The replay in \texttt{local/ordered\_shell.py} gives $43507$
isomorphism classes before the final degree and face tests.
The following $13333$ classes survive, grouped by minimum degree:
\[
\begin{array}{c|rrr}
 E & 2&3&4\\ \hline
 24&3496&8129&98\\
 25&171&1187&114\\
 26&0&87&41\\
 27&0&0&10
\end{array}
\]
These are necessary conditions only. In each class edges have
length at most $L_*$ and all nonedges are longer. A rival must
additionally have at most $23$ edges of length at most $1.05$,
so at least $E-23$ edges in $(1.05,L_*]$. The trial itself
survives the wider graph test.

\subsection{An obstruction at every angular degree for a marked LJ12 shell}
\label{centroidreturn}
The long-spoke test in \Cref{missingcentre} retains a
role for each neighbour of the long spoke. The following obstruction
applies even with separate labels and unrestricted Legendre degree.

Take a centre $C$ and eleven shell labels of roles $A,B,F$, with
multiplicities $s=(4,6,1)$ and fixed radii
$r=(0.9875,1,1.051)$. For each pair of shell labels allow a separate
probability law on the length $d$, with cosine
$t=(r_i^2+r_j^2-d^2)/(2r_i r_j)$. Use expectations in the energy and
in the following tests, with $c(x)=x^{-7}-x^{-13}$,
$c_i=c(r_i)$ and the diagonal cosine set to one:
\[
 \big(\mathbb E P_k(t_{ij})\big)_{ij}\succeq0\quad(k\ge0),\qquad
 \sum_j c_j\mathbb E t_{ij}=0,\qquad
 c_i+\sum_{j\ne i}\mathbb E\big[(d_{ij}^{-8}-d_{ij}^{-14})
                            (r_i-r_jt_{ij})\big]=0.
\]
The two equations impose the central force dotted into each
direction and the radial force at each shell point.
\begin{theorem}
There are laws passing these tests with energy in $(-38.20,-38.19)$.
All lengths exceed $0.89$, the $AF$ lengths lie in $[0.96,1.09]$
and the $BF$ lengths are at least $1.28$. At every label the mean
incident binding exceeds five. Each shell label has expected count
below one of partners with $t\le-0.90$, and $F$ has none.
The squared centroid radii computed by the linear distance identities
lie below $0.275^2$ for $C$, between $0.275^2$ and $1$ for $A,B$,
and between $1.02^2$ and $1.55^2$ for $F$.
No stationary configuration can even approximately realize these supports
in the sense made precise below.
\end{theorem}

\begin{proof}
All pairs of the same role type have the same law.

The file \texttt{local/centroid\_return.py} gives $28$ support rows
$(i,j,100d,10^7w)$, with roles numbered from zero. The mass $w$ is
aggregated over all unordered pairs of that type. Zero in the last
column marks an unknown. Determine the eleven unknowns by the five
pair totals $6,24,15,4,6$ in order $AA,AB,BB,AF,BF$ and the six
force equations above summed over each role. The verifier checks
nonsingularity, strict positivity and all scalar bounds by rational
arithmetic. For the centroid use $D_i=\sum_j d_{ij}^2/12-
\sum_{j<l}d_{jl}^2/144$, now including $C$ and taking expectations.
These are first moments of squared radii only.

For a fixed $k$ compress the Legendre matrix to the three indicator
columns of the roles. The result $G_k$ is $\operatorname{diag}(s)$
plus $w P_k(t)$ in both positions $ij,ji$ per support row, twice
in the same position if $i=j$. The orthogonal modes within each role
have eigenvalue $1-\mathbb E P_k(t)\ge0$. Now $G_0=ss^t$ and
$G_1 c=0$ with $c_F\ne0$, so positivity of its leading block of
order two suffices. For degrees up to $90$ the remaining matrices have
positive leading minors. To continue indefinitely, put
\[
 L_k=P_k(t)^2+\frac{(P_{k-1}(t)-tP_k(t))^2}{1-t^2}.
\]
All support cosines are interior. The three-term recurrence gives
$L_{k+1}=P_k(t)^2+(k/(k+1))^2(L_k-P_k(t)^2)\le L_k$.
Round each $\sqrt{L_{90}}$ strictly upwards to the next millionth.
The sums of these bounds times the incident masses, counting
same-role masses twice, are strictly below the respective $s_i$.
This proves positivity for the entire tail by diagonal dominance
of the perturbation bound.

Finally allow every spoke radius to vary by $1/10000$ about its stated
value. Allow $AF$ in $[0.96,1.10]$ and $AA$ in either $[0.99,1.02]$
or $[1.64,1.66]$, covering the witness. No other shell lengths
are constrained. At any $A$ project the central force onto its
direction, normalized as in the first equation. The six $B$ terms
cost at most $6\max_{|x-1|\le1/10000}|c(x)|$. Count the three other
$A$ labels in the shorter interval. If at most one, the projection
exceeds $0.002$. If at least two, it is below $-0.002$. Indeed $c$
increases on the spoke intervals, is negative on $A$ and positive
on $F$. The cosines for $AA,AF$ increase in either radius and decrease
with length, since $x^2+d^2>y^2$ for all relevant spoke endpoints
$x,y$. For each neighbour use both endpoints of $c$ with both cosine
bounds before summing, since negative cosines reverse the order.
Thus stationarity is impossible. The pair laws lost the integral
choice of one complete row of distances. Raising the angular degree
alone cannot repair this loss.
\end{proof}

\subsection{The centred twelve-atom comparison}\label{spectrum}
\begin{proof}[Proof of \Cref{centred12}]
Suppose $\E\le\E(Z_{12})<-37.967599$ and the configuration is outside
the orbit. All distances exceed $0.89$ by \Cref{clearance}.
Fix a centre as in the theorem. By \Cref{shelldefects,shellcompletion} at most $23$ shell pairs have length
at most $1.05$. At the wider cutoff $L_*=1.2975$ the graph is one
of the $13333$ classes of \Cref{orderedgraph}.

\textbf{The dimension constraint.}
Write $x_i n_i$ for the eleven displacements from the centre, with
$|n_i|=1$, and $G=(n_i\cdot n_j)$. Li~\cite[Proposition~3.1 and Lemma~3.3]{li} uses a centred Gram
matrix of positions and a spectral gap to control distance to a
rank-constrained approximation. Here $G$ records directions from
a distinguished atom. The diagonal is fixed, and we need an upper
bound on a trace pairing without assuming a spectral gap.
The eleven directions lie in three dimensions, so
$G$ is positive semidefinite of rank at most three.
Its diagonal is one. For a real symmetric matrix $M$ of order eleven,
let $\lambda_1\ge\lambda_2\ge\lambda_3$ bound its three largest
eigenvalues from above, respectively. Write $\bar\lambda$ for
their mean. For $h>0$ we have
\begin{equation}\tag{E.1}\label{spectralbound}
 \operatorname{tr}(MG)-\frac{3h}{2}
 \left(\operatorname{tr}(G^2)-\frac{121}{3}\right)
 \le \frac{11}{3}\sum_{a=1}^3\lambda_a+
 \frac{1}{6h}\sum_{a=1}^3(\lambda_a-\bar\lambda)^2=:D.
\end{equation}
Indeed, list the eigenvalues $g_1\ge g_2\ge g_3\ge0$ of $G$,
padding with zeros and taking $g_4=0$. Decompose $G$ as the sum
of $g_a-g_{a+1}$ times the projections onto its first $a$
eigenvectors. In an eigenbasis of $M$ each such projection has
diagonal entries in $[0,1]$ summing to $a$. Its trace pairing with
$M$ is at most the sum of the first $a$ upper bounds. Thus
$\operatorname{tr}(MG)\le\sum_a g_a\lambda_a$. Now
$\sum_a g_a=11$. Complete the squares in $g_a-11/3$ to obtain
\eqref{spectralbound}, including lower ranks.

\textbf{Pair tests.}
For a shell pair write $t=G_{ij}$, $d=|x_i n_i-x_j n_j|$,
$b=\mathbf1_{d\le1.05}$. Choose functions $C_{ij}$ with
$2\sum_{i<j}C_{ij}\le\tau$ as specified below. With $\rho\ge0$
certify on every pair domain
\begin{equation}\tag{E.2}\label{spectralpair}
 C_{ij}+M_{ij}t-h\big(P_2(t)+1/10\big)
       +\rho(b-23/55)>p_{ij}.
\end{equation}
The count term sums to at most zero. Since $P_2(t)=(3t^2-1)/2$,
\[
 2\sum_{i<j}\big(P_2(G_{ij})+1/10\big)
 =\tfrac32\big(\operatorname{tr}(G^2)-121/3\big).
\]
Thus twice the sum in \eqref{spectralpair}, restoring the diagonal
of $M$, gives $2\sum p_{ij}+\operatorname{tr}M-\tau<D$.
Each certificate contradicts this by verifying the reverse strict
inequality.

The quadratic term is useful even though its sum is nonnegative.
Without it the corresponding upper bound is $11\lambda_1$, which
allows the entire trace to lie in the first eigenspace. At equal
eigenvalues of $G$ on a three-dimensional image the quadratic
penalty vanishes. Away from equality it charges exactly the squared
deviations from $11/3$. In particular the free diagonal of $M$
can change the upper bound without changing any pair test.

\textbf{A common inequality for $13325$ graphs.}
Take $C_{ij}=w B_{ij}$ with $w>0$ and $B_{ij}$ as in
\Cref{shelllinks}, before the compression cost is subtracted.
Use its feature vector and the new coefficients in the common record.
Then $\sum C_{ij}\le w(\E+37.967599)\le0$, so take $\tau=0$.
Let $a_{ij}$ be the adjacency indicator at $L_*$. Choose a common
shift $\kappa$ and for each pair one of $23$ slopes $\delta_l$. Set
\[
  M_{ij}=a_{ij}-\kappa+\delta_l,\qquad
  p_{ij}=p(a_{ij},l)\qquad(i<j).
\]
The diagonal of $M$ is free. For each slope test the following
three closed ranges, with both radii always in $[0.89,1.05]$.
\[
\begin{array}{c|c|c}
 d & a_{ij}& b\\ \hline
 [0.89,1.05]&1&1\\
 {[1.05,L_*]}&1&0\\
 {[L_*,x_i+x_j]}&0&0
\end{array}
\]
At either shared endpoint the preceding row supplies the actual
indicators. These $69$ inequalities suffice for every assignment
of slopes. Zero slopes and zero diagonal suffice in $12197$ classes.
Individual choices give $1128$ more.

\textbf{Seven other graphs and the trial graph.}
Now use the labelled $A_{ij}$ of \Cref{shellcompletion}
with new coefficients. Put
\[
 C_{ij}=A_{ij}-\sum_{k=2}^4(H_k)_{ij}P_k(t),\qquad
 \tau=\sum_{k=2}^4\operatorname{tr} H_k .
\]
The radial and central forces and the zero incidence sums give
$\sum A_{ij}=\E+37.967599\le0$. Each $H_k$ is positive definite
of order eleven. Restoring its diagonal and applying the addition
formula gives $2\sum C_{ij}\le\tau$. Here all entries of $M$ and
all $p_{ij}$ are chosen separately. Using the same distance ranges
as above excludes the seven remaining nontrial graphs.

For the trial graph fix the shell order of \Cref{shellcompletion}.
Simultaneous cyclic shifts and reflections of the two pentagons
preserve adjacency. Every nonedge is equivalent to one of
\[
 (0,6),\ (1,3),\ (1,6),\ (1,7),\ (6,8).
\]
For each representative restrict just this nonedge to $[L_*,1.46]$.
All five tests exclude the indicated case, so every nonedge is longer
than $1.46$. Retain this conclusion, allowing equality, in the next
four tests. Each restricts one edge to $[1.12,L_*]$, with $b=0$.
The representatives are $(0,1),(1,2),(1,8),(6,7)$. Again all
four cases are excluded. The $25$ shell edges and eleven spokes
therefore meet the short-pair condition of \Cref{strain}.
The other $30$ pairs meet its long-pair condition. \Cref{gapreturn}
gives the trial orbit, a contradiction.
\end{proof}

\textbf{Exact replay.}
The \texttt{shell-spectrum} stage reads
\texttt{local/shell\_spectrum.json}. The verifier regenerates the
sorted graph list of \Cref{orderedgraph} and checks its digest,
the constants in the claim and one entry per graph. Shell pairs
are ordered lexicographically with $i<j$. All fixed point coefficients
have denominator $S=10^8$ except the common base of
\Cref{shelllinks}, which uses $10^9$ with its internal
compression weight set to one. The external multiplier is
\texttt{weight}. The fields \texttt{eta} and \texttt{penalty}
give $h,\rho$ in the common test. The labelled test uses
\texttt{charge} for $\rho$.

A plain triple gives the spectral bounds for the default matrix.
Otherwise a nonempty entry lists the triple, the eleven diagonal
coefficients and $55$ zero-based slope indices. The empty entries
must match the labelled graph list and the canonical trial graph.
The verifier computes all nine pair orbits by applying the ten
permutations to all $55$ pairs. It requires the five nonedge
certificates before using the improved intervals for the four edges.

For the labelled records, each row of \texttt{v} gives coefficients
of $v_i,w_i$ in increasing powers of $X_i=10(x_i-0.97)$.
Each row of \texttt{inc} lists powers one through four for $U_{ij}$
then $U_{ji}$. Check cancellation coefficientwise at every vertex.
To verify \eqref{spectralpair} subtract $p_{ij}$, express $t$
through $Q=d^2$ and clear $(x_i x_j)^{14}Q^7$. Interpolate $Q$
between squared endpoints, including the variable upper endpoint
$(x_i+x_j)^2$ when applicable. Put all terms on a common scale
before combining Bernstein coefficients. The integer test of
\Cref{shellcompletion} accepts only positive lower bounds.
It visits $2405$ boxes for the common test.

Write $N=SM$. Each triple consists of odd integers $u_a$ with
$\lambda_a=u_a/(2S)$. Every leading minor of $u_a I-2N$ is odd.
Fraction-free elimination gives these determinants in succession.
Starting with $1$, count the sign changes. They count negative
pivots in the symmetric factorization since each pivot is the ratio
of successive determinants. Require at most $a-1$ changes. This
certifies each upper bound, including multiplicities. Apply the
same determinant test with positive pivots to the kernel matrices.
The least verified difference $2\sum p_{ij}+\operatorname{tr}M-\tau-D$
exceeds $1/10000$. This margin concerns the auxiliary inequality alone.

As an independent check on the spectral calculation,
\texttt{local/independent\_spectra.py} rebuilds the matrices
and computes their characteristic polynomials. For each shift
$u_a$, count sign changes in the nonzero coefficients of
$\det((z+u_a)I-2N)$. This equals the number of positive roots
with multiplicity. Indeed all eleven roots are real and none is
zero. Descartes' bounds for this polynomial and its reflection
sum to at most eleven, since a gap of $j$ degrees contributes at
most $j$ changes across the two lists. Both bounds must therefore
be attained. This gives the same three upper bounds and verifies
the stated margin by direct rational arithmetic.

\begin{corollary}\label{rival12}
Every global LJ12 minimum outside the trial orbit has greatest
centroid radius $1.02<R<1.55$ and a unique atom $P$ within $0.275$
of its centroid. Then $e_P>1.05$ and $e_C>1.157$ for every $C\ne P$.

If $e_P\le1.08$ and there is a nonidentity proper symmetry, it is
a half-turn fixing $P$ and just one other atom $F$. If also
$|P-F|\ge1.05$, exactly four of the ten remaining atoms lie within
$1.27$ of $F$, and the two shortest of the ten distances to $F$
are equal and strictly below $0.990$.
\end{corollary}
\begin{proof}
A global minimum is stationary. \Cref{centred12} excludes a
$1.05$ centre, so \Cref{globalcentre} gives the radius
bounds, the atom $P$ and the assertion for $C\ne P$.
By \Cref{rotationresult} a nonidentity proper symmetry must
be a half-turn. It fixes $P$ by uniqueness. If $e_P\le1.08$,
separation above $0.89$ permits at most one other axial atom on
each side of $P$. The number of fixed atoms among the other eleven
is odd, since the nonaxial atoms occur in pairs. Thus there is
exactly one other fixed atom $F$. The five pairs have equal
distances to $F$ within each pair. When $|P-F|\ge1.05$, the count
$m$ in \Cref{endpoint-force} is even,
so $m=4$ and $r_1=r_2<0.990$.
\end{proof}

\textbf{One exclusion from Cartesian coordinates.}
Consider the first exceptional graph in
\texttt{local/shell\_spectrum.json}. Place one atom at the origin and write the other
positions as $p_i\in\mathbb R^3$. Assume force balance at all twelve
atoms, $0.89\le |p_i|\le1.05$ and the following shell distances.
Number the shell atoms from zero. The adjacency masks
$m_i=\sum_{j\sim i}2^j$ are
\[
  (800,1048,1616,1186,1542,393,1924,1384,737,341,222).
\]
\[
 \begin{array}{c|c}
 \text{pair type}& |p_i-p_j|\\ \hline
 \text{edge} &[0.89,1.2975]\\
 \text{nonedge} &[1.2975,|p_i|+|p_j|]
 \end{array}
\]
Then $\E>-37.967599$. Both types allow equality at the cutoff.
Here $\rho=0$, so no hypothesis on the number of short pairs is needed.
The same conclusion holds at an unconstrained local minimum.
Indeed, differentiate along translations
of the eleven shell positions together and along motions of each
separately. The first variation gives the central equation in the
first case and the eleven shell equations in the second.
The distance ranges are imposed only at the configuration.

\textbf{Recovering the sum.}
Normalize each position by its positive radius. Project the force at
$p_i$ and the force at the origin onto its unit direction. The resulting
equations give the zero sums of $R_{ij}$ and $S_{ij}$ in
\Cref{shellcompletion}. The two velocity polynomials at each
vertex are constant in this record. The directed corrections have
degree at most two. Their outgoing coefficients sum to zero at
each vertex. Summing the upper triangle now counts each directed
correction once and each spoke ten times with weight $1/10$.
This proves $\sum_{i<j}A_{ij}=\E+37.967599$.

\section*{Declarations}
\subsection*{Use of artificial intelligence}
The author used OpenAI Codex Astra to assist with exploration,
manuscript revision and verification code.
The author reviewed and edited the resulting material and takes
responsibility for the content of this article.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The \href{https://doi.org/10.5281/zenodo.25820172}{Zenodo record
\texttt{10.5281/zenodo.25820172}} includes the verification code,
graph certificates, rational witnesses and numerical data.
Run \texttt{make} with uv, Python 3.14 and a C++17 compiler in the
extracted verification directory or in \texttt{anc/} of the arXiv
source. The optional command \texttt{make STAGE=radial-independent}
checks the unequal-radius kernel by a second interval calculation.

\end{document}